\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype}
\usepackage[paper=a4paper,left=27.5mm,right=27.5mm,top=27mm,bottom=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr,enumitem}
\definecolor{ink}{RGB}{21,52,79}
\definecolor{ocean}{RGB}{6,99,107}
\usepackage{titlesec,aliascnt}
\usepackage[bookmarksnumbered=true,colorlinks=true,allcolors=ocean,
pdftitle={Tensor recognition for finite simple groups of types B and C},
pdfsubject={Complex fusion categories with the character ring of a finite simple group},
pdfauthor={S\'ebastien Palcoux},
pdfkeywords={fusion categories, character rings, Drinfeld centers, cyclic Sylow subgroups, groups of Lie type}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\usepackage{needspace}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{ocean}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{ink}}{\thesubsubsection}{0.65em}{}
\newtheoremstyle{mainth}{9pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{mainth}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newtheorem*{mainthm}{Main theorem}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\PSL}{PSL}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\setlist[enumerate]{itemsep=3pt,topsep=4pt,parsep=1pt}
\hypersetup{bookmarksdepth=2}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\PSp}{PSp}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\PSU}{PSU}

\DeclareMathOperator{\Tr}{Tr}
\newcommand{\FF}{\mathbb F}

\newcommand{\Aref}[1]{\cite[#1]{A}}
\titleformat{\part}[display]{\bfseries\Large\color{ink}}{\normalsize\color{ocean} PART \thepart}{0.35em}{}
\titlespacing*{\part}{0pt}{0pt}{4pt}
\title{\color{ink}Tensor recognition for finite simple groups\\of types \(B\) and \(C\)}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\begin{document}
\pdfbookmark[0]{Title and abstract}{title-page}
\maketitle
\begin{abstract}
We prove that the based character ring of a nonabelian finite
simple group of type \(B\) or \(C\) determines its complex
representation category up to tensor equivalence. This covers
the simple odd-dimensional orthogonal and projective symplectic
groups in all ranks and over all finite fields. We use the local
modular action at cyclic Sylow subgroups to form signed sums of
simple objects in the Drinfeld center. Comparing these sums for
two different cycle lengths gives individual lifts of ordinary
characters. Over the field of two elements we also analyze the
tensor square of the canonical simple attached to transvections.
\end{abstract}
\pdfbookmark[0]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\renewcommand*\l@part[2]{\addpenalty{-300}\addvspace{6pt}\noindent{\color{ink}\bfseries #1}\hfill #2\par\nobreak}
\fontsize{10.5}{12.8}\selectfont\tableofcontents
\makeatother
\endgroup
\clearpage
\section{Introduction}
Let \(R(G)\) be the Grothendieck ring of ordinary complex representations
of a finite group \(G\), with basis given by the irreducible characters.
We consider the question of \cite[Conjecture 1.2]{PalcouxHexagon}.
The results in types \(A\) and \({}^2A\) are proved in \cite{A,U}.

\begin{mainthm}
Let \(G\) be a nonabelian finite simple group of type
\(B_n(q)\) or \(C_n(q)\), including the simple derived group
at \((n,q)=(2,2)\). For any complex fusion category
\(\mathcal C\) one has
\[
  K_0(\mathcal C)\simeq R(G)\text{ as based rings}
    \quad\Longrightarrow\quad
          \mathcal C\simeq_\otimes\Rep_{\CC}G .
\]
\end{mainthm}

Here \(q=p^f\) is a prime power, \(C_n(q)=\PSp_{2n}(q)\) and,
for odd \(q\), \(B_n(q)=\Omega_{2n+1}(q)\). In even characteristic
we use \(B_n(q)\simeq C_n(q)\) throughout. Thus all case
distinctions between \(B\) and \(C\) put even \(q\) in \(C\).
The field of size \(q\) enters
through the groups. All fusion categories and ordinary representations
are over \(\CC\). In rank one we use the identification
with \(A_1(q)\). In the arguments below \(G\) is simple and
\(n\ge2\), with the derived group exception treated separately
in the final section.

\subsection{Distinguishing the two groups of the same order}
\begin{lemma}\label{BC:lem:table}
The ordinary character table of each group in the main theorem
determines it among nonabelian finite simple groups.
\end{lemma}
\begin{proof}
The order is the sum of the squares of the irreducible degrees.
By the order theorem of Artin and Tits, as recalled after
\cite[Proposition 1.1]{U}, we need only distinguish \(B_n(q)\)
from \(C_n(q)\) for \(n\ge3\) and \(q\) odd. Write \(q=p^f\).

Use the invariant in \Aref{\S2.3}, the number of nonidentity
\(p\)-elements in classes of size prime to \(p\). Indeed the
\(p\)-element columns are precisely the columns congruent to
the identity column at a place above \(p\). For the converse
one uses the exterior powers of the regular representation
as in that proof. Class sizes are given by column orthogonality.
The elements being counted are exactly the nonidentity elements
central in some Sylow \(p\)-subgroup.

In \(\Sp_{2n}(q)\) a Sylow \(p\)-subgroup consists of the
matrices
\[
  \begin{pmatrix}A&AS\\0&A^{-\mathsf t}\end{pmatrix},
  \qquad A\ \text{upper unitriangular},\quad S=S^{\mathsf t}.
\]
Commutation with all symmetric shears forces \(A=1\), since
\(A\) must fix each \(vv^{\mathsf t}\) under congruence.
Invariance of \(S\) under all such \(A\) leaves only entry
\((1,1)\). Indeed insert \(1+tE_{ij}\) for each \(i<j\) and
compare the coefficients of \(t,t^2\), using \(q>2\).
Thus the elements counted are the transvections. Each line
gives \(q-1\) of them, for a total of \(q^{2n}-1\).
The scalar kernel has order two and distinct unipotents have
distinct images in the quotient.

For the odd orthogonal space, let \(v,w\) be a basis of a
totally singular plane. Use the polar form \((\, ,\, )\).
The transformations
\[
       x\longmapsto x+a\big((x,v)w-(x,w)v\big),
                                   \qquad a\in\FF_q^\times ,
\]
are isometries. They belong to the unipotent radical of
the stabilizer of a full isotropic flag beginning with
\(\langle v\rangle,\langle v,w\rangle\), and are central
there since that radical fixes \(v\wedge w\). This radical
is Sylow in \(\Omega_{2n+1}(q)\), since the index of the
latter in the orthogonal group is prime to \(p\).
The plane is recovered as the image of the transformation
minus the identity. Counting flags of a singular line in such a
plane, and dividing by the \(q+1\) lines per plane, gives at least
\[
   (q-1)\frac{q^{2n}-1}{q-1}
        \frac{q^{2n-2}-1}{q-1}\frac{1}{q+1}
       > q^{2n}-1
\]
elements. Here a nonsingular odd space of dimension \(2j+1\)
has \((q^{2j}-1)/(q-1)\) singular lines, applied also to the
perpendicular quotient of a line. For instance, in coordinates
\(x\cdot y+c z^2\), \(c\ne0\), count zeros first at \(x=0\)
and then at \(x\ne0\). This separates the two tables.
\end{proof}
\subsection{Two classes and two lengths}
Fix a based isomorphism as in the main theorem. For a simple
\(i\) in the Drinfeld center \(\mathcal Z=Z(\mathcal C)\) let
\(\chi_i\) be the ordinary character corresponding to its image
under the forgetful functor \(F\), and let \(d_i=\chi_i(1)\).
Write \(0\) for the unit label and \(e_i\) for a coordinate
vector on simples. We use the positive spherical structure
and the notation of \Aref{\S2}.
For each conjugacy class \(g^G\) there is a canonical simple
\(X_g\) of degree \(|g^G|\) and twist one. The \(\chi_{X_g}\)
contain the trivial character once, and no other simple has
this constituent. A product of canonical labels contains the label
of each class meeting the ordinary class product
\Aref{Proposition 22.1}. Use \(\deg\) for the linear extension
of dimension and \(\OO\) for the ring of algebraic integers.
The characters \(\lambda_i\) of the fusion ring of the center
satisfy
\[
 \lambda_{X_g}(i)=\chi_i(g),\qquad
 \lambda_i(X_g)=|g^G|\chi_i(g)/d_i.
\]
Thus the second scalar is a mean of the ordinary eigenvalues
of a class sum. Its variance vanishes for an individual lift,
that is, a simple \(i\) for which \(\chi_i\) is irreducible.
The challenge is to prove that such lifts exist for characters
of the right degrees. In particular a lift of the Steinberg character,
of degree \(q^{n^2}\), implies the main theorem by
\cref{BC:lem:table} and \cite[Proposition 1.1]{U}.
In proofs of recognition we can therefore assume the
center simple and derive a contradiction. When we need this
assumption we say so explicitly. Under this assumption its nonunit simples
have degrees greater than one and different from prime powers,
and \(|\lambda_i(Y)|<d_Y\) for all nonunit simples \(i,Y\)
by \cite[\S1]{U}.

Our classes come from transvections in \(C\) and negatives of
reflections in \(B\). In both cases they are transformations of rank
one after subtracting an appropriate scalar. This controls when a
product of their conjugates can meet a prescribed semisimple class.
The ordinary character calculation in \cref{Cycles:sec:ordinary}
treats both signs of a cycle. A negative cycle of length \(h>n/2\) acts on a \(2h\)-space by
norm-one multipliers over \(\FF_{q^h}\). The product condition
forces many moments on a signed column for this cycle to vanish.
For \(h=n\) a single such column suffices when \(n\) is a power
of two. When \(h<n\) the fixed complement gives two additional
terms in the moment equations. We prove they cancel on the tests
we require. The shorter cycle can then supply irreducible images
and hence zeros of the variance for the full cycle.

\subsection{Dependencies and reading guide}
The question and the first reduction and rotation formulas
are due to \cite[Conjecture 1.2 and Propositions 2.1 and 7.1]{PalcouxHexagon}.
We use the proofs of the categorical and local results in
\Aref{\S\S2--13}. For even normalizer indices, the common
column results and the complementary action we use
\cite[Parts I and II]{U}. We state the particular hypotheses
and conclusions where needed. The canonical product and the
dimension estimates are \Aref{Proposition 22.1 and Lemmas 22.2--22.3}.
The only use of recognition for a unitary group is the isomorphism
\(\PSp_4(3)\simeq\PSU_4(2)\) in the final section.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Range & Argument\\
\midrule
\(n\) a power of two, \(q^n\ge16\) & \cref{Pow:goal}\\
\(n\ge5,\ q>2\) & \cref{Cycles:goal,BC:goal}\\
\(n=3\) & \cref{R3:goal}\\
\(q=2,\ n\) prime, \(n\ge5\) & \cref{Pos:goal}\\
\(q=2,\ n=6\) or \(q=2,\ n\ge9\) outside powers of two & \cref{Bin:goal,End:goal}\\
Remaining small ranks and conclusion & \cref{End:sec:completion}\\
\bottomrule
\end{tabular}
\end{center}
The necessary column identities are stated in each part where they
are used. Notation for local parameters and degrees is set separately
in each part.
\subsection{How the vanishing moments are used}
For this illustration take the cyclic case of \cite[\S4.2]{U}.
Let \(T\) be the common cyclic centralizer of all nonidentity
elements in each of several cyclic Sylow subgroups with
normalizer index \(r\). Write \(R\) for the product of their
orders and \(d=[G:T]\). The column \(V\) associated to a character
\(\xi\) of prime order on one such subgroup, extended trivially
on its complement in \(T\), is an integral linear combination
of simples in the center. Its image is \(\Ind_T^G(1-\xi)\)
and its degree is zero. For a simple \(Y\)
put
\[
  {\mathfrak m}_V(Y)=\sum_i W_i\lambda_i(Y)
             =d_Y\lambda_Y(V),\qquad W_i=V(i)d_i.
\]
The second equality is symmetry of the modular matrix. Extend
the functional by linearity. Under the hypotheses of
\cite[Propositions 4.1--4.3]{U}, \(d\) divides this moment
in the ring \(\OO\) of algebraic integers. For the specified
character of prime order, the spectral estimate there gives
\(\lvert{\mathfrak m}_V(Y)\rvert\le 2r d_Y\) in every embedding.
At positions where \(\lambda_i(X)\) is a multiple of \(R\),
the corresponding term for \(X^j\) has a factor \(R^j\).
If this holds throughout the column, \(X\) is an actual
object, and \(2r(\deg X/R)^j<d\), then
\(\mathfrak m_V(X^j)=0\) by the algebraic norm since
\((d,R)=1\).

Suppose the support has \(r+1\) positions, their values
\(x_i=\lambda_i(X)\) are distinct, and the moments vanish
for \(0\le j<r\).
Testing the polynomial \(\prod_{k\ne i}(x-x_k)\) shows that
\[
              W_i\prod_{k\ne i}(x_i-x_k)
                ={\mathfrak m}_V(X^r)
\]
is independent of \(i\). In particular the unit, with \(W_0=1\),
normalizes the weights. This is why a single unknown eigenvalue
can often be determined by a divisibility argument. We shall
also apply interpolation to moments containing a second object,
obtaining a small degree bound for the variance as a polynomial
in \(x_i\). The proof for \(q=2\) needs additional information on
simple summands of \(X^2\).
\clearpage
\part{Ranks that are powers of two}
\section{One cycle is enough}\label{Pow:sec:intro}
\begin{theorem}\label{Pow:goal}
Suppose \(n\ge2\) is a power of two and \(G\) is a nonabelian
simple group of type \(B_n(q)\) or \(C_n(q)\). Assume
\(q^n\ge16\). Then for every complex fusion category \(\mathcal C\),
\[
       K_0(\mathcal C)\simeq R(G)\text{ as based rings}
       \quad\Longrightarrow\quad
       \mathcal C\simeq_\otimes\Rep_{\CC}G .
\]
\end{theorem}

In particular this includes \(q=2\) in every power of two
rank \(n\ge4\). For \(n=2\) the stated numerical condition
is just \(q\ge4\). We handle the remaining simple group in rank two at
\(q=3\) in the final section.

The same moment argument works in both types.
The class used in \(C\) consists of transvections, and the
one in \(B\) consists of negatives of reflections. At \(q=2\)
a divisibility argument using the unipotent series would
lose a factor of two. Instead we compute one eigenvalue by
counting reciprocal polynomials and compare the valuations
of two Vandermonde products. We give this argument in every
even field. We need no tables of ordinary characters.

\section{Ordinary characters for both signs of a cycle}
\label{Cycles:sec:ordinary}
We first give the ordinary character calculation for all the
cycles used in this paper. Let \(n\ge2,\ n/2<h\le n\) and
\(h\ge2\). A negative cycle has \(\eta=-1\), and a positive
cycle has \(\eta=1\). We use the latter only for odd \(h\).
Set
\[
 \begin{gathered}
   l=n-h,\quad r=2h,\quad M=q^h,\quad U=q^l,\quad
      H=(2,q-1),\quad A=MU,\quad a=MU^2,\\
   \pi=\{\ell\text{ prime}:\ell\ne p,\
       \ord_\ell(q)=h(3-\eta)/2\},\qquad
   R=\prod_{\ell\in\pi}(M-\eta)_\ell,\qquad t_h=(M-\eta)/H,\\
   Q_0=a^h,\quad B=\frac{\prod_{l<j\le n}(q^{2j}-1)}{M-\eta},
        \quad d=Q_0 B=a^r L,\qquad
   L=(1+\eta/M)\prod_{\substack{l<j\le n\\ j\ne h}}
                                           (1-q^{-2j}).
 \end{gathered}
\]
Thus the required order is \(2h\) for a negative cycle and
\(h\) for a positive one. We assume \(R>1\). It divides \(t_h\),
and \(\ell\equiv1\bmod r\) for each \(\ell\in\pi\), using the
oddness of \(h\) in the positive case.

\subsection{The long space and its centralizer}
We work in \(\Sp_{2n}(q)\) for \(C\) and in \(\SO_{2n+1}(q)\)
for \(B\) with \(q\) odd. On a nondegenerate \(2h\)-space take
a cyclic group \(S_0\) of order \(M-\eta\) as follows.
\begin{itemize}
\item For \(\eta=-1\) use \(E=\FF_{M^2}\), \(\bar x=x^M\),
and the multipliers \(z\) of norm one. In \(C\) take
\[
        (x,y)=\Tr_{E/\FF_q}(\gamma x\bar y),\qquad
              \bar\gamma=-\gamma,\quad\gamma\ne0 .
\]
The form is alternating also in characteristic two, by taking the
relative trace first. In \(B\) use the quadratic form
\(\Tr_{\FF_M/\FF_q}(x\bar x)\). It is of minus type, since
its number of zeros is
\(1+(M/q-1)(M+1)=q^{2h-1}-(q-1)q^{h-1}\).
\item For \(\eta=1\) use \(\FF_M\oplus\FF_M\), with \(z\in\FF_M^\times\)
acting by \((x,y)\mapsto(zx,z^{-1}y)\). In \(C\) take
\(((x,y),(u,v))=\Tr_{\FF_M/\FF_q}(xv-yu)\), and in \(B\)
take the split form \(\Tr_{\FF_M/\FF_q}(xy)\).
\end{itemize}
On the complementary space take the full group \(J_l=\Sp_{2l}(q)\)
or \(\SO_{2l+1}(q)\), respectively. Let \(\widehat T=S_0\times J_l\).
Write \(T\) for its image modulo scalars in \(C\), and for
\(\widehat T\cap G\) in \(B\).

In \(B\) the spinor character is nontrivial on \(S_0\) for
either sign. For a positive cycle the spinor norm on the general
linear group of a totally singular summand is determinant modulo
squares, hence on \(S_0\) it is the field norm modulo squares.
Indeed elementary matrices have odd order and scaling one
hyperbolic pair by \(c,c^{-1}\) has spinor norm \(c\), by two
reflections. For a negative cycle write a generator \(z=c/\bar c\).
Multiplication by \(z\) is the product of the involutions
\(x\mapsto z\bar x\) and \(x\mapsto\bar x\).
Their negative eigenspaces are \(cE_-\) and \(E_-\), where
\(E_-=\{x:\bar x=-x\}\). The product of the discriminants
has square class \(N_{\FF_M/\FF_q}(c\bar c)\), by the
determinant of multiplication on a trace form. This is nonsquare
since \((c\bar c)^{(M-1)/2}=z^{-(M+1)/2}=-1\).

\begin{lemma}\label{Cycles:lem:torus}
For each \(\ell\in\pi\) the primary subgroup \(P_\ell\) of \(S_0\)
maps isomorphically to a Sylow subgroup of \(G\), denoted by
the same letter. Put \(P=\prod_{\ell\in\pi}P_\ell\). Then
\(T\) is a direct product of \(P\) and a group of order prime
to \(R\). For each \(1\ne x\in P\) one has \(C_G(x)=T\).
The normalizer on any \(P_\ell\) acts by the \(r\) powers in
\(\Gamma=\langle q,-1\rangle\), realized simultaneously on \(P\).
One has
\[
           [G:T]=d,\quad d_p=Q_0,\quad d\equiv r\bmod R .
\]
\end{lemma}
\begin{proof}
The group order is \(q^{n^2}\prod_{j=1}^n(q^{2j}-1)/H\)
\cite{Carter}. Only \(j=h\) contributes at any \(\ell\in\pi\).
Together with the preceding spinor calculation this proves
the index and Sylow assertions. The direct product follows by
splitting off \(P\) in \(S_0\), since the scalar kernel or
spinor quotient has order prime to \(R\).

On the long space \(x\) is irreducible for \(\eta=-1\), and
is the sum of two inequivalent dual irreducibles for \(\eta=1\).
Indeed in the latter case inversion is outside the field powers
on each primary factor. The centralizer on this space consists
respectively of norm-one multipliers or of multipliers on one
summand paired with the contragredient on the other, by trace
duality. All have determinant one. In \(C\) an odd-order lift
cannot be conjugate to its negative when \(q\) is odd. These
observations give the centralizer. The eigenvalues allow only
the indicated actions, and all are realized. In \(C\) one
corrects Frobenius in the negative case by a multiplier of
prescribed norm, and in the positive case one interchanges
the two summands with a sign on one. In \(B\) one corrects
the determinant on the odd complement and the spinor norm on
\(S_0\).

Finally \(q^2\) has order \(h\) modulo each primary factor of \(R\),
and its \(h\) powers are distinct already modulo the prime.
The indices \(l<j\le n\) represent all residues modulo \(h\).
Thus the factors \(q^{2j}-1\) with \(j\ne h\) have product
\((-1)^{h-1}h\) modulo that primary factor, by factoring
\((X^h-1)/(X-1)\). The two remaining factors \(M+\eta,Q_0\)
are congruent to \(2\eta,\eta^h\), giving \(2h\) in both cases.
\end{proof}

\subsection{Class sums}
Take the following ordinary class sums \(K_e\) with common
class size \(D\), and put \(X_e\) for the corresponding
canonical simples. We call them letters when taking products.
\begin{itemize}
\item In \(C\), use the transvections
\(u_{e,w}:x\mapsto x+e(x,w)w\), \(w\ne0\), with \(e\) running
over representatives of the square classes. Transitivity on
nonzero vectors and uniqueness of unipotent lifts give one
class for each \(e\). We have \(D=(A^2-1)/H\), by identifying
vectors up to sign.
\item In \(B\), use the single class of negatives of reflections
whose even-dimensional hyperplane has sign
\(\epsilon=\kappa(-1)^n\), for \(\kappa\) the quadratic character
of \(\FF_q^\times\). The discriminant of the hyperplane is
a square, so the spinor norm is trivial. The centralizer in
the special orthogonal group is the orthogonal group of the
hyperplane, acting on the line by determinant. It surjects
onto the spinor quotient since even the special orthogonal
group of the hyperplane does. Thus the class remains a single
class in \(G\), with \(D=A(A+\epsilon)/2\).
\end{itemize}
Use \(K=\sum_e K_e\), and write \(\omega_\rho(K)\) for its
ordinary scalar on an irreducible \(\rho\). Put
\begin{equation}\label{Cycles:eq:beta}
 \beta=D-t_h a=
     \begin{cases}
       (\eta a-1)/H&\text{in }C,\\
       MU(\eta U+\epsilon)/2&\text{in }B .
     \end{cases}
\end{equation}
A product of fewer than \(r\) class elements acts as a scalar
on a subspace of codimension less than \(r\), by intersecting
the reflecting or fixed hyperplanes. In \(C\) we may take lifts.
Such a product has order prime to \(R\). Indeed a nontrivial
\(\pi\)-part would give \(2h\) eigenvalues outside \(\FF_q\),
counted with multiplicity.

\begin{lemma}\label{Pow:lem:poly}
In \(C\), fix \(1\ne x\in P\), using its odd-order lift, and
fix \(e\). Remove the factor \((Y-1)^{2l}\) from the polynomial
of \(u_{e,w}x\). For any monic reciprocal polynomial of degree
\(2h\) with constant term one, the number of transvections
giving that polynomial is \(t_h U^2\), with an additional
signed term \(\beta\) for the polynomial of \(x\) on the
long space.
\end{lemma}
\begin{proof}
Write \(w=w_1+w_2\) on the long space and the complement. The
rank-one determinant identity gives
\[
 \frac{\det(Y-u_{e,w}x)}{\det(Y-x)}
       =1-e\big(x(Y-x)^{-1}w,w\big).
\]
The term from \(w_2\) vanishes by alternation. The coefficients
subtracted from one at infinity are \(e(x^j w_1,w_1)\) for
\(j\ge1\). For a negative cycle they are
\(e\Tr_{E/\FF_q}(\gamma z^j w_1\bar w_1)\) with \(z\) the
multiplier of \(x\). They recover \(w_1\bar w_1\), by trace
duality and the basis \(z,\ldots,z^{2h}\). For a positive
cycle put \(w_1=(u,v)\). The coefficients are
\(e\Tr_{\FF_M/\FF_q}((z^j-z^{-j})uv)\). They recover \(uv\).
Indeed \(z+z^{-1}\) has degree \(h\), since any field power
fixing it sends \(z\) to \(z\) or \(z^{-1}\), and the latter
is impossible. For \(1\le j\le h\), division of \(z^j-z^{-j}\)
by \(z-z^{-1}\ne0\) gives monic polynomials of degrees
\(0,\ldots,h-1\) in \(z+z^{-1}\), by the two-term recurrence.

Including \(w=0\), these parameters give all \(M\) reciprocal
polynomials, since each parameter occurs and there are only
\(h\) free coefficients. Each nonzero parameter has \(M-\eta\)
choices of \(w_1\). For zero there are \(1\) and \(2M-1\)
choices respectively for negative and positive cycles.
Multiply by \(U^2\), remove \(w=0\) and divide by \(H\).
The correction to the common count is \((\eta M U^2-1)/H\).
\end{proof}

We also record the class information for later use. If the
order is divisible by a prime of \(\pi\), the reduced polynomial
above has an irreducible factor with a root of order divisible
by that prime. For a negative cycle this is one irreducible of
degree \(2h\), necessarily with norm-one roots. For a positive
cycle there are two dual irreducibles of degree \(h\). Indeed an
irreducible degree is a multiple of \(h\), and a self-reciprocal
irreducible is impossible since inversion would be a field
power at the chosen prime. Such polynomials are precisely the
\(\Gamma\)-orbits in \(S_0\) with nontrivial \(\pi\)-part.
On the long space each determines a single symplectic class.
In the positive case a choice of basis on one summand determines
a dual basis on the other. In the negative case trace duality
gives the above form with parameter \(\gamma\), since the
adjoint of the multiplier \(z\) is \(z^{-1}\). Two such forms
differ in their parameter by a norm.

\subsection{The ordinary character difference}
Let \(\widehat G\) denote the ambient symplectic or special
orthogonal group. For a character \(\theta\) of \(S_0\)
form the average of Deligne--Lusztig characters
\[
  \mathcal R(\theta)=\frac{1}{|W_l|}
     \sum_{w\in W_l} R^{\widehat G}_{S_0\times S_w}
                                  (\theta\boxtimes1),
\]
where \(W_l\) is the Weyl group of the complement and \(S_w\)
is a torus of type \(w\) there. Let \(R^0_h\) denote
\(\mathcal R(1)\) after descent in \(C\) or restriction in \(B\).
We will deduce integrality of the averages we use from ordinary
induction. In notation involving more than one sign we indicate
the choice of cycle separately.
For \(\nu\in\pi\), let \(R_\nu=|P_\nu|\), fix a faithful
character \(\xi\) of \(P_\nu\) and extend it trivially on
the direct complement in \(T\). We call its nontrivial powers
charges, identified up to \(\Gamma\). Put
\[
        \delta_h=\begin{cases}(-1)^h&(\eta=-1),\\1&(\eta=1).\end{cases}
\]

\begin{lemma}\label{Cycles:lem:ordinary}
For each nonzero charge exponent \(b\bmod R_\nu\) one has
\[
  D_b=\Ind_T^G(1-\xi^b)=R^0_h-\delta_h\varrho_b,
                  \qquad \varrho_b(1)=B .
\]
The \(\varrho_b\) are irreducible and orthogonal to \(R^0_h\).
They are distinct for different charge orbits, also across
primes. If there are at least two charge orbits in total,
then \(\omega_{\varrho_b}(K_e)=\beta\) for every \(e,b\).
The difference \(D_b\) has exactly \(r+1\) irreducible terms
with coefficients of absolute value one and distinct scalars
at \(K\). For \(h=n\), Steinberg occurs in \(R^0_h\)
with coefficient \(\delta_h\).
\end{lemma}
\begin{proof}
Work first in \(\widehat G\), reading \(\xi^b\) on \(S_0\).
We use the semisimple value formula \cite[Theorem 4.2]{DL},
the degree and scalar product formulas
\cite[Propositions 2.5 and 2.6]{GeckGuide}, and the trivial
and Steinberg character formulas and unipotent orthogonality
in \cite[Remark 4.1]{GeckGuide}.

In a scalar product involving a nontrivial charge, a Weyl
conjugator matching the parameters must preserve the long
space. It is detected by the unique Sylow \(\nu\)-subgroup
of the rational torus. On that space the rational Weyl group
is \(\Gamma\), the centralizer of the signed cycle on its
\(h\) positions. Exactly one field power, with inversion
allowed, matches charges in the same orbit, and none matches
different orbits. The number of conjugators between two
complementary Weyl elements averages to one over both elements,
by summing first over the conjugator. Torus orthogonality
gives norm one for the average at a nontrivial charge and
the asserted orthogonalities. The ratio of the degree formula
for each torus to that for its complementary torus in \(J_l\)
is \(\delta_h B\), since the long factor has split rank zero
or one, respectively. The complementary average is the
trivial character, so \(\mathcal R(\xi^b)(1)=\delta_h B\).

On the \(\nu\)-regular elements \(\mathcal R(1)\) and
\(\mathcal R(\xi^b)\) agree.
On an element \(xy\) with \(1\ne x\in P_\nu\) and \(y\)
of order prime to \(\nu\) in \(\widehat T\), their values are
\(r\) and \(\sum_{\gamma\in\Gamma}\xi(x)^{b\gamma}\).
Indeed conjugating the \(\nu\)-part into a torus forces
the long space, with the \(r\) possible actions on \(x\).
For each action fix one conjugator on that space. All other
choices differ by an element of \(S_0\), since the long
eigenlines form distinct reciprocal pairs over the algebraic
closure. If \(y=y_0 y_l\) in the two factors of \(\widehat T\),
the connected centralizer of the semisimple part of \(xy\)
is the product of the long torus and the connected centralizer
of the semisimple part of \(y_l\) on the complement. Thus
the factor \(|S_0|\) cancels in the value formula, the
torus Green function contributes one and \(\xi^b(y_0)=1\).
The remaining sum is exactly \(R^{J_l}_{S_w}(1)(y_l)\),
whose average is one even when \(y_l\) has a unipotent part.
Every element with nontrivial \(\nu\)-part
is conjugate to one of these elements. Ordinary induction
of \(1-\xi^b\) gives the same difference, since any conjugation
of \(xy\) into \(\widehat T\) normalizes the long primary
subgroup by comparison of centralizers. Thus
\[
   \mathcal R(1)-\mathcal R(\xi^b)
          =\Ind_{\widehat T}^{\widehat G}(1-\xi^b).
\]
All terms of \(\mathcal R(1)\) are unipotent, while
\(\mathcal R(\xi^b)\) is orthogonal to each unipotent
irreducible. Projecting the ordinary virtual character on the
right onto these two disjoint sets proves that both averages
are virtual characters. The norm and degree give irreducibility
after multiplication of the second by \(\delta_h\).

In \(C\) the parameters are trivial on the scalar kernel,
so these characters descend. In \(B\) the spinor twist
produces zero additional scalar products on restriction
to \(G\). Its torus parameter has order two on \(S_0\), whereas
the parameters used have odd order. Tensoring by the spinor
character twists the torus parameters by restriction, by the
semisimple value formula and triviality on unipotents.
Restriction commutes with the ordinary induction since
\(\widehat G=G\widehat T\). For \(h=n\) the Steinberg
coefficient follows from the torus scalar product with
Steinberg. Its restriction in \(B\) is Steinberg by the
building description, and its spinor twist pairs to zero.

For \(C\), take two distinct charges, possibly at different
primes. The difference \(f=\varrho_b-\varrho_{b'}\) vanishes
on \(\pi\)-regular elements and elsewhere depends only on
the \(\pi\)-part. This follows from the value formula just
proved, applied to the two induced differences. For
\(1\ne x\in P\) sum \(f(u_{e,w}x)\) over the transvections of
class \(e\). The polynomials with a nontrivial \(\pi\)-part
contribute zero in the common count of \cref{Pow:lem:poly}.
Indeed summing the two orbit sums on \(S_0\) gives zero
for each, their difference vanishes on its \(\pi\)-regular
part, and each of the remaining orbits has size \(r\).
The correction in that lemma gives exactly \(\beta f(x)\).
On \(P\setminus\{1\}\) the two irreducibles are, up to the
same sign, the two orbit sums. This uses the same value
formula on any nonidentity primary component of \(x\).
They are independent there, since a function supported at
one with zero trivial Fourier coefficient is zero. Comparing
the two coefficients proves the scalar formula.

In \(B\) use the semisimple value formula for a torus
\(S\) in a connected reductive group with rational points
\(J\). For \(w\) semisimple and \(C\) the rational points
of its connected centralizer, it gives
\[
 \frac{|w^J|R_S^J(\theta)(w)}{R_S^J(\theta)(1)}
     =\epsilon_J\epsilon_C
         \frac{|J|_p}{|C|_p}\sum_{v\in S\cap w^J}\theta(v).
\]
Here the signs are from rational split ranks. The Green
function at the identity contributes
\(\epsilon_C\epsilon_S |C|_{p'}/|S|\). Counting the
conjugators at each element of the intersection cancels
the full centralizer, without assuming it connected.

For our negative of a reflection the factor before the
sum is \(\epsilon A\). The long entry must be \(-1\)
and the charge is trivial on it. For \(l>0\) the other
entry is the negative of a reflection whose even hyperplane
has sign \(\eta\epsilon\), since the removed space has
sign \(\eta\). Its class size in \(J_l\) is
\(U(U+\eta\epsilon)/2\) and the corresponding factor
there is \(\eta\epsilon U\). The torus degrees in the
two Weyl averages are in constant ratio \(\delta_h B\),
and the complementary average gives the trivial character.
Thus the required scalar is \(\eta M\) times that class size.
For \(l=0\) the intersection has just one element when
\(\eta=\epsilon\) and is empty otherwise. Both calculations
give \eqref{Cycles:eq:beta}.

Finally \(D_b\) has squared norm \(r+1\) by reciprocity and
its values on \(T\). The product observation preceding
\cref{Pow:lem:poly} gives vanishing of the moments of
\(\omega_\rho(K)\) with weights \([D_b:\rho]\rho(1)\) in
degrees \(0,\ldots,r-1\). The unit has weight one and its
scalar is isolated by simplicity of \(G\). Vandermonde
inversion forces at least \(r+1\) scalars, exhausting the
squared norm.
\end{proof}

\subsection{A degree test for either sign}
\begin{lemma}\label{Cycles:lem:div}
Suppose \(q>2\). Require \(R>4n\) in \(C\) and
\(R>2n^2\) in \(B\). If \(\chi_i\) has no trivial constituent and
\(\lambda_i(X_g)\equiv |g^G|\bmod R\OO\) for all \(g\in G\),
then \(p\mid d_i\).
\end{lemma}
\begin{proof}
Recall \cite[Theorem 7.2]{U}.
Suppose the degree of \(i\) is prime to \(p\). For a Weyl
orbit \(\Omega\) of size \(b\), let \(s_\rho\) be the
dual semisimple parameter of each ordinary constituent
\(\rho\) of \(\chi_i\), on inflation to the simply
connected group. The average over these constituents
of \(b-\sum_{\lambda\in\Omega}\lambda(s_\rho)\),
with probabilities proportional to degree times
multiplicity, belongs to \(R\OO\). If \(R>2b\)
then every weight in the orbit is one at every parameter.

In fact all conjugates of the average divided by \(R\)
then have modulus less than one, so the average vanishes.
Each real part of a deficit is nonnegative, with equality
only for trivial values of every weight.

For \(C\) the dual is adjoint of type \(B\). The \(2n\)
nonzero weights of its natural representation detect the
identity, and \(R>4n\). For \(B\) use
the roots of the adjoint symplectic dual. The \(2n\)
long roots force each eigenvalue of a symplectic lift
to be a sign. If \(j\) reciprocal pairs have negative
sign, the deficit on the short roots is \(8j(n-j)\),
at most \(2n^2<R\). Its average
divided by \(R\) is both rational and an algebraic integer,
hence an integer. Thus every
deficit is zero, forcing a scalar lift and the trivial
adjoint parameter. In both types all constituents would
be unipotent. None is trivial by assumption, and all their degrees are
divisible by \(p\) by \cite[Lemma 7.3]{U}. This contradicts
the assumed degree.
\end{proof}

\section{A full negative cycle in power-of-two rank}
\label{Pow:sec:cycle}
We return to the assumptions of \cref{Pow:goal}. Apply
\cref{Cycles:sec:ordinary} with \(h=n\) and \(\eta=-1\).
Thus \(U=1,\ M=a=A,\ Q_0=Q\), where we write
\[
 A=q^n,\quad H=(2,q-1),\quad R=(A+1)/H,\quad r=2n,\quad
 Q=q^{n^2},\enspace L=(1-A^{-1})\prod_{j=1}^{n-1}(1-q^{-2j}).
\]
Then \(R\) is odd and \(R>r+1\). Indeed for \(n=2\) use
\(q\ge4\). For \(n\ge4\) use \(2^n>2n\) in even characteristic
and \(3^n>4n+1\) in odd characteristic.
Every prime \(\ell\mid R\)
has \(\ord_\ell(q)=r\), since \(q^n\equiv-1\bmod\ell\)
and \(n\) is a power of two. In particular \(\ell>r\),
and \(R\equiv1\bmod r\), hence \(R\ge 2r+1\).
Let \(\nu\) be the largest prime divisor of \(R\).
Writing \(R_\ell=(R)_\ell\) and \(k_\ell=(R_\ell-1)/r\),
we have \(k_\nu\ge2\), and \(k_\nu\ge3\) if \(R\) has
more than one prime divisor. Indeed in the latter case
failure would force both \(r+1\) and \(2r+1\) to be
prime. One of them is a multiple of three strictly
greater than three.

\begin{corollary}\label{Pow:lem:torus}
There is a cyclic torus \(T\le G\) of order \(R\) such that
\(C_G(t)=T\) for every \(1\ne t\in T\). Its normalizer acts
by the \(r\) field powers and its Sylow subgroups are Sylow
in \(G\) at their respective primes. Moreover
\[
     d=[G:T]=A^r L,\qquad d_p=Q,\qquad
          d\equiv r\pmod R,\qquad 1/2<L<1 .
\]
\end{corollary}
\begin{proof}
Every prime of \((A+1)/H\) has the required order, so \(P=T\).
Apply \cref{Cycles:lem:torus}. The bound follows from
\(A\ge16\) and
\(L>(1-1/A)(1-1/(q^2-1))>1/2\).
\end{proof}
Here \(t_n=R\). In \(C\), \(D=R(A-1)\) and \(\beta=-R\).
In \(B\), \(n\) is even so \(\epsilon=1\), \(D=RA\)
and \(\beta=0\). Since \(k_\nu\ge2\),
\cref{Cycles:lem:ordinary} gives, with \(R^0=R^0_n\),
\[
     D_a=\Ind_T^G(1-\xi^a)=R^0-\varrho_a,\qquad
    \varrho_a(1)=B=d/Q,\qquad \omega_{\varrho_a}(K_e)=\beta .
\]
Here \(a\) now denotes a nonzero charge exponent at \(\nu\).
The ordinary difference has \(r+1\) terms, including Steinberg,
with coefficients \(\pm1\) and distinct scalars at \(K\).
The product observation in \cref{Cycles:sec:ordinary} excludes
all nonidentity torus classes for lengths less than \(r\).

\section{The varying degree}
\label{Pow:sec:variable}
For the rest of Part I assume that the center is simple.
We recall the consequence of \cite[\S4]{U} used here.
Take all prime divisors of \(R\) in \cref{Pow:lem:torus}.
There are integral vectors \(V^\ell_a\) on the simples
of \(\mathcal Z\), indexed by nonzero exponent orbits
at each prime. Each has image \(\Ind_T^G(1-\xi_\ell^a)\).
A column has unit coefficient one, squared norm \(r+1\)
and pairings \(r\) with all different columns.
On the constant positions \(I\) write \(c_i\) for the
common nonzero coefficient. For all integral tests \(H'\),
\[
           d_i\equiv c_i\pmod R,\qquad
           \lambda_i(H')\equiv\deg H'\pmod{R\OO}.
\]
There is a set of varying rows, all of degree \(d_*\),
with a common eigenvalue \(\lambda_*(X_e)\) for each
letter, congruent to its degree modulo \(R\OO\).
Choose \(Z=V^\nu_a\) with \(a\) of additive order \(\nu\).
In the functional
\[
                   \mathfrak m_Z(J)=\sum_i Z(i)d_i\lambda_i(J)
\]
one can combine the varying contributions for words
in these letters into a single position \(*\).
The resulting integer weights \(W_i\) sum to zero with
no proper nonempty zero subsum, \(W_0=1\), and
\(|I|\le r\). The functional is divisible by \(d\)
on integral tests.

\begin{lemma}\label{Pow:lem:length}
Every constituent \(H'\) of every word of length
less than \(r\) in the letters satisfies \(\lambda_{H'}(Z)=0\).
In particular \(\mathfrak m_Z\) vanishes on such words.
\end{lemma}
\begin{proof}
By \cite[Proposition 4.3]{U} it suffices that \(2r A^{r-1}<d\),
with \(A-1\) available in place of \(A\) in type \(C\).
For \(n\ge8\) this follows from \(A\ge2^n>8n\) and
\(L>1/2\). For \(n=2\), use \(A\ge16\) and \(L>1/2\).
For \(n=4\) and \(q\ge3\), use \(A\ge81\).
For \(n=4,\ q=2\) we have
\[
 \frac{2r(A-1)^{r-1}}{A^r}
  = (15/16)^7
  < (15/16)^2(3/4)(63/64)=L .
\]
This strict inequality follows on cancelling two factors
and expanding the integer powers.
\end{proof}

\subsection{Odd fields}

Suppose \(q\) odd. For \(B_2\) we may use \(C_2\) by the
exceptional isomorphism. The hypotheses of \cref{Cycles:lem:div}
hold, since \(R\ge4n+1\) and \((3^n+1)/2>2n^2\) for
\(n\ge4\). Indeed nonunit constant positions have no trivial
constituent by canonical separation in \cite[Theorems 2.1 and 3.1]{U}.
The transitive case of the latter applies since \(T\) is cyclic.
Thus \(p\mid d_i\) on \(I\setminus\{0\}\).

Now \cite[Proposition 4.2]{U} with \cref{Cycles:lem:ordinary} gives
\begin{equation}\label{Pow:eq:lift}
 V^\nu_a=\sum_{i\in I}c_i e_i-e_{Y_a},\qquad
           \chi_{Y_a}=\varrho_a,\qquad d_*=B .
\end{equation}
In particular \(\lambda_*(X_e)=\beta\), where
\(\beta=-R\) in \(C\) and \(\beta=0\) in \(B\).

\subsection{Even fields}

Now \(G=C_n(q)\), \(H=1\), with a single transvection
letter \(X\). We prove \eqref{Pow:eq:lift} without using the
unipotent degree test. Write \(T=P_\nu\times L_\nu\). By \cite[Theorem 5.1]{U},
\(\chi_X(t)=0\) for \(1\ne t\in T\), since \(R\mid d_X\)
and \(d_X<d\).

We count all canonical multiplicities in \(X X_t\) together,
including those for \(t\) of mixed order.
For each \(1\ne v\in P_\nu\)
put \(x_v=\sum_{s\in L_\nu} e_{X_{vs}}\), with all these
canonical labels distinct by freeness of the normalizer.
This vector is fixed by the complementary action
\(S_{\nu'}\), being the sum over the classes of given
\(\nu\)-part up to conjugacy. Thus \(S x_v=S_\nu x_v\).
On canonical coordinates the latter is supported only on
classes meeting \(T\). Indeed \(S_\nu e_{X_v}\) is
principal, with canonical support among the \(\nu\)-elements.
For \(s\ne1\), \(C_G(s)=T\), so the \(\nu\)-block
of \(X_{vs}\) has exactly the canonical positions \(X_{ws}\),
\(w\in P_\nu\), by \Aref{Theorem 5.1}.
By the canonical formula, \(\chi_{x_v}\) therefore vanishes
outside classes meeting \(T\). Since \(\chi_X\) is zero on
the nonidentity elements of \(T\), we obtain
\[
 \sum_{s\in L_\nu}\sum_{[g]}[X X_{vs}:X_g]
    =\langle \chi_X\chi_{x_v},1\rangle_G
    =\frac{d_X |L_\nu| d}{|G|}
    =|L_\nu|(A-1).
\]
For each \(vs\) the ordinary product reaches \(A-1\)
distinct characteristic polynomials by \cref{Pow:lem:poly}.
Hence there are at least \(A-1\) canonical summands
by \Aref{Proposition 22.1}. Equality in the sum forces
equality individually, with one summand per polynomial.
The same argument starting at any other prime dividing
\(R\) covers every \(1\ne t\in T\). In particular the
matrix \(([X X_t:X_s])_{t,s\in\mathcal T}\) on nonidentity
torus classes has zeros on the diagonal and ones elsewhere.
Here we use uniqueness of the class for each irreducible
polynomial and \(H=1\).

It follows from \cite[Theorem 5.1]{U} that
\(\lambda_*(X)=-R\). To recall the argument, for two
charge orbits \(a,b\) at \(\nu\), the quadratic form of
the canonical multiplication matrix on the vector
\((D_a-D_b)(t)\) is \(-2R\). Its coordinate sum is zero
and its squared norm \(2R\). The local compression identifies
that form with \(2\lambda_*(X)\).
Write \(z_i=1+\lambda_i(X)/R\), including the star.
These are integers by the congruences and rationality of
the involution class. We have \(z_0=A,\ z_*=0\), and
\(|z_i|<A\) off the unit by \Aref{Lemma 2.1}.
By \cref{Pow:lem:length} the moments in \(z\) vanish for
orders less than \(r\). The moment of order \(r\) is divisible
by \(d\), since \(d\) is prime to \(R\).
Thus \cite[Lemma 6.1]{U} applies. Explicitly the \(r+1\)
coordinates are distinct and the numbers
\[
                    W_i\prod_{j\ne i}(z_i-z_j)
\]
are nonzero and independent of \(i\). Comparing the unit
with the star, every other factor has
\(v_2(A-z_j)=v_2(z_j)\). The common factor \(A\) has
the same valuation in the two products. Hence
\(v_2(W_*)=v_2(W_0)=0\), which gives \(2\nmid d_*\).
We now obtain \eqref{Pow:eq:lift} from \cite[Proposition 4.2]{U}
and \cref{Cycles:lem:ordinary} over even fields too.

\section{Signs and the Steinberg lift}
We return to both field parities. Write \(\beta=-R\)
in \(C\), including all even fields, and \(\beta=0\)
in \(B\) over odd fields. Thus for every letter \(X_e\)
the coordinates
\[
                  z_i^{(e)}=(\lambda_i(X_e)-\beta)/R
\]
take the values \(A\) and zero at the unit and star,
respectively. The mixed moments of total degree at most
\(r-1\) vanish by \cref{Pow:lem:length}. When there are two
letters, the coordinates coincide. Indeed they must be
affine functions of one another by the product dimension
argument after \cite[Lemma 8.1]{U}. The two prescribed values
then give equality. Thus their common value \(z_i\)
is rational, since the sum of the classes is invariant
under powering by units at the group exponent. The
congruence gives integrality. The same holds for a
single letter by the powering property. In every case
\(|z_i|<A\) off the unit, by the strict bound in the
simple center.

We verify the remaining hypotheses of \cite[Lemmas 6.1--6.2]{U}.
As in the even case the order \(r\) moment is divisible
by \(d\). Every constant coefficient is therefore a sign,
and the \(r+1\) coordinates are distinct. The following
use of the compression is independent of the preceding
calculation over even fields. For distinct charges \(a,b\)
at \(\nu\), let \(x(D_a)=\sum_{[g]}D_a(g)e_{X_g}\).
All its entries are nonnegative real numbers because the
normalizer contains inversion. Thus for any letter
\[
  0\le\langle X_e x(D_a),x(D_b)\rangle
      =\sum_{i\in I}c_i^2\lambda_i(X_e)
      =R\sum_{i\in I}z_i+r\beta ,
\]
by \cite[Theorem 5.1]{U} and \eqref{Pow:eq:lift}. It follows
that \(\sum_{i\in I}z_i\ge0\). Finally a primitive prime
divisor of \(p^{2nf}-1\) exists by \cite{Zsig}, since
\(2nf\ge4\) and is divisible by four. It divides \(R\).
Together with \cref{Pow:lem:torus} and \(d_*=B\) this verifies
all the conditions. Thus some nonunit constant coordinates
are positive and others negative.

Apply \cite[Proposition 8.2]{U} to the union of the letter
classes. It is inverse closed. The ordinary class scalar
of \(\varrho_a\) on this union is the number of letters
times \(\beta\). The signed moments through \(r-1\)
were proved in \cref{Pow:lem:length}, and
\(2(r-1)-\lceil(r-1)/2\rceil\ge r\). The corresponding
ordinary products of length less than \(r\) miss the
nonidentity torus classes by the fixed-space arguments of
\cref{Cycles:sec:ordinary}. The two signs place constant positions
on both sides of the ordinary scalar. To recall why this
is sufficient, the variance of the ordinary class scalars
on each \(\chi_i\) is quadratic in their mean, and
vanishes at the unit and the star. Nonnegativity on the
two sides forces that quadratic to vanish identically.
The distinct ordinary terms of \(R^0\) therefore lift
individually. In particular Steinberg lifts by
\cref{Cycles:lem:ordinary}. Its degree is \(Q>1\), a prime power.
This contradicts simplicity of \(\mathcal Z\) by
\Aref{Lemma 2.1} and proves \cref{Pow:goal}.
\clearpage
\part{Individual lifts from a shorter negative cycle}
\section{The lifting problem}
By an individual lift of \(\rho\in\Irr G\) we mean a
simple \(i\) of \(\mathcal Z\) with \(\chi_i=\rho\).

Use the negative cycle of length \(s\) in \cref{Cycles:sec:ordinary}.
Thus the complementary group in \(\widehat T\) has rank
\(n-s\) and \(R^0_s\) is the average at the trivial character
defined there. We are concerned with the constant positions of
the signed columns of \cite[\S4]{U}.

\begin{theorem}\label{Cycles:goal}
Let \(q>2\), let \(s\ge4\) be a power of two and
\(s<n<2s\). In type \(B\) for odd \(q\), assume also
\((q^s+1)/2>2n^2\).
Every constituent of \(R^0_s\) has an individual lift of
twist one. More precisely, \(R^0_s\) has \(2s\) distinct
terms of coefficients \(\pm1\). Its signed lifts are the
constant part of the columns described in
\cref{Cycles:prop:column}. On those columns \(F\) carries each
nonzero position to a distinct irreducible.
\end{theorem}

This is a statement about an arbitrary categorification.
It does not assume that the center is simple. In type
\(B\) the additional inequality holds for \(s\ge8\) or
\(q\ge5\). The role of these lifts is to give zeros of
a variance on the columns for a different cycle length.
We include the comparison for general lengths below.

The conceptual issue is that, when \(s<n\), the centralizer
is no longer just a torus. The moment equations acquire
two extra evaluations, with opposite weights. We leave both
evaluations unknown. A divisibility argument first controls
their denominators and then forces equality by comparing
distances to a collection of distinct integers. In particular
we do not need a classification of small ordinary characters
or a determination of the ordinary image of a transvection
or reflection label.

\section{Signed columns for a negative cycle}
\label{Cycles:sec:columns}
In Part II use \cref{Cycles:sec:ordinary} with \(\eta=-1\).
In particular \(R\) is the product of the primary factors of
\(M+1\) at primes for which \(q\) has order \(2h\), and
\(t_h=(M+1)/H\). Write \(e_i\) for a coordinate vector
on the simples of \(\mathcal Z\), and \(0\) for the unit.

\begin{proposition}\label{Cycles:prop:column}
Suppose \(q>2\), \(R>4n\) in \(C\), \(R>2n^2\) in \(B\).
Let \(\nu=\max\pi\). For \(h<n\) suppose
\[
     \nu>r+1,\qquad k_\nu=(R_\nu-1)/r\ge2,
      \qquad k_\nu\ge3\ \text{if }|\pi|>1 .
\]
For \(h=n\) the bound on \(R\) above suffices.
Then there are integral columns at \(\nu\) indexed as in
\cref{Cycles:lem:ordinary}, of the form
\[
   V_b=C-(-1)^h e_{Y_b},\qquad
   C=\sum_{i\in I}c_i e_i,\qquad
   c_0=1,\quad\sum_{i\in I}c_i^2=r,\quad c_i\ne0.
\]
Here \(I\) is the common set of nonzero constant rows,
\(Y_b\notin I\), \(\chi_{Y_b}=\varrho_b\), and every
position has twist one. For \(i\in I\) one has
\[
 d_i\mid c_i d,\qquad d_i\equiv c_i\bmod R,\qquad
             \lambda_i(J)\equiv\deg J\bmod R\OO
\]
for any integral linear combination \(J\) of simples.
Every position in \(V_b\) satisfies
\(\langle\chi_i,D_b\rangle_G=V_b(i)\). Moreover
\begin{equation}\label{Cycles:eq:whole}
          d\mid \sum_i V_b(i)d_i\lambda_i(J)
                         \quad\text{in }\OO.
\end{equation}
The vector \(V_b\) belongs to the span of the translates
of the \(e_{X_t}\), \(1\ne t\in P_\nu\), under the local
modular action at \(\nu\). For \(h=n\), \(F(C)=R^0_h\).
\end{proposition}

\begin{proof}
Use \cite[Theorems 2.1, 3.1 and 3.3 and Propositions 4.1--4.2]{U},
and \cite[Corollary 4.5]{U} for \(h=n\). In the latter case
\(T\) is cyclic, so the centrality condition in
\cite[Theorem 3.1]{U} holds even at a lone transitive prime. Also \(R>2r\) implies \(k_\nu\ge2\)
since only the prime \(r+1\) can give just one orbit,
and the scalar products of \cref{Cycles:lem:ordinary} hold
across the full list.
These results give the claimed columns and conclusions
under the ordinary induction condition of \cref{Cycles:lem:ordinary},
provided the nonunit constant rows have degree divisible
by \(p\), and \(Q_0>2r(1+\sqrt\nu)\) in the noncyclic case.
For the latter, \(l\ge1\), \(h\ge2\), \(\nu\le M+1\)
and \(Q_0\ge (9M)^h\), which suffices.
The span assertion is the generation argument of
\Aref{\S8}. In applying \cite[\S4]{U}, the single transitive
prime, if it occurs for \(h<n\), has a second prime with precisely
the same centralizer by the assumption on \(\nu\).

For the degree condition apply \cref{Cycles:lem:div}, since
canonical separation in the cited array theorems excludes
the trivial constituent on a nonunit constant position.
\end{proof}

\section{Two extra evaluations and different lengths}
\begin{lemma}\label{Cycles:lem:extra}
Under the assumptions of \cref{Cycles:prop:column}, take
\(b\) of additive order \(\nu\) and \(t\) of order
\(\nu\) in \(P_\nu\). There is a label \(J'\) of degree
\(d\) with \(\chi_{J'}=\chi_{X_t}-\chi_{V_b}\).
For
\[
                      E=V_b+e_{J'}-e_{X_t}
\]
one has \(|\lambda_j(E)|\le4r\) in every embedding.
Consequently for any expression \(J=\sum m_j e_j\)
with coefficients in a number field,
\begin{equation}\label{Cycles:eq:bound}
 \left|\sum_i E(i)d_i\lambda_i(J)\right|
                              \le 4r\sum_j|m_j|d_j .
\end{equation}
When the sum on the left is rational and the coefficients
\(m_j\) are rational, \(4r\) can be replaced by
\(2r\nu/(\nu-1)\).
\end{lemma}
\begin{proof}
Use \Aref{Theorem 11.2 and Proposition 11.3}, applicable
to the arrays of \cite[Theorems 2.1, 3.1 and 3.3]{U}, as explained in
\cite[Proposition 4.2]{U}. They give a signed position
\(f_{b,t}\) with the displayed difference of ordinary
characters. Since \(\deg V_b=0\), this is a positive
coordinate of degree \(d\). The spectral formula there
is zero or an orbit sum of
\[
       (\zeta^{a\gamma}-1)(\zeta^{c/\gamma}-1)
\]
over \(r\) elements \(\gamma\) of the local normalizer
image, with \(\zeta\) of order \(\nu\) and \(a,c\)
nonzero modulo \(\nu\). Indeed only a twist of full
local order can contribute, and the first nonzero
digits of its contributing pairs are fixed up to
reciprocal scaling. The formula uses no parity condition.
This gives the bound by \(4r\), and on averaging over
Galois each summand has mean \(\nu/(\nu-1)\) or twice
that. Finally use
\(d_i\lambda_i(j)=d_j\lambda_j(i)\).
\end{proof}

\begin{lemma}\label{Cycles:lem:perp}
Columns as in \cref{Cycles:prop:column} for different lengths
\(n/2<h\le n\) are perpendicular, and have at least
one common nonunit position.
\end{lemma}
\begin{proof}
Each centralizer order omits all the chosen primes of the
other length. Indeed the order of the field modulo such
a prime is twice that other length, and the complementary
rank is less than either length. Each \(e_{X_t}\) at the
first length is thus fixed by the local group at the
second prime, by \Aref{Lemma 3.1(2)}. This extends to the
first column by the span assertion and commutation of
the local groups. No \(e_{X_t}\) at the second length
belongs to its support since these labels have degrees
divisible by the first prime, and the first column lies
in the principal block of degree prime to it. Apply the
span assertion in the opposite direction. Perpendicularity
and the unit coefficients give the claim.
\end{proof}
\section{A short cycle of length a power of two}\label{Cycles:sec:short}

For the rest of Part II let \(h=s\) under the assumptions of \cref{Cycles:goal}. Thus \(R=t_s\), since \(2s\) is a power of
two and \(t_s\) is odd. We have \(R>4n\) since
\((3^s+1)/2>8s\). The numerical hypotheses at \(\nu\)
in \cref{Cycles:prop:column} hold. We include the details.

\begin{lemma}\label{Cycles:lem:largest}
For \(q\ge2\), \(s\ge4\) a power of two, the largest
prime \(\nu\) of \(R=(q^s+1)/(2,q-1)\) is greater than
\(r+1\). If \(R\) has at least two prime divisors,
then \(k_\nu\ge3\).
\end{lemma}
\begin{proof}
Every prime of \(R\) is \(1\bmod r\). If the largest
is \(r+1\), then \(R=(r+1)^b\) with \(b\ge1\).
A primitive prime divisor of \(p^{rf}-1\) exists by
\cite{Zsig}. It divides \(R\), so \(rf\mid r\) and
\(q=p\). As \(r+1\) is prime, \(r=z^2\) for a power
of two \(z\ge4\). For \(p=2\) this is impossible
since the order of \(2\bmod(z^2+1)\) divides
\(4\log_2 z<z^2\).

Now \(p\) is odd. The equation
\((q^{s/2})^2+1=2(1+z^2)^b\) forces one coordinate of
\((1+\mathrm i)(1+\mathrm i z)^b\) to equal \(1\)
or \(-1\). Indeed in the Gaussian integers the two
factors on the left are coprime away from the prime
above two, so all copies of a given prime above
\(1+z^2\) occur on the same side. But both coordinates
differ from one by integers of exact two-adic valuation
\(v_2(b)+v_2(z)\). The linear terms are \(\pm bz\),
and the terms of order \(j\ge2\) have valuation at least
\(v_2(b)-v_2(j)+jv_2(z)>v_2(b)+v_2(z)\).
This excludes both values. Finally \(r+1,2r+1\)
cannot both be prime since one is divisible by three
and both exceed three.
\end{proof}

We have \(a\ge3^{s+2}\) and \(9/10<L<1\) by summing
the geometric tail for \(j\ge2\). Fix the exponent
\(b\) and \(t\) of \cref{Cycles:lem:extra}. On the original
positions \(I\cup\{*\}\), where \(*=Y_b\), use weights
\(W_i=c_i d_i,\ W_*=-B\), and put
\[
 y_{i,e}=\frac{\lambda_i(X_e)-\beta}{R},\quad
 z_e=\frac{\lambda_{X_t}(X_e)-\beta}{R},\quad
 z'_e=\frac{\lambda_{J'}(X_e)-\beta}{R},\quad
 \Delta_e=z_e-z'_e .
\]
Thus \({\bf y}_0=(a,\ldots,a)\), \({\bf y}_*=0\).
For a polynomial \(P\) in the coordinates let
\[
  \mathcal M(P)=
   \sum_{i\in I\cup\{*\}} W_i P({\bf y}_i)
                 +d\big(P({\bf z}')-P({\bf z})\big).
\]
The coordinates \(y_{i,e}\) belong to \(\OO\).
From \eqref{Cycles:eq:whole} and \((R,d)=1\), for a monomial
\(P\) and any integral central fusion test \(J\) we have
\begin{equation}\label{Cycles:eq:wholeP}
       d\mid\sum_i W_i P({\bf y}_i)\lambda_i(J).
\end{equation}
Also, if the monomial \(P\) has degree \(j\), then in every embedding
\begin{equation}\label{Cycles:eq:boundP}
                    |\mathcal M(P)|\le4r a^j.
\end{equation}
Indeed use \eqref{Cycles:eq:bound} with the product of the
\((X_e-\beta\mathbf1)/R\). Each factor has sum of absolute
coefficients weighted by dimension equal to
\((D+|\beta|)/R=a\), and this norm is submultiplicative.

\begin{lemma}\label{Cycles:lem:mixed}
For \(0\le j<r\) all the moments in \eqref{Cycles:eq:boundP}
vanish. The original points are on the line through
the origin and the unit point. If the two extra points
are distinct, they too lie on this line. The \(y_{i,e}\)
and \(\Delta_e\) are rational integers. The common
denominator \(m\) of the two extra points divides
\(R/R_\nu\), and \(m^{r-2}\mid\Delta_e\).
\end{lemma}
\begin{proof}
First \(R z_e+\beta=\chi_{X_e}(t)\) is rational since
it lies in the \(\nu\)-th cyclotomic field and, by
symmetry and the canonical formula, also in the field
of roots of unity of the order of the class element of
\(X_e\), prime to \(\nu\). This holds on all of \(P_\nu\)
with the corresponding cyclotomic fields. Thus the
restriction of \(\chi_{X_e}\) to \(P_\nu\) has constant
multiplicities on characters of any fixed order.
Only the faithful characters contribute to the difference
between the degree and the value at \(t\) of order \(\nu\).
Their sum at \(t\) is \(-R_\nu/\nu\), and their number
is \(\varphi(R_\nu)\). Hence \(R_\nu\mid D-\chi_{X_e}(t)\).
In particular the least common denominator \(m\) of
all \(z_e\) divides \(R/R_\nu\).

The degree equation gives the moment of order zero.
In degree one \(\mathcal M=0\) by
\(\chi_{J'}=\chi_{X_t}-\chi_{V_b}\) and the canonical
formula. Consequently every \(\Delta_e\) is an algebraic
integer by \eqref{Cycles:eq:wholeP}. Suppose the moments vanish
through order \(k\), with \(1\le k<r\).
For every monomial \(P\) of degree at most \(k\),
\(P({\bf z}')-P({\bf z})\) is integral by \eqref{Cycles:eq:wholeP}.
We claim
\begin{equation}\label{Cycles:eq:denom}
                          \Delta_e\in m^{k-1}\OO .
\end{equation}
At a place over a prime dividing \(m\) choose a coordinate
\(z_c\) with \(m z_c\) a unit. In
\((z_c-\Delta_c)^k-z_c^k\) the first difference term
\(-k\Delta_c z_c^{k-1}\) has strictly smallest valuation
when \(\Delta_c\ne0\), since \(k\) is a unit. It must
be integral. Now use the mixed difference
\(z'_e(z'_c)^{k-1}-z_e z_c^{k-1}\).
The term \(z_e((z'_c)^{k-1}-z_c^{k-1})\) is integral
by the bound just proved, giving the claim for every \(e\).

Thus in degree \(k+1\), \(m\mathcal M(P)/d\) is integral
by expanding the difference and using \eqref{Cycles:eq:wholeP}.
If \(k+1<r\), the absolute value of each conjugate is
at most
\[
         \frac{4r m}{La}\le
         \frac{4r}{\nu L}\frac R a<1,
                \qquad R/a\le\frac{1+1/M}{q^{2l}} .
\]
The norm gives zero, completing the induction.

Only type \(C\) at odd \(q\) needs a collinearity argument.
The original weights are \(c_i^2\) modulo \(R\) on \(I\),
of sum \(r\) in these representatives. Also
\(B\equiv d\equiv r\bmod R\) since \(s\) is even.
The only proper nonempty zero subsums of the augmented
weights are the original set and the pair \(d,-d\).
Indeed a subsum of the original weights congruent to \(r\) or
\(-r\) must be \(B\) or \(-B\) by \(R>2r\), and \(B<d\).
Group coinciding points and delete the extra pair if
it agrees. The remaining weights are nonzero, since
the original points include both the origin and
\({\bf y}_0\).

There are at most \(r+3\) distinct points. If they are
not collinear, one can separate a point by a polynomial
of degree at most \(r-1\). If a line contains at least
\(r+1\) points, choose a point off it and use that line
and at most one more avoiding the chosen point.
Otherwise choose any point, grouping the others by
direction from it. There are at most \(r-1\) in each
group, and at most \(r+2\) altogether. They can be
partitioned into at most \(r-1\) singletons or pairs
from different groups. For a majority group, pair it
against the rest. Otherwise arrange the groups consecutively
and pair the two halves in order, leaving one unpaired
if the total is odd. Use one line for each piece avoiding
the chosen point. Multiplication of the line equations
contradicts the moments.

The \(y_{i,e}\) are now integers since powering permutes the
ordinary classes in question and hence Galois conjugation
preserves their common scalar. This holds also in the
one-letter cases. The degree-one moment now gives
rationality of \(\Delta_e\), and \eqref{Cycles:eq:denom} gives the asserted
divisibility.
\end{proof}
\subsection{Separation and cancellation}

Write \(y_i\) for the common coordinate on an original
position. Fix a letter and use \(z,z',\Delta\) for the
corresponding additional coordinates and their difference.
We first record a uniform lower bound.

\begin{lemma}\label{Cycles:lem:ratio}
For \(\gamma=167/100\) one has
\((1-\gamma)a<y_i<a\) off the unit, and
\(|z|,|z'|\le a\).
\end{lemma}
\begin{proof}
The absolute bounds follow from the character estimate
and \((D+|\beta|)/R=a\). For an original nonunit the
upper bound is strict by the absence of a trivial
constituent and simplicity of \(G\).
In \(C\), average the character ratio over the nonidentity
elements of the additive group of transvections in one
direction. The common ratio is at least \(-1/(q-1)\)
by the dimension of its fixed space, giving the lower bound.

In \(B\) let \(u=-r_w\) be the negative of a reflection.
Take a hyperbolic plane perpendicular to \(w\), with
singular lines spanned by \(e,f\) and orthogonal complement
\(W\). The unipotent radical \(N\) for the line of \(e\)
is the additive group of \(W\). Together with its opposite
it generates \(G\). Indeed they contain all root groups
involving the first coordinate, with both signs. Their
Weyl representatives supply interchanges with that
coordinate and its sign change, hence all root groups.
The two radicals are conjugate, so the \(N\)-fixed part of
a nontrivial irreducible has dimension at most half its degree.

On other weight spaces \(u\) permutes the weights as \(r_w\)
on \(W\), since \(u\) acts by \(-1\) on \(e\).
Multiplicity is constant on nonzero vectors of given norm.
Indeed Witt extension gives transitivity, and on a
nondegenerate part perpendicular to a given vector one
can correct determinant and spinor norm. This applies also
to a singular vector since the rank here is at least five.
The fixed fraction in each such orbit is at most
\[
   \frac{q^{2n-3}+(q-1)q^{n-2}}
        {q^{2n-2}-q^{n-1}-1}<34/100
\]
by the vector counts on \(w^\perp\cap W\) and \(W\).
For the inequality use \(q\ge3,\ n\ge5\), with \(q\ge5\)
if \(n=5\) by the hypothesis on \(R\). The moved weight
spaces contribute zero to the trace. The absolute
character ratio is thus less than \(67/100\), which
implies the result.
\end{proof}

\begin{lemma}\label{Cycles:lem:distinct}
There are \(r\) constant positions with \(c_i=\pm1\),
and all \(r+1\) original coordinates are distinct.
Moreover
\[
        N=\frac1d\prod_{i\ne0}(a-y_i)\in\ZZ_{>0},
   \qquad N\le\gamma^{r-1}/L<R,\qquad
                 Q_0\mid\prod_{i\in I}y_i .
\]
\end{lemma}
\begin{proof}
In \eqref{Cycles:eq:wholeP} take the polynomial vanishing
simply on the distinct coordinates other than \(a\).
Its value at \(a\) is a positive multiple of \(d\).
If at most \(r-1\) factors occur, this value is at most
\(a^{r-1}\gamma^{r-2}<d\), since the origin occurs,
\(\gamma^2<3\) and \(a\ge3^{s+2}\). This forces \(r\)
factors, exhausting the norm \(\sum_{i\in I}c_i^2=r\).
The bound for \(N\) follows from the same estimate, using
\((10/9)\gamma^7<3^4/2\) and \(\gamma^2<3\).
Taking the polynomial vanishing on \(I\) gives the last
divisibility since the weight at the origin is \(-B\).
\end{proof}

\begin{lemma}\label{Cycles:lem:distance}
Let \(b_1,\ldots,b_r\) be distinct rational integers,
including zero, and let \(w\) be real. Order the distances
\(|w-b_i|\) as \(D_1\le\cdots\le D_r\). For any prime \(p\),
\[
            \prod_{b_i\ne0} (|b_i|)_p
                        \le 2^{r-1}\prod_{j=2}^r D_j .
\]
\end{lemma}
\begin{proof}
Order the \(p\)-parts increasingly, giving zero the
formal \(p\)-part \(+\infty\). Among the \(j\) nearest
integers, at most one has \(p\)-part greater than
\(2D_j\). Otherwise the smaller of two such powers
would divide a nonzero difference of absolute value at
most \(2D_j\). Thus the \((j-1)\)-st smallest \(p\)-part
is at most \(2D_j\), proving the result.
\end{proof}

\begin{theorem}\label{Cycles:thm:cancel}
The two additional points coincide. Hence
\[
              \sum_i W_i y_i^j=0\quad(0\le j<r).
\]
\end{theorem}
\begin{proof}
Suppose \(\Delta=z-z'\ne0\) for the chosen letter.
In particular \(|\Delta|\ge m\) by \cref{Cycles:lem:mixed}.
By \cref{Cycles:lem:distinct,Cycles:lem:distance}, applied to the
\(r\) original points other than the unit, we have
\begin{equation}\label{Cycles:eq:distlow}
  a^{s-1}\le 2^{r-1}|\Delta|
               \prod_{\substack{i\ne0\\y_i\ne z}}|z-y_i|.
\end{equation}
Indeed the shortest distance, if nonzero, is at least
\(1/m\). The other factors include the distance from
zero unless that point has been omitted.

Use the polynomial
\[
          P(T)=(T-z')\prod_{\substack{i\ne0\\y_i\ne z}}(T-y_i)
\]
of degree \(r+1\) or \(r\). In \(\mathcal M(P)\)
only \(a,z\) can contribute. At \(z\) the absolute
weight is at least \(d(1-1/r)\). In fact on \(I\),
\(d/W_i\) is an integer congruent to \(r\bmod R\),
so has absolute value at least \(r\) since \(R>2r\).
Also \(B<d/r\). If \(z=a\) then the coordinate \(a\)
is counted separately below, with its original unit
weight. The contribution from that unit weight is at
most \(2aNd\), since any omitted factor at \(a\) is
a positive integer. The coefficient just below the
leading one in the degree \(r+1\) case has absolute
value at most \(ra\). By \cref{Cycles:lem:mixed} and
\eqref{Cycles:eq:boundP},
\[
 |\mathcal M(P)|\le4r(1+r)a^{r+1},\quad
 |\Delta|\prod_{\substack{i\ne0\\y_i\ne z}}|z-y_i|
          \le C_r a,\qquad
  C_r=\frac{80}{63}\big(2\gamma^{r-1}+4r(1+r)\big).
\]
But \(2^{2s-1}C_{2s}<3^{(s+2)(s-2)}\le a^{s-2}\)
for \(s\ge4\). Indeed \(C_8<500\), and in increasing
\(s\) by one the left side grows by a factor less than
\(12\), the right by \(3^{2s+1}\). This contradicts
\eqref{Cycles:eq:distlow} and proves the theorem.
\end{proof}
\section{The spectrum and the variance}\label{Cycles:sec:variance}

\begin{lemma}\label{Cycles:lem:coordinates}
We have
\[
              W_i\prod_{j\ne i}(y_i-y_j)=d,\qquad
                      \prod_{i\in I}|y_i|=Q_0 .
\]
Every \(y_i\) on \(I\) is a signed power of \(q\).
In particular \(U^2\) and \(-U\) occur.
\end{lemma}
\begin{proof}
By \cref{Cycles:thm:cancel} the derivative products in the
first formula all equal \(Nd\). Indeed each is the
weighted sum of the values of a monic polynomial of
degree \(r\), and they agree at the unit with the
definition of \(N\). Modulo \(R\) we have \(W_i\equiv1\)
on \(I\). Applying Newton's identities to the \(r\)
coordinates there gives
\[
        \prod_{i\in I}(T-y_i)\equiv T^r-a^r
                              \equiv T^r-1\pmod R ,
\]
since the first \(r-1\) power sums vanish modulo \(R\),
all primes of \(R\) exceed \(r\), and \(a\) is a root.
Differentiating at \(a\) and including the factor
\(a-y_*\) gives \(Nd\equiv r\equiv d\bmod R\).
Thus \(N=1\) by \cref{Cycles:lem:distinct}. At \(*\) we get
the second formula.

All absolute values on \(I\) are now powers of \(p\).
A primitive prime divisor of \(p^{fr}-1\) exists by
\cite{Zsig} and divides \(R\). At this prime \(y_i^r\)
is one, so the exponent of \(p\) is divisible by \(f\)
since \(r\) is even. Thus \(y_i=\pm a/q^j\) with
\(0\le j\le s+2l\). For a negative coordinate
\(j\le n\), since otherwise a primitive prime of
\(q^{2j}-1\) would divide \(a-y_i\), impossible by
the factors of \(d\).

At the prime of order \(r\) on \(q\), all the roots
are distinct and one coordinate is \(-a\) modulo that
prime. For a negative coordinate this would require
\(j\equiv0\bmod 2s\), impossible by \(j\le n<2s\)
and the strict lower bound. Thus the coordinate has
positive sign and \(j=s\), giving \(U^2\). Finally a
primitive prime of \(q^{2n}-1\) divides \(d\), hence
some \(a-y_i\) by the derivative formula at the unit.
A positive coordinate cannot give this prime because
\(s+2l<2n\), so we get \(j=n\) with negative sign,
as claimed.
\end{proof}

Fix one of the letters \(X=X_e\). Let \(K_e^*\) be the
inverse class sum. For a class sum \(K_g\) let \(J(K_g)=X_g\),
extended linearly. Set
\[
       J=J(K_e K_e^*)-XX^*,\qquad \delta_i=\lambda_i(J).
\]
Here we use \(J\) without argument for the indicated
test. By the canonical formula, for each label \(i\),
\(\delta_i\) is the variance of the scalars
\(\omega_\rho(K_e)\), with probabilities
\([\chi_i:\rho]\rho(1)/d_i\). The variance is the mean
squared absolute deviation. It is nonnegative and
\(\delta_0=\delta_*=0\).

The argument for the two extra evaluations is independent
of the type of the class. We state it separately.

\begin{lemma}\label{Cycles:lem:twoextra}
Let \(r\ge7\). Suppose \(r+1\) distinct complex numbers
\(y_i\) carry weights \(0<|W_i|<d\) with vanishing
moments in orders \(0,\ldots,r-1\). Let
\(z,\delta_i,\delta_+,\delta_-\) be complex numbers with
\begin{equation}\label{Cycles:eq:extra}
  \sum_i W_i y_i^j\delta_i^k+d z^j(\delta_+^k-\delta_-^k)=0
           \qquad (j,k\ge0,\ j+2k<r).
\end{equation}
Then the values \(\delta_i\) agree with a polynomial
of degree at most two at \(y_i\), and \(\delta_+=\delta_-\).
\end{lemma}
\begin{proof}
For \(k=1,2\), subtract \(z\) times the equation at
\(j\) from the equation at \(j+1\). This shows that
\((y_i-z)\delta_i^k\) is given by a polynomial of degree
at most \(1+2k\) in \(y_i\). Indeed its weighted moments
through degree \(r-2-2k\) vanish. These linear equations
are independent by Vandermonde, and the indicated
polynomials fill their kernel by the scalar moments.

Denote the two polynomials by \(P_3,P_5\). The identity
\(P_3(T)^2=(T-z)P_5(T)\) holds at the \(r+1\) points
and hence identically, by the degree bound six.
Write \(P_3=(T-z)P\), with \(\deg P\le2\). Then
\(\delta_i=P(y_i)\) for \(y_i\ne z\).
If \(z=y_b\), subtract the scalar moment for \(P^k\)
from \eqref{Cycles:eq:extra} at \(j=0\) for \(k=0,1,2,3\).
The weights \(W_b,-W_b,d,-d\) at
\(\delta_b,P(z),\delta_+,\delta_-\) have zero moments
in these four orders. Each sum of weights at a single
value is zero by Vandermonde. Since \(0<|W_b|<d\)
this proves both remaining equalities. If \(z\) is
absent, use only \(k=1\) to conclude.
\end{proof}

\begin{proposition}\label{Cycles:prop:var}
Every \(\delta_i\) on the original positions vanishes.
\end{proposition}
\begin{proof}
There is a positivity consequence of \cref{Cycles:lem:extra}.
For every word \(H\) of length less than \(r\) in the
letters \(X_e\), \cref{Cycles:lem:mixed} and expansion give
\[
             0=\sum_i E(i)d_i\lambda_i(H)
                =\sum_j [H:j]d_j\lambda_j(E).
\]
Every nonzero eigenvalue in the last expression has
strictly positive Galois average by the orbit formula
of \cref{Cycles:lem:extra}. All multiplicities are nonnegative,
so \(\lambda_j(E)=0\) on every constituent of \(H\).
By \Aref{Proposition 22.1}, each canonical term of
\(J(K_e K_e^*)\) occurs in \(XX^*\). Since \(X^*\) is
among the letters, the vanishing extends by linearity
to the tests \(((X-\beta\mathbf1)/R)^j J^k\) whenever
\(j+2k<r\). This is exactly \eqref{Cycles:eq:extra} at
\(z=z'\), with \(\delta_+=\delta_{J'}\) and
\(\delta_-=\delta_{X_t}\). The weights satisfy the
strict bounds by the proof of \cref{Cycles:thm:cancel}.

By \cref{Cycles:lem:twoextra} the variance is a polynomial of
degree at most two. It vanishes at \(0,a\) and is
nonnegative on both \(-U\) and \(U^2\), by
\cref{Cycles:lem:coordinates}. Since the latter two numbers
are below \(a\) and have opposite signs, the polynomial
vanishes identically.
\end{proof}

\begin{proof}[Proof of \cref{Cycles:goal}]
Apply \cref{Cycles:prop:var} to each letter. The ordinary
constituents at any one original position have a common
scalar at \(K\), and these scalars differ from position
to position by \cref{Cycles:lem:distinct}. Each position pairs
nontrivially with \(D_b\) by \cref{Cycles:prop:column}. Since
\(D_b\) has exactly \(r+1\) terms, of distinct scalars
by \cref{Cycles:lem:ordinary}, there is a bijection between
these terms and the positions. Coefficient signs agree
and the matched ordinary multiplicity is one, by the
same pairing and nonnegativity of multiplicities.

The signed degrees of the ordinary terms solve the same
Vandermonde equations through degree \(r-1\) by
\cref{Cycles:lem:ordinary,Cycles:thm:cancel}, after the common affine
change of the scalar. Both solutions have weight one at
the unit, so coincide. Each matched term therefore exhausts
its position. The varying term is \(\varrho_b\), leaving
exactly \(R^0_s\) on the constant positions. The twist
statement is part of \cref{Cycles:prop:column}.
\end{proof}
\clearpage
\part{Comparing cycle lengths over fields larger than two}
\section{The role of the shorter cycle}
\begin{theorem}\label{BC:goal}
Let \(n\ge5\) and let \(q\ge3\) be a prime power.
Take \(G=C_n(q)=\PSp_{2n}(q)\), or take \(G=B_n(q)\). Then for every complex
fusion category \(\mathcal C\),
\[
       K_0(\mathcal C)\simeq R(G)\text{ as based rings}
       \quad\Longrightarrow\quad
               \mathcal C\simeq_\otimes\Rep_{\CC}G .
\]
\end{theorem}

Here \(B_n(q)=\Omega_{2n+1}(q)\) for odd \(q\), and
\(B_n(q)\simeq C_n(q)\) for even \(q\).
In \(B_n(3)\) for \(5\le n\le7\) we change one of
the cycles because of the size of a Weyl orbit. We
reserve these three groups for \cref{BC:sec:positive}.
The results for the full negative cycle in
\cref{BC:sec:long,BC:sec:few} will still apply to them.
The proof for
\(n\) a power of two is in \cref{Pow:goal}, which also treats
\(q=2,\ n\ge4\) for those ranks.

For the rest of Part III assume that \(n\) is not a power of two.
We take the unique power of two \(s\) with \(n/2<s<n\).
The signed column for the cycle of length \(s\) gives a
zero of the variance on the column for length \(n\).
Two further zeros come from the unit and a semisimple
parameter on that column. For ranks with at most two
odd prime divisors this suffices. For the remaining
ranks we use the same zero for a collection of intermediate
lengths, each of which contributes a zero on the long
column. The ordinary tables of the groups do not enter
the proof.

\section{The comparison of columns}\label{BC:sec:columns}
Fix a categorification as in \cref{BC:goal}. We will
obtain an individual lift of the Steinberg character,
which suffices by \cref{BC:lem:table} and
\cite[Proposition 1.1]{U}.

Write \(A=q^n,\ H=(2,q-1)\). We use the notation
of \cref{Cycles:sec:ordinary}, adding a subscript \(h\) for
the length, \(n/2<h\le n\). In particular
\[
 \begin{gathered}
    r_h=2h,\quad R_h=\prod_{\ord_\ell(q)=2h}(q^h+1)_\ell,
    \quad t_h=(q^h+1)/H,\quad a_h=q^{2n-h},\\
    d_h=a_h^{2h}L_h,\qquad
    L_h=(1-q^{-h})
          \prod_{\substack{n-h<j\le n\\j\ne h}}(1-q^{-2j}),
     \qquad B_h=d_h/a_h^h .
 \end{gathered}
\]
Use \(r,R,t,d,L\) for the long quantities with \(h=n\).
Then \(L>4/5\), by summing the geometric tail.
The letters \(X_e\) are all canonical transvection
classes in \(C\), and the single canonical class of
negatives of reflections in the spinor kernel in \(B\).
Let \(D\) denote the size of one of these classes.
It is \((A^2-1)/H\) in \(C\) and \(A(A+\epsilon)/2\)
in \(B\), where \(\epsilon\) is the \(n\)-th power of
the quadratic character at \(-1\). For a common
normalization put
\[
  c=\begin{cases} H &\text{in }C,\\ 1&\text{in }B,\end{cases}
   \qquad X=\sum_e X_e,\quad D_X=cD,\quad
                 \beta_h=D-t_h a_h .
\]
Write \(K\) for the sum of the corresponding ordinary
class sums. It is closed under inversion and under
powering by units. Its ordinary central scalars are
rational integers. Thus the functions
\[
    x_i=\lambda_i(X),\qquad
       \delta_i=\lambda_i(J),\qquad
       J=\sum_{[g]}m_g X_g-X^2,\qquad K^2=\sum_{[g]}m_g K_g ,
\]
are rational integers as well. Here \(K_g\) denotes the
class sum at \(g\). Indeed \(x_i\) is the mean and
\(\delta_i\) the variance of \(\omega_\rho(K)\) on the
constituents of \(\chi_i\), with probabilities
\([\chi_i:\rho]\rho(1)/d_i\), and fusion eigenvalues
are algebraic integers. The sum of absolute coefficients
of \(J\) weighted by dimensions is at most \(2D_X^2\).

\subsection{The inputs from Part II}

For lengths used below, let \(\nu_h\) be the largest
prime of \(R_h\). In \(C\) require \(R_h>4n\), and
in \(B\) require \(R_h>2n^2\). For \(h<n\) require
also \(\nu_h>2h+1\), and
\(((R_h)_{\nu_h}-1)/(2h)\ge3\) if \(R_h\) is not
a prime power. We will verify these bounds. Outside the three reserved groups, at \(s\)
they follow from \(R_s=t_s\) and
\cref{Cycles:sec:short}. In fact \(s\ge4\),
\((3^s+1)/2>8s\), and in \(B\) the bound
\((q^s+1)/2>2n^2\) follows from \(s\ge8\) or \(q\ge5\).

We record what is needed from
\cref{Cycles:lem:ordinary,Cycles:prop:column,Cycles:lem:extra,Cycles:lem:perp}.
The Sylow \(\nu_h\)-subgroup is cyclic, of centralizer
\(T_h\) of index \(d_h\), with normalizer action of order
\(r_h\). Take a character \(\xi_h\) of order \(\nu_h\)
on this subgroup, trivial on the complementary factor
in \(T_h\), and \(D_h'=\Ind_{T_h}^G(1-\xi_h)\).
There is an integral vector
\[
 V_h=\sum_{i\in I_h}c_{h,i}e_i-(-1)^h e_{*_h},\qquad
  c_{h,0}=1,\quad \sum_{i\in I_h}c_{h,i}^2=r_h,
\]
where the star lies outside \(I_h\) and all indicated
coefficients are nonzero. Use weights \(W_{h,i}=V_h(i)d_i\)
on its support. We have
\begin{equation}\label{BC:eq:weights}
 \sum_i W_{h,i}=0,\quad W_{h,*_h}=-(-1)^h B_h,\quad
 W_{h,i}\equiv c_{h,i}^2\bmod R_h\quad(i\in I_h).
\end{equation}
In particular no nonempty proper subset has weight
zero. Every such position has
\[
     R_h\mid D_X-x_i,\qquad
          x_{*_h}=c\beta_h,\qquad \delta_{*_h}=0 .
\]
This is the constant congruence and the ordinary
scalar of the individual lift at the star.
Any two columns for different lengths are perpendicular,
so they have a common nonunit position. On the column
of length \(s\) every image is irreducible, by \cref{Cycles:goal}. At each such position
\[
             \delta_i=0,\qquad
        D_X-x_i=c t_s(a_s-y_i),\qquad
     y_i\in\{0\}\cup\{\pm q^a:0\le a\le 2n-s\}
\]
by \cref{Cycles:lem:coordinates}.

\begin{lemma}\label{BC:lem:zero}
At a common nonunit position of \(V_s,V_n\),
\[
       \delta_i=0,\qquad
       D_X-x_i=c t q^{n-s}(q^s+1).
\]
In particular its coordinate \(Z_i=(x_i-c\beta_n)/(ct)\)
is \(-q^{n-s}\), distinct from \(Z_0=A,\ Z_{*_n}=0\).
\end{lemma}
\begin{proof}
The gap is positive, since a nontrivial irreducible
of a simple group cannot have ratio one here. It is
divisible by \(R\), prime to \(c t_s q\), forcing
\(y_i\ne0\). Write \(y_i=\pm a_s/q^j\) with
\(0\le j\le 2n-s<2n\). The order \(2n\) on \(q\)
at each prime of \(R\) forces the negative sign and
\(j=n\), giving the formulas.
\end{proof}
\section{The long column}\label{BC:sec:long}

Use the notation of \cref{BC:lem:zero} for \(Z_i\) at all
positions of \(V_n\). Abbreviate \(W_i=W_{n,i}\). We
need a supply of moment equations for \(Z_i,\delta_i\).

\begin{lemma}\label{BC:lem:moments}
If \(K_0\ge2\) and
\begin{equation}\label{BC:eq:cut}
               2r\left(\frac{tA}{R}\right)^{K_0}<d ,
\end{equation}
then
\begin{equation}\label{BC:eq:mom}
    \sum_i W_i Z_i^a\delta_i^b=0
              \quad(a,b\ge0,\ a+2b\le K_0).
\end{equation}
The conclusion holds also for \(n=5,\ q=4,\ K_0=7\).
\end{lemma}
\begin{proof}
For \(h=n\) the centralizer is cyclic of order \(t\).
All the individual shifted letters \(X_e-\beta_n\mathbf1\)
are actual objects of degree \(t A\), divisible by \(R\).
The underlying class elements have order prime to \(R\).
By \cite[Proposition 4.3 and Remark 4.6]{U},
\eqref{BC:eq:cut} implies
\(\lambda_j(V_n)=0\) on every constituent of every
word of length at most \(K_0\) in the \(X_e\). This
follows by positivity of the real parts on the nonzero
spectrum and divisibility of each word moment by
\(d R^{\text{length}}\). By \Aref{Proposition 22.1},
each canonical term in the definition of \(J\) occurs
in \(X^2\). Thus after expanding the products defining
\eqref{BC:eq:mom}, only constituents of such words occur.
Use symmetry of \(S\) to obtain \eqref{BC:eq:mom}.

For \(n=5,\ q=4\), the letter \(X\) is unique and
\(R=\ell=41\) is prime, \(t=41\cdot25\), \(r=10\).
Inequality \eqref{BC:eq:cut} holds through order six since
\(25\cdot25^6<4^{20}\). To handle order seven, use
\cite[Theorems 14.1 and 15.1]{U} for this cyclic centralizer.
Here \(k=(\ell-1)/r=4\). Its set \(E\) is precisely the
nonzero spectrum of the column, since \(\ell\) is prime.
On the cyclic complementary factor of odd order \(m=25\)
the normalizer contains inversion. Its action has no
nonidentity common fixed point there or on the dual quotient.
Thus on the corresponding metric group of order \(m^2\) every
nonzero point has stabilizer of order at most \(r/2\).
If the first power of \(X\) meeting \(E\) were the seventh,
the bound of the cited theorem, with \(N_7=1\), would give
\[
                 D_X^7\ge k\ell^6d m^2 .
\]
This contradicts \(D_X<tA\), \(d>(4/5)A^{10}\), since
\[
             (41/4)\,25^7<25^2(4/5)\,4^{15}.
\]
Hence the constituent vanishing extends through order seven.
\end{proof}

\begin{lemma}\label{BC:lem:residues}
Let \(\ell\mid R\) be prime. The \(Z_i\) are integral
at \(\ell\). The distinct nonzero values \(Z_i\) at
positions with \(\delta_i=0\) reduce to distinct
\(r\)-th roots of unity at \(\ell\).
\end{lemma}
\begin{proof}
The first assertion follows from \(R\mid D_X-x_i\) and
\((t)_\ell=(R)_\ell\). By \cref{Cycles:lem:ordinary}, the
ordinary character \(D_n'\) has \(r+1\) terms of coefficients
of absolute value one and distinct ordinary scalars of
\(K\). They are the \(r\) terms of the trivial torus
induction \(R^0_n\) and the varying term of coordinate
zero. Each position in \(V_n\) pairs nontrivially with
\(D_n'\). Thus at any position of zero variance with
nonzero \(Z_i\), the latter is the corresponding normalized
scalar of a term of \(R^0_n\).

For a term \(\rho\) of \(R^0_n\), of coefficient
\(\epsilon_\rho\), we have
\(\rho(v)=\epsilon_\rho\) on \(v\in T_n\) with
nontrivial \(\ell\)-part. Indeed before descending
or restricting, these elements are regular semisimple.
Expand the indicator of one such element on the torus
into linear characters. Its Deligne--Lusztig induction
is the indicator of the ambient class by the regular
value formula \cite[Theorem 4.2]{DL}. Against a unipotent
character only the trivial torus character contributes by
\cite[Remark 4.1]{GeckGuide}. Since the centralizer is the
torus, this gives the claimed value upstairs. In \(B\), take
also elements on the long torus outside the spinor kernel.
There are elements with nontrivial \(\ell\)-part in both
spinor cosets, by the spinor calculation in \cref{Cycles:sec:ordinary}.
The twist of a constituent by the spinor character has
opposite values on the two cosets. Thus it cannot be any
constituent of the same trivial torus induction, whose
constituents have constant nonzero values there. Clifford
theory gives irreducibility and distinctness on restriction.
Thus \(\rho(1)\equiv\epsilon_\rho\bmod\ell\),
using an element of order \(\ell\).

The ordinary normalized scalar
\[
             Z_\rho=(\omega_\rho(K)-c\beta_n)/(ct)
\]
is integral at \(\ell\) when \(R\mid D_X\) by that
degree congruence. In the remaining case \(B\) with
\(\epsilon=-1\), the class element \(u\) is in the
long torus, acting by \(-1\) on the minus hyperplane.
On the Sylow \(\ell\)-subgroup \(P\) of that torus,
\(v\mapsto\rho(uv)-\rho(v)\) is a virtual character,
by splitting into \(u\)-eigenspaces. It vanishes
away from one by the value just proved, so
\(|P|\mid \rho(u)-\rho(1)\). As \(D_X-\beta_n=tA\),
this gives the same integrality.

The ordinary moments vanish through \(r-1\), by
the class product argument in \cref{Cycles:lem:ordinary}.
All signed degrees on \(R^0_n\) reduce to one modulo
\(\ell\). Thus the first \(r-1\) power sums of the
\(Z_\rho\) reduce to zero. Newton's identities and
\(Z_1=A,\ A^r\equiv1\bmod\ell\) give the polynomial
\(T^r-1\) on reduction. It has distinct roots since
\(\ell>r\).
\end{proof}

\begin{proposition}\label{BC:prop:transfer}
Suppose \eqref{BC:eq:mom} holds and \(2\le j\le K_0<r\) with
\[
      2K_0-\lceil K_0/j\rceil\ge r,\qquad 2K_0\ge r+j-2.
\]
If \(j+1\) distinct values \(Z_i\) occur at zero variance,
then the conclusion of \cref{BC:goal} holds.
\end{proposition}
\begin{proof}
By \eqref{BC:eq:weights}, the weights admit no nonempty
proper zero subsum, and the constant weights reduce
to \(c_{n,i}^2\) of sum \(r\). The star has coordinates
\(0,0\). The residue condition is \cref{BC:lem:residues}.
Thus \Aref{Lemma 22.3} applies with parameter \(r\)
and forces all variances to vanish. That lemma uses
the dimension bound for spaces of pointwise products
and Newton's identities on the reduced moments.

Now each position in \(V_n\) has only one scalar of
\(K\) on its ordinary constituents. Since \(F(V_n)=D_n'\),
all \(r+1\) distinct scalars of that character must occur
among at most \(r+1\) positions. Thus the positions
correspond bijectively to the terms, and no extra
constituent can cancel across positions. All coefficients
are signs by the norm, and each term has an individual
lift. This gives the asserted Steinberg lift.
\end{proof}
\section{The arithmetic for one or two odd primes}
\label{BC:sec:few}

Put \(w=\omega(n_{\rm odd})\), the number of distinct odd
prime divisors of \(n\). We use that
\begin{equation}\label{BC:eq:cyclo}
     \Phi_{2n}(q)=eR,\qquad
 e=1\quad\text{or}\quad
 e=P,\quad \ord_P(q)=2n/(n)_P,
\end{equation}
where \(P\) is the largest odd prime of \(n\). Indeed
for an odd prime of order \(b\) the valuation in
\(q^{bm}-1\) is the valuation in \(q^b-1\) plus the
valuation of \(m\). M\"obius inversion gives just
the stated order exception with valuation one, since
all primes of the order are smaller than that exceptional
prime. The factor at two is absent as \(2n\) is not
a power of two. The same formula holds at every length
with an odd prime divisor. For a power of two \(h\ge2\)
we have \(R_h=(q^h+1)/H\) directly.

\begin{proposition}\label{BC:prop:few}
Suppose \(w=1,2\). Then \(R>4n\) in \(C\), \(R>2n^2\)
in \(B\), and \eqref{BC:eq:mom} holds for
\(K_0=\lceil4n/3\rceil\).
\end{proposition}
\begin{proof}
Write \(b=\lceil4n/3\rceil\), \(m=t/R\). For
\eqref{BC:eq:cut} it suffices to prove
\[
               5n\,m^b<q^{n(2n-b)}.
\]
We give all boundary estimates.

\medskip\noindent\emph{One odd prime.}
Write \(n=P a\), so \(a\) has no odd prime divisor
other than possibly \(P\). By \eqref{BC:eq:cyclo}
\[
               m=e(q^a+1)/H,\qquad
                R=(q^n+1)/(e(q^a+1)).
\]
If \(P=3\), then \(a\ge2,\ b=4a\).
Here \(e=3\) requires \(n\) a power of three and
\(q\equiv-1\bmod3\), hence \(a\ge3,\ q\ge5\).
We have \(q^{n/2}/m>2\), using
\[
       \frac{Hq^{a/2}}{e(1+q^{-a})}
       \ge\begin{cases}
            3/(1+3^{-2})& (e=1),\\
            5^{3/2}/(3(1+5^{-3}))&(e=3).
         \end{cases}
\]
This proves the size estimate as \(2^b>5n\).
For \(a=2\), \(R=q^4-q^2+1\ge73>2n^2\).
For \(a\ge3\), \(R\ge (3^{2a}-3^a+1)/3>18a^2\),
using \(a=3\) and growth.

Let \(P\ge5,\ a\ge2\), so \(n\ge10\).
We have \(b\le7n/5\), whence
\[
   \frac{q^{n(2n-b)/b}}m
      \ge\frac{3^{a(3P/7-1)}}{P(1+3^{-2})}> 3/2 .
\]
The right side increases in \(a,P\) from \(a=2,P=5\).
Also \((3/2)^b>5n\) at the lower endpoint and
thereafter. For the orbit test
\[
        R>\frac{3^{(P-1)a}}{P(1+3^{-2})}
                               >2(Pa)^2 ,
\]
again from \(P=5,a=2\) and growth.

It remains to take \(a=1\). Then \(e=P\) requires
\(q\equiv-1\bmod P\). For \(P\ge7\) the estimate
\(R>2P^2\) follows from \(3^{P-1}/(P(1+1/3))\)
when \(P\ge11\), and for \(P=7\) use \(e=1\)
at \(q=3\), or \(q\ge4\) otherwise.
For \(P\ge11\), \(b\le7P/5\), and
\[
       \frac{q^{P(2P-b)/b}}m
           \ge\frac{3^{3P/7-1}}{P(1+1/3)}>3/2.
\]
For \(P=7\), \(b=10\). The ratio is
\(Hq^{9/5}/(e(1+q^{-1}))\), greater than two since
\(e=7\) requires \(q\ge6\). For \(P=5\) and \(e=1\)
we have \(R\ge61\) and
\(q^{15/7}/m\ge3^{8/7}/(1+1/3)>2\).
If \(e=5\) and \(q\ne4\), then \(q\ge9\) and
\(R>50,\ q^{15/7}/m\ge9^{8/7}/(5(1+1/9))>2\).
The remaining \(q=4,\ n=5\) has \(R=41>4n\)
and is in \cref{BC:lem:moments}. This proves the assertion
for one odd prime.

\medskip\noindent\emph{Two odd primes.}
Let \(P>P'\) be these primes and \(u=n/(PP')\).
Write \(g=\varphi(2n)\). By the cyclotomic product
\[
       \frac{R}{q^g}
          =\frac{(1+q^{-n})(1+q^{-u})}
                 {e(1+q^{-Pu})(1+q^{-P'u})}>\frac1e .
\]
For the strict inequality, the three nonconstant
terms of the denominator product sum to less than
\(q^{-u}\). Also \(g/n\ge8/15\).

If \(P'=3\), then \(b=4n/3\). When \(e=1\),
\(H R/q^{n/2}>Hq^{n/30}\ge2\), using \(n\ge15\),
\(q\ge4\) for even \(q\). When \(e=P\), one has
\(P\ge7\), \(n\ge21\), and
\(g-n/2\ge(P-4)/2\). For odd \(q\),
\(2\cdot3^{(P-4)/2}/P>7/5\).
For even \(q\), \(P=7\) is impossible since two has
odd order modulo seven, so use \(P\ge11\) and
\(2^{P-4}/P>2\). Thus \(R>(7/10)3^{n/2}>2n^2\)
for \(n\ge15\). Also
\[
       \left(\frac{q^{n/2}}m\right)^b
       =\frac{(H R/q^{n/2})^b}{(1+q^{-n})^b}>5n
\]
using \((1+q^{-n})^b<11/10\) and the lower endpoint
\(n=15\) for the bound two, \(n=21\) for \(7/5\).

Finally if \(P'\ge5\), then \(n\ge35,\ g/n\ge24/35\).
Thus \(R>3^{24n/35}/n>2n^2\), and
\[
  \frac{q^{n(2n-b)/b}}m
       >\frac{3^{(3/7-11/35)n}}{n(1+3^{-n})}>2
\]
by \(b\le7n/5\), \(e\le n\), and the initial inequality
at \(35\). This proves the result.
\end{proof}

In \cref{BC:prop:transfer} take \(j=2\) and the indicated
\(K_0\). The two inequalities hold since \(3K_0\ge4n\).
The three values at zero variance are supplied by
\cref{BC:lem:zero} together with the unit and the star.
This proves \cref{BC:goal} for \(w\le2\).
\section{Ranks with many odd prime divisors}
\label{BC:sec:many}

Suppose \(w\ge3\), so \(n\ge105\), and put
\[
  g=\varphi(2n),\qquad K_0=n+\lceil7g/16\rceil,
               \qquad j=\lceil(w+3)/2\rceil .
\]
Let \(\mathcal H\) consist of the integers
\(n/2<h\le7n/12\) congruent to one modulo three,
omitting \(s\).

\begin{lemma}\label{BC:lem:many}
The bounds for the columns hold at \(n\) and at all
\(h\in\mathcal H\). Moreover
\[
 \begin{gathered}
  2\le j\le K_0<2n,\quad
    2K_0-\lceil K_0/j\rceil\ge2n,\quad 2K_0\ge2n+j-2,\\
     2r(t A/R)^{K_0}<d,\qquad
                \sum_{h\in\mathcal H}\log_q R_h>2n(j-3).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
For \(h\ge53\), write \(g_h=\varphi(2h)\). By
\eqref{BC:eq:cyclo} and the M\"obius product,
\[
       R_h>q^{g_h}/(4h),\qquad g_h\ge h^{3/4}.
\]
Indeed the product of the factors \(1-q^{-i}\) left
in the numerator is at least
\(1-\sum_{i\ge1}q^{-i}\ge1/2\). For the totient
bound, in \(g_h/h^{3/4}\) each odd prime \(P\)
contributes at least \(P^{1/4}(1-1/P)\). This
exceeds one for \(P\ge5\), and the product at three
and five exceeds one. With three as the only odd prime
use \(2h^{1/4}/3>1\). Thus \(R_h>8h^2\), by
\(3^{h^{3/4}}>32h^3\) at \(53\) and monotonicity
of the ratio. In the specified interval, \(2h+1\)
is a composite multiple of three. If more than one
prime occurs the largest is at least \(6h+1\).
These give the column hypotheses.

The first three odd primes give \(g/n\ge16/35\)
for \(w=3\). For \(i\ge4\) the \(i\)-th odd prime is
at least \(2i+1\), and its factor is at least
\((i+1)/(i+2)\). Consequently
\[
               g/n\ge16/(7(w+2)),\qquad R>q^{7g/8}.
\]
For the last bound use \(3^{2n/35}>4n\) at \(n\ge105\)
when \(w=3\). Otherwise use \(n\ge1155\) and
\(3^{n^{3/4}/8}>4n\). These estimates imply
\(K_0/(2K_0-2n)\le1/2+8n/(7g)\le(w+3)/2\).
The other dimension bounds follow from
\(n^{3/4}\le g\le n\) and \(3^w\le n\).
Moreover
\[
   K_0(2n-7g/8)\le2n^2-49g^2/128+2n<2n^2-n .
\]
Thus \(2r(tA/R)^{K_0}<4n(11/10)q^{2n^2-n}<d\).

The interval for \(\mathcal H\) gives at least
\(n/36-2>0\) choices. This suffices for \(w=3\).
For \(w\ge4\), \(n\ge1155\cdot13^{w-4}\),
so \(|\mathcal H|>n/39\). Also \(h>1155/2\) gives
\(q^{g_h/4}>4h\), whence \(R_h>q^{3g_h/4}\).
It follows that
\[
 \frac1{2n}\sum_{h\in\mathcal H}\log_q R_h>
       \frac{3(n/2)^{3/4}}{8\cdot39}>
       \frac{n^{3/4}}{182}>\frac{w-2}{2}\ge j-3 .
\]
The penultimate inequality follows at \(w=4\) and
then by growth by at least \(13^{3/4}\) per additional
prime.
\end{proof}

\begin{lemma}\label{BC:lem:intermediate}
For each \(h\in\mathcal H\), all the variances
\(\delta_i\) on the column \(V_h\) are zero.
\end{lemma}
\begin{proof}
Adjoin the two positions of \cref{Cycles:lem:extra},
of weights \(d_h,-d_h\). On this augmented set the
weighted sum of any product of at most \(b'+1\) of
\(1,x,x^2,\delta\), where \(b'=\lceil(2h+2)/3\rceil\),
is zero. Indeed for a product of the corresponding
tests the sum is divisible by \(d_h\) by
\cref{Cycles:prop:column}. Every conjugate has
absolute value at most \(4r_h(2q^{4n})^{b'+1}\)
by the same lemma on two additional positions.
Here \(b'+1\le(2h+7)/3\le n/2\), and
\[
 \begin{aligned}
    2h(2n-h)-4n(b'+1)
       &\ge4nh/3-2h^2-28n/3\\
       &\ge7n^2/72-28n/3\ge7n/8 .
 \end{aligned}
\]
Since \(6n\,2^{n/2}<q^{7n/8}\) for \(q\ge3,n\ge105\)
and \(L_h>9/10\), the bound is less than \(d_h\).

The only nonempty proper zero subsums are the original
set and the additional pair. In fact modulo \(R_h\)
the constant weights reduce to positive integers summing
to \(r_h\), and the star reduces to \(-r_h\).
Also \(d_h\equiv r_h\bmod R_h\) as in \cref{Cycles:sec:ordinary}.
Since \(R_h>2r_h\), a subsum on the original set
congruent to \(\pm r_h\) can only have absolute value
\(B_h<d_h\).

On this augmented set let \(U=\langle1,x,x^2,\delta\rangle\)
with pointwise products. If \(U^{b'}\) contains no
indicator of a proper nonempty subset,
\Aref{Lemma 22.2} gives
\[
             1+b'(\dim U-1)\le\dim U^{b'}\le2h+2.
\]
The upper bound uses at most \(2h+3\) positions and a
nonzero vanishing functional. Thus \(\dim U\le3\).
Otherwise the indicator of the additional pair belongs
to \(U^{b'}\), by taking the complement if necessary.
Multiplying by any element of \(U\) shows the two
additional evaluations agree on \(U\). Delete this
pair from the moment equations and repeat the argument
on the original set, which has no nonempty proper
zero subsum.

On the original set there are at least three distinct
\(x\)-values of variance zero. The unit and star supply
two. A common nonunit position with \(V_s\) has variance
zero and a strictly smaller value than the unit. Its
value differs from \(c\beta_h\), since otherwise \(R_s\)
would divide \(c t_h a_h\), impossible by the order
\(2s\) on \(q\) and \(0<|s-h|<s\). Thus \(1,x,x^2\)
are independent, and \(\delta\) is a quadratic in \(x\)
with three distinct zeros. This proves the lemma.
\end{proof}

\begin{proof}[Conclusion for three or more odd primes]
Use \cref{BC:lem:moments,BC:lem:many}. For \(h\in\mathcal H\),
choose a common nonunit position with \(V_n\).
It has variance zero by \cref{BC:lem:intermediate}. The
positive gap \(D_X-x_i\) is divisible by \(R_h\), and
hence cannot equal either \(ct A\) or the gap in
\cref{BC:lem:zero}, since \(R_h\) is prime to
\(cq(q^s+1)(q^n+1)\). Positivity follows from simplicity
of the ordinary group and the absence of the trivial
constituent at the nonunit positions.

For all lengths assigned to the same \(Z_i\), the
\(R_h\)'s are pairwise coprime and are prime to \(R\),
which divides the same gap. Therefore
\[
       \prod_{h\text{ assigned to }Z_i}R_h
              \le (D_X-x_i)/R\le2D_X/R<q^{2n}.
\]
By \cref{BC:lem:many} there are more than \(j-3\) further
values at zero variance. Together with the three already
obtained this gives at least \(j+1\).
Apply \cref{BC:prop:transfer}.
\end{proof}
\section{A positive cycle over the field of three elements}
\label{BC:sec:positive}

We treat \(B_n(3)\), \(5\le n\le7\). We retain the
letter \(X\), its degree \(D=A(A+\epsilon)/2\),
\(A=3^n\), \(\epsilon=(-1)^n\), and the variance test
\(J\) of \cref{BC:sec:columns}. In this section unindexed
torus quantities refer to a \emph{positive} cycle of
length five. Put
\[
 \begin{gathered}
   l=n-5,\quad U=3^l,\quad M=3^5,\quad A=MU,\quad
       a=MU^2,\quad r=10,\quad R=(M-1)/2=11^2,\\
        \beta=D-Ra=MU(U+\epsilon)/2 .
 \end{gathered}
\]
The reason for using this cycle is that \(R>2n^2\).
The Sylow group at \(11\) has a single normalizer orbit
on its elements of order \(11\), so the result on the
square of a prime in \cite[Theorem 3.4]{U} will be important.

\subsection{The two columns}
Use \cref{Cycles:lem:torus} with \(\eta=1,\ h=5\).
Here \(\ord_{11}(3)=5\), the Sylow group \(P\) has order \(R\),
and its normalizer acts by the ten powers \(\pm3^j\).
Its centralizer is the intersection of \(G\) with
\(\FF_M^\times\times\SO_{2l+1}(3)\). We have \(d\equiv10\bmod R\)
and
\[
 \begin{gathered}
 Q_0=a^5,\qquad B=\frac{\prod_{j=l+1}^n(3^{2j}-1)}{M-1},
       \qquad d=[G:T]=Q_0B=a^r L,\\
 L=(1+1/M)\prod_{\substack{l<j\le n\\j\ne5}}(1-3^{-2j}).
 \end{gathered}
\]
In particular \(L>7/8\), and \(L>71/72\) for \(l>0\),
by geometric summation. By \cref{Cycles:lem:ordinary} with
\(\delta_h=1\), for charges \(\xi^b\) on \(P\) extended
trivially on the complementary factor we have
\[
 D'_b=\Ind_T^G(1-\xi^b)=R^0_5-\varrho_b,\qquad
 \varrho_b(1)=B,\qquad \omega_{\varrho_b}(K)=\beta .
\]
The difference has \(r+1\) irreducible terms with coefficients
\(\pm1\) and distinct scalars at \(K\). For \(l=0\) a term
is Steinberg.

By \cite[Theorem 3.4 and Propositions 4.1--4.2]{U} the
central column for any such \(b\) has the form
\[
       V_b=\sum_{i\in I}c_i e_i-e_*,\quad
       \chi_*=\varrho_b,\qquad c_0=1,\quad
       \sum_{i\in I}c_i^2=r .
\]
Indeed \(k_{11}=12\), \(Q_0>r(r+2)(1+\sqrt{11})\).
\Cref{Cycles:lem:div} applies since \(R>2n^2\), giving
\(3\mid d_i\) on \(I\setminus\{0\}\) by the constant row
congruences and exclusion of nonunit canonical positions. We have
\[
  d_i\mid c_i d,\quad d_i\equiv c_i\bmod R,\quad
       R\mid D-x_i \quad(i\in I).
\]
Write \(W_i=c_i d_i\) there and \(W_*=-B\). All positions
pair with \(D'_b\) to their indicated coefficients.

\subsection{Cancellation and the variance}
Take \(b\) of additive order \(11\) and \(t'\in P\)
of order \(11\). Use \Aref{Proposition 11.3}, as in
\cref{Cycles:lem:extra}, to form
\[
         E=V_b+e_f-e_{X_{t'}},\qquad
     d_f=d,\quad \chi_f=\chi_{X_{t'}}-\chi_{V_b}.
\]
The proof applies by the signed array of \cite[Theorem 3.4]{U}.
Every eigenvalue of \(E\) is bounded by \(4r\) and when
nonzero has positive Galois average. Put
\[
  y_i=(x_i-\beta)/R,\qquad
       z=(x_{X_{t'}}-\beta)/R,\qquad z'=(x_f-\beta)/R,
\]
\[
 \mathcal M(P_1)=\sum_i W_i P_1(y_i)+d(P_1(z')-P_1(z)).
\]
The \(y_i\) are integers, \(y_0=a,\ y_*=0\).
For every integral polynomial \(P_1\), the original
sum is a multiple of \(d\) by \cite[Proposition 4.1]{U}
and coprimality with \(R\). Also \(z\) is integral.
Indeed \(\chi_X\) on \(P\) has rational values by
symmetry and the order two of our class elements.
In the gap \(D-\chi_X(t')\) only faithful characters
of \(P\) contribute, of common multiplicity, and
one copy of each gives \(R\). Now \(\mathcal M(T)=0\)
by the ordinary image of \(e_f\), so \(z'\) too is
integral.

Write \(\kappa=(D+\beta)/(Ra)\le1+8/(3\cdot242)\).
In fact \(\beta=0\) if \(U=1\), and otherwise
\(\beta/(Ra)=(1+\epsilon/U)/242\).
The absolute bounds for \(z,z'\) are \(\kappa a\), and
\[
       d\mid\mathcal M(T^j),\qquad
      |\mathcal M(T^j)|\le 4r(\kappa a)^j\le 56a^j
                       \quad(0\le j\le11).
\]
Use the spectral bound on \(E\) for the powers of
\((X-\beta\mathbf1)/R\). Hence these moments vanish
for \(j<r\).

For \(i\ne0\), \(0<a-y_i<\gamma a\), with
\(\gamma=1.675\) for \(l=0\), \(\gamma=1.7\) otherwise.
Indeed the fixed fraction in the argument of
\cref{Cycles:lem:ratio} is at most
\((3^{2n-3}+2\cdot3^{n-2})/(3^{2n-2}-3^{n-1}-1)
\le2241/6479<0.35\).
Thus the absolute ordinary ratio is below \(0.675\).
The gap bound follows by multiplication by
\(D/R=a+\beta/R\).

The product of the distinct nonzero gaps is divisible
by \(d\), using on the original sum the monic polynomial
with the corresponding nonunit coordinates as roots.
Since \(a\) itself is a gap and \(\gamma^8<La\), we
need all \(r\) factors. Hence all original coordinates
are distinct, \(|I|=r\), all \(c_i\) are signs, and
\[
       N=d^{-1}\prod_{i\ne0}(a-y_i)\in\ZZ_{>0},
       \qquad N\le\gamma^9/L<121,\qquad
                Q_0\mid\prod_{i\in I} y_i .
\]
The last assertion uses the polynomial vanishing on
\(I\) and the weight \(-B\) at zero. For the strict
bound on \(N\) use respectively \(1.675^9<121\cdot7/8\)
and \(1.7^9<121\cdot71/72\).

If \(z\ne z'\), take
\[
       P_1(T)=(T-z')\prod_{\substack{i\ne0\\ y_i\ne z}}(T-y_i).
\]
At \(z\) the absolute weight, apart from the original
unit, is at least \((1-1/r)d\), since on \(I\) we have
\(d/W_i\equiv r\bmod R\) and \(R>2r\).
The unit contributes at most \(3aNd\) in absolute
value. Only the two highest possible powers contribute
to \(\mathcal M(P_1)\), and the coefficient in degree
ten is bounded by \(12a\). Therefore
\[
   \frac9{10}|z-z'|\prod_{\substack{i\ne0\\y_i\ne z}}|z-y_i|
                    \le (3N+56\cdot13/L)a .
\]
On the other hand the product including \(|z-z'|\)
is at least \(a^4/2^9\), by \cref{Cycles:lem:distance}
on the ten nonunit points, using integrality and
\(a^5\mid\prod_{i\in I}y_i\). This is impossible for
\(a\ge243\). Thus \(z=z'\).

The original moments now vanish in all orders below
\(r\). As in \cref{Cycles:lem:coordinates}, the polynomials
isolating one point give
\[
 W_i\prod_{j\ne i}(y_i-y_j)=Nd,\qquad
       \prod_{i\in I}(T-y_i)\equiv T^{10}-1\bmod R .
\]
For the second identity apply Newton's identities to
the first nine power sums, as \(W_i\equiv1\bmod R\)
on \(I\), and use the root \(a\), with \(a^{10}\equiv1\).
Differentiation at \(a\) gives \(Nd\equiv r\equiv d\bmod R\),
so \(N=1\). Thus \(\prod_{i\in I}|y_i|=Q_0\), and all
these integers are signed powers of three. Both signs
occur since their residues run over all ten nonzero
classes modulo eleven whereas three has order five.

To see that \(\delta_i=0\), the moments just proved
give \(\sum_j[X^k:j]d_j\lambda_j(E)=0\) for \(k<r\).
The positive Galois averages imply that each constituent
is annihilated by the eigenvalue test. By
\Aref{Proposition 22.1} the canonical terms of \(J\)
occur in \(X^2\). Thus \cref{Cycles:lem:twoextra} applies
to the mixed tests \(((X-\beta\mathbf1)/R)^jJ^k\) with
\(j+2k<r\), with the additional weights \(d,-d\) at
\(z=z'\). It gives a quadratic polynomial for the
variance. This polynomial vanishes at \(a,0\) and is
nonnegative at arguments of both signs below \(a\).
Hence it vanishes identically.

Every position pairs nontrivially with \(D_b'\).
By distinctness of the scalars the \(r+1\) ordinary
terms are matched bijectively to the positions, with
multiplicity one and matching sign. Their signed
degrees satisfy the same moments below degree \(r\)
and have the same unit weight. Vandermonde gives equality
of weights, so each term exhausts its position.

\begin{proof}[Completion for \(B_n(3)\)]
If \(n=5\) this already gives Steinberg. For \(n=6,7\),
use the full negative cycle of length \(n\). By
\cref{BC:prop:few} its \(R_n>2n^2\) and the full column
satisfies \eqref{BC:eq:mom} with \(K_0=\lceil4n/3\rceil\).
These assertions for the full length are independent
of the choice of shorter cycle. Its column is perpendicular
to \(V_b\) by the argument of \cref{Cycles:lem:perp}.
Indeed the orders at the primes in question are \(2n\)
and five, so neither centralizer contains a prime of
the other. The columns share a nonunit position.

There the gap \(R(a-y_i)>0\) is divisible by \(R_n\).
Since \(a=3^{2n-5}\), \(y_i=0\) is impossible and the
order \(2n\) forces \(y_i=-a/3^n=-U\). Hence
\[
      D-x_i=R(a+U)= t_n U(M-1),\qquad Z_i=U.
\]
This supplies a third zero distinct from \(0,A\).
Apply \cref{BC:prop:transfer} with \(j=2\).
\end{proof}
\clearpage
\part{Rank three}
\section{The two lengths}

\begin{theorem}\label{R3:goal}
Let \(q=p^f\) be a prime power, and take
\(G=C_3(q)=\PSp_6(q)\) or \(G=B_3(q)\). For any complex
fusion category \(\mathcal C\) with \(K_0(\mathcal C)\)
isomorphic as a based ring to the ordinary representation
ring \(R(G)\), there is a tensor equivalence
\(\mathcal C\simeq_\otimes\Rep_{\CC}G\).
\end{theorem}

We use \(B_3(q)=\Omega_7(q)\) in odd characteristic
and the isomorphism with \(C_3(q)\) otherwise. We build
on \cite{A,U} and Parts II and III. The length two used below
is too short for the general separation estimate and
the variance interpolation in Part II. The remedy
will use the degree equation and a second application
of the same argument to \(\Rep_{\CC}G\).

We use the notation of the introduction.
For \(q\ge3\) we seek a simple whose image is the Steinberg character,
of degree \(q^9\). This suffices by \cite[Proposition 1.1]{U}
and \cref{BC:lem:table}.

Write \(A=q^3,\ H=(2,q-1)\). Use the same letters
\(X_e\) and class sums \(K_e\) as in \cref{Cycles:sec:ordinary}.
In \(C\) these are the \(H\) classes of transvections.
In \(B\) there is just one class, the negatives of
reflections in the spinor kernel, with hyperplane sign
\(\epsilon\) equal to the quadratic character at \(-1\).
The common degree \(D\) in the two cases is
\[
       D=(A^2-1)/H\quad(C),\qquad D=A(A+\epsilon)/2\quad(B).
\]
The union of these classes is stable under taking powers
prime to the element order. Its class sum is \(K\), the
corresponding sum of simples is \(X\), and \(c\) denotes
the number of letters. Hence \(x_i=\lambda_i(X)\) is a
rational integer. It is the mean of the ordinary central
scalars of \(K\) with probabilities given by the fractions
of \(d_i\) contributed by the ordinary constituents.
We call the variance \(\delta_i\). In particular it is zero
when \(\chi_i\) is irreducible.

\subsection{The negative cycle of length two}
Until \cref{R3:sec:three} suppose \(q\ge4\).

Use
\[
\begin{gathered}
 r=4,\quad R=(q^2+1)/H,\quad a=q^4,\quad
       \beta=D-Ra<0,\qquad B=(q^2-1)(q^6-1),\\
       d=a^2B=a^4L,\qquad
       L=(1-q^{-2})(1-q^{-6})>93/100 .
\end{gathered}
\]
Let \(\nu\) be the largest prime of \(R\), \(P\) its
Sylow subgroup in the norm-one torus on a four-space.
Then \(C_G(t)=T\) is the same for every \(1\ne t\in P\),
of index \(d\), and the normalizer acts by four field
powers. These assertions and \(d\equiv4\bmod R\) follow
from \cref{Cycles:sec:ordinary}. All prime divisors of \(R\)
are one modulo four, and \(R\ge13\).

\begin{lemma}\label{R3:lem:five}
Either \(\nu\ge13\) or \(R=25\).
\end{lemma}
\begin{proof}
Only \(R=5^b\) needs proof. For even \(q\), a primitive
prime of \(2^{4f}-1\) exists by \cite{Zsig} and divides
\(R\), forcing \(f=1\), a contradiction. For odd \(q\)
we have \(q^2+1=2\cdot5^b\). Unique factorization in
\(\ZZ[\mathrm i]\) implies that one coordinate of
\((1+\mathrm i)(1+2\mathrm i)^b\) is \(1\) or \(-1\).
Indeed the factors \(q\pm\mathrm i\) are coprime away
from the prime above two.

Write \(b=2v+j\) with \(j=0,1\). The number in question is
\[
      w_j(1+4u)^v,\qquad u=-1+\mathrm i,\quad
                w_0=1+\mathrm i,\quad w_1=-1+3\mathrm i .
\]
For \(v>0\) the real part differs from \(\Re w_j\)
by an integer of exact two-adic valuation \(3+v_2(v)\).
The linear term gives this valuation since
\(\Re(w_j u)=-2\), and all higher terms have larger
valuation since \(w_j u^k\) has even coordinates for
\(k\ge1\) and \(v_2\binom vk\ge v_2(v)-v_2(k)\).
The imaginary part for \(j=1\) is three modulo eight.
For \(j=0\) it is one modulo eight. When \(v\ge2\)
its difference from one has exact valuation
\(4+v_2(v(v-1))\). Indeed the linear term vanishes,
\(\Im(w_0u^2)=-2\), and
\(\binom vk=\frac{v(v-1)}{k(k-1)}\binom{v-2}{k-2}\)
gives strict dominance over terms \(k\ge3\).
This leaves \(b\le2\), as required.
\end{proof}

\begin{proposition}\label{R3:prop:short}
Let \(\xi\) have order \(\nu\) on \(P\) and extend it
trivially on the complementary factor of \(T\).
There is a signed column
\[
    V=\sum_{i\in I} c_i e_i-e_*,\qquad
       0\in I,\quad c_0=1,\quad |I|=4,\quad c_i=\pm1 ,
\]
with the following properties, writing \(W_i=V(i)d_i\).
\begin{enumerate}
\item The weights sum to zero. On \(I\),
\(d_i\mid d,\ W_i\equiv1\bmod R\), and
\(\lambda_i(J)\equiv\deg J\bmod R\OO\) for every
integral fusion test \(J\), with \(\OO\) the algebraic
integers. Every position in \(V\) is in the principal
geometric block at \(\nu\).
\item \(D'=\Ind_T^G(1-\xi)=R^0-\varrho\) has five terms
with coefficients \(\pm1\) and distinct scalars of \(K\).
We have \(\chi_*=\varrho\) irreducible of degree \(B\),
with scalar \(\beta\) at each \(K_e\). Every position
pairs with \(D'\) to its indicated coefficient.
\item \(d\mid\sum_i W_i\lambda_i(J)\) in \(\OO\).
For \(t\) of order \(\nu\) in \(P\) there is a simple \(f'\)
of degree \(d\) with \(\chi_{f'}=\chi_{X_t}-\chi_V\).
The spectrum of \(V+e_{f'}-e_{X_t}\) has absolute value
at most \(16\). Its Galois means are nonnegative and
at most \(6\nu/(\nu-1)\).
\end{enumerate}
\end{proposition}
\begin{proof}
These are \cref{Cycles:lem:ordinary,Cycles:prop:column,Cycles:lem:extra}
with the following details. For the last estimate in place
of \(8\nu/(\nu-1)\) observe that the doubled contribution
can occur for at most two of the four powers, by the
quadratic equation in the orbit formula there.
For the ordinary scalar count, the class-product proof
works with the union of classes. The norm of the constant
part is four and the unit coefficient is one, forcing
three further signs.

The largest prime gives at least three orbits on nontrivial
characters of its Sylow group. When \(R=25\), use
\cite[Theorem 3.4]{U} for the array, and
\cite[Proposition 4.2]{U} with \(q^8>4\cdot6(1+\sqrt5)\).
For other \(R\) the hypotheses on the primes in
\cref{Cycles:prop:column} follow from \cref{R3:lem:five}.
The bound on \(R\) for \(C\) always holds, and for \(B\)
only \(q=5\) requires an argument.

In that case suppose a nonunit constant degree is prime
to five. As in \cref{Cycles:lem:div} apply
\cite[Theorem 7.2]{U} to the six long roots of the symplectic
dual root system. Since \(13>12\), the eigenvalues of
the lifted parameters are all signs. On the short roots
the deficit is zero for a central lift and \(16\) otherwise.
Its mean is an integral multiple of \(13\). Hence
the unipotent part of \(\chi_i\) has degree \(d_i\) or
\(3d_i/16\). Both are prime to five, whereas all its terms
have degree divisible by five by \cite[Lemma 7.3]{U}
and exclusion of the trivial constituent. This contradiction
verifies the remaining input.
\end{proof}
\section{Three denominators}

For each letter use the coordinate
\[
    y_{i,e}=(\lambda_i(X_e)-\beta)/R,\qquad
               z_e=y_{X_t,e},\quad z'_e=y_{f',e}.
\]
On the original five positions the unit has all coordinates
\(a\) and the star all coordinates zero. For a polynomial
in the coordinates put
\[
 \mathcal M(P_1)=\sum_i W_i P_1({\bf y}_i)
                       +d(P_1({\bf z}')-P_1({\bf z})).
\]

\begin{lemma}\label{R3:lem:lines}
All moments of \(\mathcal M\) through degree three vanish.
The original coordinates at a given position are equal
rational integers \(y_i\). The extra coordinates \(z_e,z'_e\)
are rational, and their differences are integers divisible
by the square of their common denominator \(m\). Here
\(m\mid R/(R)_\nu\).
\end{lemma}
\begin{proof}
Apply the proof of \cref{Cycles:lem:mixed}.
We recall the argument and check its bounds at the endpoint.
The original coordinates are algebraic integers, and the
original sum at any monomial is divisible by \(d\) by
\cref{R3:prop:short} and \((R,d)=1\). The restriction of
\(\chi_{X_e}\) to \(P\) is rational by symmetry and the
coprime element orders at the two canonical labels.
Consequently \(D-\chi_{X_e}(t)\) is divisible by \(|P|\),
by grouping characters of \(P\) of equal order. Only
faithful characters contribute, one copy of each giving
\(|P|\). Thus the \(z_e\) have common denominator
\(m\mid R/(R)_\nu\). In degree one the equation for
\(\chi_{f'}\) gives \(\mathcal M=0\), so the differences
are algebraic integers.

If the moments vanish through degree \(k\), \(1\le k\le3\),
the differences are in \(m^{k-1}\OO\). Indeed for each
prime dividing \(m\) take a coordinate \(z_e\) of full
denominator there. The first difference term in
\((z'_e)^k-z_e^k\) has strictly least valuation if nonzero,
since \(k\) is a unit there. It must be integral. Then use
the mixed differences at \(T_jT_e^{k-1}\) for the remaining
coordinates. Thus \(m\mathcal M(P_1)/d\) is integral
in degree \(k+1\). For a monomial of degree \(j\)
each conjugate of \(\mathcal M(P_1)\) is bounded by
\(16a^j\), by symmetry of the modular matrix and the
spectrum in \cref{R3:prop:short}, since the shifted letter
has nonnegative coefficients and degree \(a\).
For \(j\le3\) use
\(16m/(La)\le16(q^2+1)/(5Lq^4)<1\).
This proves the vanishing by induction.

Only the two-letter case requires collinearity. The
original weights reduce to \(1,1,1,1,-4\) modulo \(R\)
and the extra ones to \(4,-4\). As \(R>8\) and \(B<d\),
the only proper nonempty zero subsums are the original
set and the extra pair. Group equal points and remove
a cancelling pair. At most seven points remain, all
of nonzero weight. Unless they are collinear, one can
separate a point by three lines. If a line contains at
least five points, isolate a point off it. Otherwise,
from any chosen point there are at most three others
in one direction and at most six altogether. Partition
them into at most three singletons or pairs from distinct
directions, pairing a largest group with the rest if
it is a majority, or pairing two halves of the grouped
list otherwise. The product of the line equations
contradicts the moments. Hence all the original points
lie on the line through the origin and \((a,a)\).
Their common coordinates are rational by powering
the classes, and the first moment now gives rationality
of the extra differences. The same rationality is
immediate with one letter.
\end{proof}

Set \(h_i=d/W_i\) on the three nonunit constant
positions. These are nonzero signed integers,
\(h_i\equiv4\bmod R\). Reorder them so that
\(H_1=|h_1|\le H_2=|h_2|\le H_3=|h_3|\).

\begin{lemma}\label{R3:lem:den}
One has \(H_1>q^{7/2}\).
\end{lemma}
\begin{proof}
The degree equation is
\[
       \frac1{h_1}+\frac1{h_2}+\frac1{h_3}
              =E_0:=\frac{B-1}{d}<a^{-2}.
\]
The denominator on the right in lowest terms is
\(d/q^2=q^{14}L\), since \(B-1=q^2(q^6-q^4-1)\).
It divides \(H_1H_2H_3\).

Suppose \(H_1\le q^{7/2}\). Then
\(1/H_1\le2/H_2+E_0\), whence
\(H_2\le2.01 H_1\) by \(q\ge4\).
Since \(h_1+h_2\equiv8\bmod R\) and \(R\ge13\),
its absolute value is at least five. Thus
\[
     \frac1{H_3}\ge\frac5{H_1H_2}-E_0,\qquad
     H_1H_2H_3\le
       \frac{(2.01)^2q^{14}}{5-2.01/q}<Lq^{14}.
\]
This is impossible.
\end{proof}

\begin{theorem}\label{R3:thm:separate}
The two extra points are equal.
\end{theorem}
\begin{proof}
Fix a letter, abbreviate its extra coordinates by \(z,z'\),
and suppose \(b=|z'-z|\ne0\), so \(b\ge m^2\).
All coordinates have absolute value at most \(a\).
Reorder the three nonunit constants again, now by distance
\(D_1\le D_2\le D_3\) of their coordinates from \(z'\).
Put \(H'=H_1\) of \cref{R3:lem:den}. We claim
\[
  D_3\ge .32H'b,\qquad D_2\ge .23H'b,\qquad
                                          D_1\ge .16H'b .
\]
For \(j=3,2,1\) successively use the zero moment at
\((T-z)\prod_{k>j}(T-y_k)\), dividing by
\(d\prod_{k>j}D_k\). The first \(j\) distances give
factors \(|y_i-y_k|\le2D_k\) for \(i\le j<k\).
The star weight divided by \(d\) has absolute value
\(1/a^2\). Including also the unit, we obtain
\[
 b\le \frac{2^{3-j}j}{H'}(D_j+b)
      +\frac{a^{2-j}+ (2a)^{4-j}/d}{\prod_{k>j}D_k}.
\]
Here \(H'>q^{7/2}\ge128\). For \(j=3\) the last
term is less than \(0.005\), and for \(j=2\) it is
less than \(0.025/b\) by the first bound. For \(j=1\)
it is at most
\[
      \frac{a+8/(aL)}{.32\cdot .23\cdot (H')^2 b^2}
                                    <0.214/b^2.
\]
Substitution gives the three bounds.

Now use \(P_1(T)=(T-z)\prod_{i=1}^3(T-y_i)\)
and \(TP_1\). For every \(j\), rationality and
\cref{R3:prop:short} give
\(|\mathcal M(T^j)|\le(15/2)a^j\) by Galois averaging.
For \(TP_1\) only the top two powers matter, the
subleading coefficient being at most \(4a\) in
absolute value. Its star contribution vanishes. Thus
\[
  |z'| b D_1D_2D_3
          \le \big(5\cdot15/2+16\big)a/L<58a ,
\]
including the unit. But
\[
       D_1D_2D_3>.011 q^{21/2}b^3>90ab^3 .
\]
This is impossible for \(z'\ne0\) by \(|z'|\ge1/m\).
For \(z'=0\), evaluate \(P_1\) itself. The star term
divided by \(d\) is at most \(ba\), so
\(b D_1D_2D_3\le(15/2+16)/L+ba\), again impossible.
\end{proof}

\begin{corollary}\label{R3:cor:nodes}
The original \(y_i\) are
\[
                   a,\ q^2,\ q,\ 0,\ -q ,
\]
in decreasing order, and their weights in that order
are given by
\[
                W_i\prod_{j\ne i}(y_i-y_j)=d .
\]
\end{corollary}
\begin{proof}
The first four moments, starting with order zero,
now vanish on the original weights. No proper nonempty
subsum is zero by reduction modulo \(R\), so Vandermonde
gives five distinct points. The derivative products on
the left are equal to the moment of order four, a
positive multiple \(Nd\) of \(d\) by the unit formula
and \cref{R3:prop:short}. Also \(N\le(15/2)/L<R\).
Modulo \(R\) the four constant coordinates have first
three power sums zero and include \(a\equiv1\).
Newton's identities give their monic polynomial
\(T^4-1\) modulo \(R\). Its derivative at \(a\), with
the star factor \(a\), gives \(Nd\equiv4\equiv d\bmod R\).
Thus \(N=1\).

At the star this gives \(\prod_{i\in I}|y_i|=q^8\).
All factors are powers of \(p\). A primitive prime
of \(p^{4f}-1\) divides \(R\) by \cite{Zsig}, so the
fourth-power congruence forces powers of \(q\).
All nonunit absolute values are strictly below \(a\)
since the group is simple, no such label has trivial
constituent, and \(\beta<0\). A primitive prime of
\(q^6-1\) divides a gap \(a-y_i\), forcing \(-q\).
At any prime dividing \(R\) the residue \(-a\) must occur,
by the polynomial \(T^4-1\). Since \(q\) has order four
there and \(a=q^4\), the only possibilities are \(q^2\)
and \(-1\). The latter would give a factor \(q^4+1\)
in the unit product \(d=q^8(q^2-1)(q^6-1)\), impossible
by a primitive prime divisor of \(q^8-1\) \cite{Zsig}.
This gives \(q^2\), and the product and distinctness
give the last coordinate \(q\).
\end{proof}
\section{Matching the signs with ordinary characters}

\begin{lemma}\label{R3:lem:ordinary}
The ordinary terms of \(D'\) have the very same signed
degrees and letter scalars as in \cref{R3:cor:nodes}.
For any categorification, at \(q^2\) and \(-q\) the
image of the simple is the corresponding irreducible.
\end{lemma}
\begin{proof}
First apply \cref{R3:cor:nodes} to the standard category
\(\Rep_{\CC}G\) with its tautological based isomorphism.
In its ordinary double, a simple is given by a class
representative \(g\) and a simple of \(C_G(g)\), and
its dimension is a multiple of \(|g^G|\). On the
simples over the identity its fusion character is
evaluation at \(g\) or \(g^{-1}\), by the double
braiding formula \cite{EGNO}. Since the position is
principal at \(\nu\), evaluation on every ordinary
character is congruent to the degree at a place over
\(\nu\). Hence \(g\) has \(\nu\)-power order. Indeed
on the exterior powers of the regular representation
these congruences say that its characteristic polynomial
reduces to \((T-1)^{|G|}\). Each cycle of \(g\) has
length \(|g|\), giving the claim.

A nonidentity such class has size \(d\). Every position
here has degree below \(d\), by \cref{R3:lem:den} and the
star and unit degrees. Thus all five are over the
identity and their ordinary images are irreducible.
The five scalars are distinct, so the pairings identify
all the ordinary terms.

Returning to the arbitrary category, the signs in order
are \(+,-,+,-,+\), and the degrees at \(q^2,q,-q\) are
respectively
\[
   q^2(q^4+q^2+1),\qquad
       d_+=q^4(q+1)(q^3+1)/2,\qquad
       d_-=q^4(q-1)(q^3-1)/2 .
\]
The first degree is smaller than \(B\), the only other
negative degree, so the negative pairing there uses
and exhausts the corresponding term. The unit cannot
occur at the nonunit positive positions. Since
\(d_-<d_+\), the same argument at \(-q\) proves the
claim.
\end{proof}

We shall normally need only \(-q\). For two fields
we also need \(q\). We give the extra argument here.

\subsection{A small variance estimate}

\begin{lemma}\label{R3:lem:ratio}
For every nontrivial irreducible ordinary character,
write \(b\) for its normalized trace at a letter.
The bounds on \(b\) are given by
\[
 \begin{array}{c|c}
 C_3(5)&[-0.46,(1+1/\sqrt5)/2]\\
 C_3(8)&[-1/7,4/7]\\
 B_3(5)&[-11/20,11/20].
 \end{array}
\]
\end{lemma}
\begin{proof}
For \(C\) take a totally isotropic three-space.
The radical \(N\) of its stabilizer is the additive
group of symmetric three by three matrices. It and
its opposite generate the group. Indeed they contain
the root groups for \(\pm2e_i,\ \pm(e_i+e_j)\), and
the Weyl representatives for the long roots give sign
changes, hence the remaining root groups. Since the
two radicals are conjugate, the \(N\)-fixed fraction
is at most one half on every nontrivial irreducible.

Average a transvection in \(N\) over the Levi, thus
over the matrices \(eww^{\mathsf t}\) with \(w\ne0\).
For \(q=5\), on a nontrivial weight the average over
all vectors, including zero, is a normalized quadratic
Gauss sum of absolute value at most \(1/\sqrt5\).
Deleting zero, the exact lower bound is
\(-(125/\sqrt5+1)/124>-0.46\), and the upper
bound is at most \(1/\sqrt5\). In higher rank the estimate only
improves. These assertions follow by diagonalizing the
quadratic form and using the one-variable Gauss sum.
The total average thus lies between \(-0.46\) and
\((1+1/\sqrt5)/2\).

For \(q=8\), on a nontrivial weight the phase is a
nonzero quadratic form followed by a nontrivial additive
character. Among all vectors the fraction of zeros of
the form is at most \(2/q\), by the polynomial zero bound,
and deleting zero only decreases the fraction. Averaging
over scalar multiples of each nonzero vector gives
one at zeros and \(-1/(q-1)\) elsewhere since squaring
permutes the field. The upper average on nontrivial
weights is therefore at most \(1/(q-1)\). This proves
the stated bounds.

For \(B_3(5)\) write the letter as \(u=-r_w\) and take
a hyperbolic plane perpendicular to \(w\). Use the
radical \(N\) of the stabilizer of one of its singular
lines. As in \cref{Cycles:lem:ratio}, this is the additive
group of the five-space \(W\) perpendicular to the
plane, with weights permuted by \(u\) as \(r_w\).
Again opposite radicals generate by their root groups,
giving fixed fraction at most one half. On the nonzero
weights the fraction fixed by \(u\) is at most \(1/4\).
Indeed in \(W\) each nonzero norm has at least
\(5^4-5^2\) vectors and the nonzero singular set has
\(5^4-1\), while the corresponding count on the
four-dimensional hyperplane is at most \(5^3+4\cdot5\).
Multiplicity is constant on these sets by the action of
\(\Omega(W)\), using Witt extension and correction of
determinant and spinor norm on a nondegenerate part of
the perpendicular space.

Let \(M=\Omega(W)\) in the Levi. On the nontrivial
\(M\)-part of the \(N\)-fixed space the absolute
normalized trace of \(u\) is at most \(3/4\).
Indeed \(u\) acts on \(W\) by the negative of a reflection
and normalizes \(M\). Repeat the radical argument inside
\(W\) with a hyperbolic plane perpendicular to \(w\).
On the three-space for this second radical a nonsingular
orbit has at least \(5^2-5\) vectors, with at most
\(5+4\) fixed, and transitivity follows by correction
on the perpendicular plane. On singular vectors use the
six singular lines of the three-space, at most two
in the fixed plane. Each orbit projects uniformly to
these lines since \(\Omega_3(5)\) is transitive on them.
This gives fixed fraction at most one half off the
zero weight. The two opposite radicals inside \(M\)
again generate, proving the bound.

Finally the fraction fixed by \(NM\) is less than
\(1/40\). Write \(P_0\) for the first line stabilizer.
Then \([P_0:NM]\le 2(5-1)\) by the Levi description,
and \(P_0\) has three double cosets by the action on
singular lines (the line itself, perpendicular lines
and the others). In this assertion the usual orthogonal
orbits remain single orbits in the spinor kernel by
correction on a nondegenerate complementary space.
There are at most \(3\cdot8^2\) double cosets of
\(NM\), hence the dimension fixed by \(NM\) is at
most \(\sqrt{3\cdot8^2}\) by reciprocity. The degree
is at least \(5^4-5^2\) by a nonzero \(N\)-weight.
Combining these estimates bounds the absolute ratio
by \((1/4+3/4)/2+\sqrt{3\cdot8^2}/600<11/20\).
\end{proof}

\begin{proposition}\label{R3:prop:other}
For \(q=5,8\) the image at \(q\) is irreducible too.
\end{proposition}
\begin{proof}
Fix one letter and let \(\Delta_i\) be the variance of
its ordinary scalar. This is the fusion eigenvalue of
the integral test
\[
      J_e=\sum_g m_g X_g-X_e^2,\qquad K_e^2=\sum_g m_g K_g ,
\]
where \(g\) runs over class representatives. The classes
in this proposition are inverse stable. All variances
other than that at \(q\) vanish by \cref{R3:lem:ordinary}
and the star and unit images. At \(q\) we obtain
\[
       hR\mid\Delta_i,\qquad h=d/d_+=2q^4(q-1)(q^3-1).
\]
Indeed \(d\mid d_+\Delta_i\) and \(R\mid\Delta_i\)
by \cref{R3:prop:short}, and \((h,R)=1\). We use this divisibility in \(\OO\)
and bound every conjugate of the quotient.

If the image at \(q\) does not contain the ordinary
positive term of degree \(d_+\), it contains the one
of degree \(d_-\) by pairing, since the unit is absent.
Separate one copy. The remainder has degree fraction
\[
  f_0=1-d_-/d_+=\frac{2q(q^2+1)}{(q+1)(q^3+1)}.
\]
Its mean normalized trace at the letter is
\[
      \mu=\frac{\beta+Rq+(d_-/d_+)(Rq-\beta)}{f_0D}
       =\begin{cases}
          0&(C),\\
          q^{-3}&(B).
         \end{cases}
\]
Indeed
\[
    D\mu=\beta+Rq\,\frac{d_++d_-}{d_+-d_-}
         =\beta+\frac{q^4+1}{H},
\]
using \(R=(q^2+1)/H\) and
\((d_++d_-)/(d_+-d_-)=(q^4+1)/(q^3+q)\).
If the ratios are in \([-b_-,b_+]\), the mean square
on this remainder is bounded by
\(b_-b_+ +(b_+-b_-)\mu\), by expanding the product
of the two distances to the endpoints.
It follows that
\[
 \frac{\Delta_i}{hR}
  \le \frac{(\beta-Rq)^2}{hR}
       +\frac{D^2f_0}{hR}\big(b_-b_++(b_+-b_-)\mu\big)<1.
\]
For clarity, the first term is below \(1/40\) in the
three cases. The factor \(D^2 f_0/(hR)\) in \(C\)
is \((q^6-1)/(H q^3(q^2-1))\), hence below \(2.61\)
and \(8.13\) respectively. In \(B\) it is below \(2.65\).
The bounds from \cref{R3:lem:ratio} give the last parenthesis
below \(0.34,0.082,0.303\), respectively. The estimates
apply equally in every embedding, since powering
permutes the letters. The norm gives \(\Delta_i=0\).
This holds at each letter, contradicting the presence
of the term of coordinate \(-q\). Thus the term of degree
\(d_+\) occurs and exhausts the position.
\end{proof}
\section{The cycle of length three}

Use a negative cycle except at \(q=5,8\), where
we take a positive cycle. With \(\eta=-1\) or \(+1\)
respectively, set
\[
 \begin{gathered}
   t_3=(A-\eta)/H,\qquad
   R_3=\begin{cases}
     (q^2-q+1)/(3,q+1)&(\eta=-1),\\
     q^2+q+1&(\eta=1),
        \end{cases}
   \qquad m_3=t_3/R_3,\\
   d_3=A^6L_3,\qquad
   L_3=(1+\eta/A)(1-q^{-2})(1-q^{-4})>9/10,
         \qquad \beta_3=D-t_3 A .
 \end{gathered}
\]
Here \(\beta_3\le0\) in the negative case. In the positive
case \(\beta_3=t_3\) in \(C\) and \(\beta_3=A\) in \(B\).
In either case the order of \(q\) at every prime of \(R_3\)
is six or three respectively, by the cyclotomic factors.
The normalizer action on the corresponding cyclic
Sylow subgroups has order six, and the common centralizer
is cyclic of order \(t_3\) and index \(d_3\).
For both signs this is \cref{Cycles:lem:torus}.
Also \(R_3>12\) in \(C\), \(R_3>18\) in \(B\).
Indeed at \(q=4\) it is \(13\), at \(q=5,8\) it
is \(31,73\), and otherwise the denominator three
requires \(q\ge11\).

For each sign \cref{Cycles:lem:ordinary} gives the ordinary
difference \(D'_3=R^0_3-\delta_3\varrho_3\) for the given
charge. Here \(\delta_3=\eta\), the torus has split rank
zero or one respectively, and the scalar at \(K_e\) on
\(\varrho_3\) is \(\beta_3\). The seven terms of \(D'_3\)
have coefficients \(\pm1\) and distinct scalars at \(K\).
One is Steinberg.

\subsection{The transfer}

Take a charge of prime order at the largest prime of
\(R_3\). By \cref{Cycles:prop:column} for the
negative sign and its proof with the preceding inputs
for the positive sign, its column \(V_3\) has a
constant part of squared norm six containing the unit
once, and a single varying position of image
\(\varrho_3\). Its full image is \(D'_3\). Indeed
the cyclic case uses \cite[Corollary 4.5]{U} and the
dual weight bounds verified by \(R_3>12\) or
\(R_3>18\) as applicable. The weights \(W_{3,i}=V_3(i)d_i\)
sum to zero, and reduce on constant positions to
\(V_3(i)^2\bmod R_3\). Also \(R_3\mid cD-x_i\)
on all its positions. Put
\[
              Z_i=(x_i-c\beta_3)/(ct_3).
\]
The unit and the varying position have \(Z_i=A,0\)
respectively and zero variance.

The columns \(V,V_3\) are perpendicular by the proof
of \cref{Cycles:lem:perp}. Indeed both centralizer
orders omit the other's chosen prime, since the relevant
orders are four and six or four and three. Thus there
is a common nonunit position. By \cref{R3:cor:nodes},
\[
         cD-x_i=cR(a-y_i)
\]
at this position. Divisibility by \(R_3\) forces
\(y_i=-q\) in the negative case and \(y_i=q\) in
the positive case, since \(a=q^4\). Thus \(\delta_i=0\)
by \cref{R3:lem:ordinary,R3:prop:other}, and
\(cD-x_i=ct_3 q(q^2+1)\), giving \(Z_i=-q\).

For the application of \cref{BC:prop:transfer} we will prove
\begin{equation}\label{R3:eq:last}
           \sum_i W_{3,i} Z_i^j\delta_i^k=0
                                \qquad(j+2k\le4).
\end{equation}
The variance is the eigenvalue of the test obtained
by replacing \(K^2\) by its canonical expansion and
subtracting \(X^2\), as in \cref{BC:sec:columns}. By
\Aref{Proposition 22.1} every canonical term in this
test occurs in \(X^2\). Hence it suffices that \(V_3\)
have zero eigenvalue on all constituents of words
of length at most four in the letters.

For the negative sign the shifted letters
\(X_e-\beta_3\mathbf1\) are positive and have degree
\(t_3 A\). The column sum against each word of length
\(j\) in them is divisible by \(d_3 R_3^j\)
by \cite[Propositions 4.1 and 4.3]{U}. Its absolute value
is at most \(7(t_3 A)^j\) when rational by
\cite[Remark 4.4]{U}. Here the letter values on the
column need not be rational separately. Instead use
the bound \(12(t_3 A)^j\) in general, keeping seven
in even characteristic where the one letter has
rational eigenvalues. Vanishing of the sum excludes
the nonzero spectrum on these constituents by positivity
of real parts in \cite[Proposition 4.3]{U}. Thus it
suffices for \(q\ne4\) that
\[
                 b\,m_3^4<(9/10)q^6,\qquad
        b=12\ \text{for odd }q,\quad b=7\ \text{otherwise}.
\]
For odd \(q\ge7\), \(m_3=(q+1)/2\) suffices directly,
and with \(m_3=3(q+1)/2\) use \(q\ge11\) and
\(12(18/11)^4<(9/10)11^2\).
For even \(q\ge16\) use \(m_3=q+1\), or
\(q\ge32\) if \(m_3=3(q+1)\), with
\(7(99/32)^4<(9/10)32^2\).
For the positive sign the shifted letters have
absolute coefficient norm weighted by degree at most
\(1.04t_3 A\). The divisibility is unchanged, by
\(R_3\mid D-\lambda_i(X_e)\) and \((d_3,R_3)=1\).
Since \(12(1.04m_3)^4<(9/10)q^6\) for
\(m_3=(q-1)/H\) in the two fields, all shifted
moments vanish. Expand to recover the unshifted
words, and apply the same positivity argument.

It remains to verify the fourth moment at \(q=4\),
where \(R_3=13,\ m_3=5\). The same inequality through
degree three holds since \(7\cdot5^3<(9/10)4^9\).
Here \(X\) is the single transvection label. As in
\cref{BC:lem:moments}, use \cite[Theorems 14.1 and 15.1]{U}.
The cyclic centralizer has order \(13\cdot5\) and the
normalizer index is six, so there are two charge orbits.
Inversion on the factor of order five implies \(N_4=1\).
A first occurrence at the fourth power would give
\(D^4\ge 2\cdot13^3 d_3\cdot25\), impossible since
\(D<t_3 A\), \(d_3>(9/10)A^6\) and
\((13/2)5^4<25(9/10)4^6\).

Finally the residue condition of \cref{BC:lem:residues}
applies. For the positive sign the proof starts in the same
way. A nonzero \(Z_i\) at zero variance is the normalized
scalar of a term of \(R^0_3\). At elements of the
torus with nontrivial chosen Sylow part each unipotent
term has value its sign, by the regular semisimple
value formula and orthogonality. Thus its signed degree
reduces to one. For \(B_3(5)\), where \(R_3\nmid D\),
the letter element lies in the torus. On the chosen
Sylow group \(P'\) the difference
\(v\mapsto\rho(uv)-\rho(v)\), for the letter element
\(u\), is a virtual character supported at the identity.
Consequently \(|P'|\mid\rho(u)-\rho(1)\), giving
integrality of the normalized scalar at the chosen prime.
In \(C\) this follows already from \(R_3\mid D\).
The ordinary moments through degree five and Newton's
identities yield the six distinct roots of \(T^6-1\)
on reduction, using \(A^6\equiv1\bmod R_3\).
This is exactly the condition used in the transfer.

We have three distinct zeros of the variance at
\(A,0,-q\). With \(K_0=4,\ j=2,\ r=6\), the inequalities
in \cref{BC:prop:transfer} hold, since \(8-2=6\)
and \(8\ge6\). By \eqref{R3:eq:last} that proposition
forces all variances to vanish. The seven distinct
ordinary scalars in \(D'_3\) then require seven positions.
There is no cancellation between them and each term has
an individual lift. In particular we have the Steinberg
lift, proving the assertion for \(q\ge4\).
\section{The field of three elements}\label{R3:sec:three}

Now \(q=3\), \(A=27\). Use just the positive cycle
of length three. Its torus has order \(R_3=13\),
its normalizer acts with order six, and
\[
          d_3=3^9\cdot 8\cdot80\cdot28
                       =27^6 L_3,\qquad L_3>9/10 .
\]
Use \cref{Cycles:lem:torus,Cycles:lem:ordinary} with
\(h=3,\ \eta=1\). In \(C\) this gives \(D=364\) and
\(\beta_3=13\). For \(B\) the hyperplane is now negative
and the torus contains no letter element. Hence the
semisimple value formula gives \(\beta_3=0\), and
\(D=351\).

Recall the cyclic case of \cite[Propositions 4.1 and 4.3]{U}.
The two signed columns have degree zero and ordinary
image \(D'_3\) for the corresponding charge. On their
constant positions \(I_3\) use weights \(W_i=c_i d_i\)
with \(c_i\) the column coefficient. There are also
two varying positions of one degree \(d_*\) where the
values of each letter coincide. Collapse them to one
position \(*\) of weight given by the sum of their
signed degrees. On the at most seven resulting positions
the weights have no proper nonempty zero subsum, and
all letter eigenvalues are divisible by \(13\) in
\(\OO\). All words of length through five have zero
column moment, and every constituent has zero eigenvalue
on the column, since
\[
                       12\cdot28^5<d_3 .
\]
The order six moment divided by \(13^6\) is integral
over \(d_3\ZZ\), in the sense of belonging to \(d_3\OO\).

In \(C\), \(13>4\cdot3\) gives the varying lift at once
by \cref{Cycles:prop:column} with the positive torus
in place of the negative one. Its proof uses the same
dual group, degree hypothesis and cyclic lifting result.
In particular the varying scalar of each letter is \(13\).
The two letter coordinates coincide, by the affine
consequence of \cite[Lemma 8.1]{U}, since their mixed moments
vanish through degree five and they agree at the unit
and the star, of different values. Thus each letter
coordinate is rational by powering, and
\[
                Z_i=(\lambda_i(X_e)-13)/13
\]
is an integer, with \(Z_0=27,\ Z_*=0\).
On the other positions \(|Z_i|<27\). Indeed the
two classes together average over the nonidentity
elements of the transvection groups in each direction,
giving normalized trace at least \(-1/2\), and the
maximum is strict off the unit.

In \(B\) use \(Z_i=\lambda_i(X)/13\), an integer by
the involution class, with \(Z_0=27\). Here we have
yet to identify the star. Off the unit we have
\begin{equation}\label{R3:eq:ratio3}
                      |Z_i|<21.
\end{equation}
In fact in the first radical argument of
\cref{R3:lem:ratio} the fraction fixed on nonzero weights
is at most \((3^3+2\cdot3)/(3^4-3^2-1)=33/71\).
The same transitivity proof applies in the five-space.
Thus the absolute ratio is at most \((1+33/71)/2<7/9\).

In both cases \cite[Lemma 6.1]{U} gives seven distinct
positions, six constant signs and one varying sign
per column after relabeling, with
\begin{equation}\label{R3:eq:seven}
          W_i\prod_{j\ne i}(Z_i-Z_j)=N_0 d_3 ,
                      \qquad N_0\in\ZZ_{>0}.
\end{equation}
The moment is rational. By \cite[Remark 4.4]{U} applied
to a letter in degree six, the lower moments removing
any shift, we have
\[
             N_0\le (13/2)\,28^6/d_3<10 .
\]
Now \(W_i\equiv1\bmod13\) on \(I_3\). With \(t=Z_*\bmod13\),
Newton's identities on the coordinates shifted by
\(Z_*\) give
\begin{equation}\label{R3:eq:roots13}
          \prod_{i\in I_3}(T-Z_i)
                      \equiv (T-t)^6-(1-t)^6\bmod13.
\end{equation}
The unit derivative, including the varying factor,
gives \(N_0\equiv(1-t)^6\bmod13\), since \(d_3\equiv6\).
The right side is zero or a sign, so \(N_0=1\).

\begin{lemma}\label{R3:lem:zero3}
In \(B_3(3)\) the varying coordinate \(Z_*\) is zero.
\end{lemma}
\begin{proof}
Each nonunit gap \(27-Z_i\) is positive and less than
\(54\). Their product is \(d_3\), of three-adic valuation
nine. At all nonzero coordinates off the unit we have
\[
      27\mid d_i Z_i,\qquad
              v_3(27-Z_i)=v_3(Z_i)\le2 .
\]
The first assertion follows from
\(\chi_i(u)=d_i Z_i/27\) at the involution.

Among coordinates of valuation two, no two can agree
modulo \(27\). Indeed if two agreed, then in the derivative
at one of them the factors joining to other nonzero
nonunit coordinates would have valuations at least
those in the unit derivative, with at least one strict
increase. The factor to the unit is unchanged, and
if zero occurs its factor drops only from valuation
three to two. This would give \(v_3(d_i)\le0\) by
\eqref{R3:eq:seven}, contrary to \(27\mid d_i Z_i\).
Hence at most two coordinates have valuation two.
If zero were absent, the total valuation of the six
gaps would be at most eight. So zero occurs.

Suppose zero is a constant coordinate. Then both
\(1-t\) and \(-t\) are sixth roots of unity modulo
\(13\), by \eqref{R3:eq:roots13}. Those roots are
\(\{\pm1,\pm3,\pm4\}\), so \(t=4\) or \(10\).
The other five coordinates besides \(27,0\) have
valuations adding to six. At least one has valuation
two and at least two have valuation one. Their possible
residues are obtained by adding \(t\) to zero and
the six roots, then discarding \(0,1\).

For \(t=4\) the remaining residues are \(3,4,5,7,8\).
An integer of absolute value below \(21\) and valuation
one is among
\(\pm3,\pm6,\pm12,\pm15\). Only \(3,-6\) meet
these residues, and the gap at \(-6\) is \(33\),
which does not divide \(d_3\). This is too few.
For \(t=10\) the residues are \(6,7,9,10,11\).
Among \(\pm9,\pm18\) only \(9\) meets them, so
four coordinates of valuation one are needed.
The candidate \(-6\) is still excluded by \(33\nmid d_3\),
leaving only \(-3,6,-15\). Both alternatives
are excluded, proving the lemma.
\end{proof}

Now in \(B\) the comparison of the derivative products
at \(0\) and \(27\) in \cite[Lemma 6.1]{U} gives \(3\nmid d_*\).
Thus \cite[Proposition 4.2]{U} gives the varying lift also
in this case. In both groups the derivative at the star
therefore yields
\[
              \prod_{i\in I_3}|Z_i|=3^9 .
\]
The five nonunit constant coordinates are distinct
signed powers of three below \(27\) in absolute value,
so both signs occur. Apply \cite[Proposition 8.2]{U} with
\(b=5\). All its moment and product conditions were
verified above, and the two signs are on opposite sides
of the varying scalar. We obtain the Steinberg lift
and hence tensor recognition also for \(q=3\).
\section{One orbit over the field of two elements}\label{R3:sec:two}

It remains to treat \(G=C_3(2)=B_3(2)\).
Here the positive cycle is the group of order seven
of field multipliers and contragredients on a pair
of dual three-spaces. The same centralizer argument
as above gives a cyclic Sylow subgroup \(P\) of order
seven, self-centralizing on nonidentity elements,
with normalizer action of order six. All six such
elements are now conjugate. Put
\[
             d_3=|G|/7=2^9\cdot3^4\cdot5,
             \qquad D=63,\qquad X=X_u
\]
for the single transvection letter.

We spell out the one-column argument since no varying
row is specified by the local theory. By
\cite[Theorem 3.1 and Proposition 4.1]{U}, and the
cyclic assertion there, the column \(V\) has degree
zero, squared norm seven, unit coefficient one and no
other canonical row. Write \(c_i=V(i)\), \(W_i=c_i d_i\)
on the support. Then
\[
       W_i\equiv c_i^2\bmod7,\qquad
                 z_i=\lambda_i(X)/7\in\ZZ .
\]
The second claim uses that a transvection is an
involution, together with the congruence at every
row, since every row is constant. There is no
nonempty proper zero subsum by the norm and congruence.
Also \(z_0=9\) and
\[
                       -6\le z_i<9\qquad(i\ne0).
\]
For the lower bound take the seven transvections
from a totally isotropic three-space. They commute
and have product one, since the sum of their rank-one
differences from the identity is zero (each square
coordinate occurs four times and each pair twice).
On a common eigenline at most six act negatively.
Thus in every ordinary representation the normalized trace
of a transvection is at least \(-5/7\), since the seven
elements are conjugate. We will use this bound also in higher
ranks over \(\FF_2\), where the same three-space is available.
The strict upper bound follows by simplicity of the group
and canonical separation.

For \(j\ge0\) we have
\[
        \sum_i W_i z_i^j=N_j d_3,\qquad
               N_j\in\ZZ,\quad 0\le N_j d_3\le7\cdot9^j .
\]
Divisibility uses \cite[Proposition 4.1]{U} and coprimality.
The spectrum of \(V\) consists of zero and seven,
by the proof of \cite[Proposition 4.3]{U} for the single
column. Indeed the spectral part uses only the signed
array and the cyclic centralizer theorem. At a nontrivial
local twist the sole orbit sum is \(-1\), and at trivial
twist only the one nonidentity generator block can
contribute, with the same value \(6-(-1)\)
\Aref{Proposition 13.1}. Symmetry of the modular
matrix gives the two bounds.

In particular \(N_j=0\) through degree four, and
\(0\le N_5<2\). Vandermonde requires at least six
distinct positions, so the norm forces seven signs.
Modulo seven we thus have seven unweighted nodes.
Their first four power sums vanish. Newton's identities
give their monic polynomial over \(\FF_7\) in the form
\(T^7+a_2T^2+a_1T+a_0\). If \(a_2\ne0\), each root
satisfies \(a_2T^2+(a_1+1)T+a_0=0\), so at most
two different residues occur. The first power sum
then forces just one, since two distinct residues
with positive multiplicities adding to seven cannot
have sum zero with those multiplicities. In particular
the fifth power sum vanishes, which gives \(5a_2=0\),
a contradiction. Thus the fifth power sum vanishes
in any case, forcing \(N_5=0\).

Now the seven coordinates are distinct as integers and
\[
          W_i\prod_{j\ne i}(z_i-z_j)=N_6 d_3 ,
                \qquad N_6>0.
\]
They are also distinct modulo seven. Otherwise the
polynomial \(T^7+a_1T+a_0\) would have a repeated
root and hence all roots equal, impossible for seven
distinct integers in \([-6,9]\). Thus their polynomial
reduces to \(T^7-T\). The derivative at nine gives
\(N_6\equiv1\bmod7\), since \(d_3\equiv-1\bmod7\).

The compression identity in \cite[Theorem 5.1]{U} applies
also here. In its proof there is only one nontrivial
orbit and no complementary factor. If \(t\) generates
\(P\), the canonical test vector is \(7e_{X_t}\).
Its inverse modular transform is the column plus
the differences of the canonical and charged positions
there, by the signed array. All those additional positions
have eigenvalue zero on \(X\), since their ordinary
images are induced from \(P\). Thus
\[
              7\sum_i z_i=49[XX_t:X_t]\ge0 .
\]
No comparison between distinct charges is needed.
The sum of the six positive gaps \(g_i=9-z_i\)
is at most \(63\). The arithmetic-geometric mean gives
\[
        N_6\le(63/6)^6/d_3<8,\qquad N_6=1 .
\]

For completeness the gap product now determines
the coordinates directly. The gaps lie in \([1,15]\),
one in each nonzero residue modulo seven, with product
\(2^9\cdot3^4\cdot5\). In residues \(1,2,3,4,5,6\)
the largest possible two-parts have exponents
\(3,1,1,2,2,1\), respectively. These sum to ten.
Dropping just one power of two therefore forces
\(8,4,12\) in residues \(1,4,5\), since any change
there costs at least two powers. Residue six forces
\(6\) since \(13\) cannot divide the product. The
factor five now requires \(10\) in residue three,
so residue two gives \(9\). The coordinates are
\[
                       9,\ 5,\ 3,\ 1,\ 0,\ -1,\ -3 .
\]
At coordinate zero the derivative product in absolute
value is \(9\cdot5\cdot3\cdot1\cdot1\cdot3=405\).
Hence the simple at that position has degree
\(d_3/405=512\), a prime power. This proves recognition
by \cite[Proposition 1.1]{U} and completes the proof
of \cref{R3:goal}.
\clearpage
\part{A positive cycle over the field of two elements}
\section{The positive cycle}
\begin{theorem}\label{Pos:goal}
Let \(n\ge5\) be an odd prime, \(G=B_n(2)=C_n(2)\).
If \(\mathcal C\) is a complex fusion category and
\(K_0(\mathcal C)\simeq R(G)\) as based rings, then
\(\mathcal C\simeq_\otimes\Rep_{\CC}G\).
\end{theorem}

Set
\[
\begin{gathered} r=2n,\quad A=2^n,\quad T=\FF_A^\times,\quad R=A-1,\\
  Q=2^{n^2},\quad d=|G|/R=A^r L,\quad
  L=(1+A^{-1})\prod_{j=1}^{n-1}(1-4^{-j}).\end{gathered}
\]
In particular \(L>2/3\) by summing the geometric series.
Realize \(G\) on \(\FF_A\oplus\FF_A\) with alternating form
\[
  ((x,y),(u,v))=\Tr_{\FF_A/\FF_2}(xv+yu),
\]
and \(T\) by the multiplications \((x,y)\mapsto(zx,z^{-1}y)\).

\begin{lemma}\label{Pos:lem:torus}
Every prime \(\ell\mid R\) has \(\ord_\ell(2)=n\)
and \(\ell\equiv1\bmod r\). The \(\ell\)-part of \(T\)
is Sylow in \(G\). Every nonidentity element of \(T\)
has centralizer \(T\), and \(N_G(T)/T=\Gamma\) acts by
the \(r\) distinct powers \(\pm 2^j\), \(0\le j<n\).
One has \(d\equiv r\bmod R\).
Some prime \(\nu\mid R\) has
\[
                 k_\nu=(R_\nu-1)/r\ge3,\qquad
                 R_\nu=(R)_\nu.
\]
\end{lemma}
\begin{proof}
By primality of \(n\) the order is \(n\) at each prime.
Apply \cref{Cycles:lem:torus} with \(\eta=1,\ h=n\), so
\(P=T\). For the last assertion consider the factorization of \(R\).
If \(R\) is a prime power, \(A-2\ge 3r\) suffices.
Otherwise at least two distinct primes divide \(R\),
and the two possible primes \(r+1,2r+1\) cannot both
be prime since one is divisible by three and exceeds three.
\end{proof}

For each \(\ell\mid R\) take a linear character of \(T\)
faithful on its Sylow \(\ell\)-subgroup and trivial on the
complement. Use as indices \(\alpha\) the nontrivial powers
of these characters, up to \(\Gamma\). Denote the corresponding
characters by \(\xi_\alpha\), and write
\[
 D_\alpha=\Ind_T^G(1-\xi_\alpha),\qquad
 \rho_\alpha(t)=\sum_{\gamma\in\Gamma}\xi_\alpha(t^\gamma).
\]
The difference is supported on nonidentity torus classes,
with value \(r-\rho_\alpha(t)\). Let \(\mathcal T\) be
the set of those classes, identified with representatives
in \(T\).

\begin{lemma}\label{Pos:lem:ordinary}
One has \(D_\alpha=R^0-\varrho_\alpha\), with \(R^0\)
a virtual character containing the Steinberg character
with coefficient a sign, and \(\varrho_\alpha\) mutually
distinct irreducibles of degree \(d/Q\) orthogonal to
\(R^0\). On \(\varrho_\alpha\), the scalar of the sum \(K\)
of all transvections is \(R\). No product of fewer than
\(r\) transvections meets \(\mathcal T\).
\end{lemma}
\begin{proof}
This is \cref{Cycles:lem:ordinary} and the product argument
in \cref{Cycles:sec:ordinary} for \(\eta=1,\ h=n\).
Here \(\delta_h=1\), \(\beta=R\), and we have at least
three charge orbits. In this case \cref{Pow:lem:poly} gives
one further fact needed below. For each \(t\in\mathcal T\)
all \(A\) monic reciprocal polynomials of degree \(2n\)
with constant term one occur in the product of \(t\) with
a transvection, each \(R\) times except the polynomial of
\(t\), which occurs \(2R\) times.
\end{proof}

\section{One extra multiplicity}

Suppose \(\mathcal C\) is as in \cref{Pos:goal}. By
\cref{BC:lem:table} and \cite[Proposition 1.1]{U} we may
assume its center is simple. Use the notation of the introduction.
Let \(X=X_{u_w}\), \(D=d_X=R(A+1)\). Every \(\lambda_i(X)\)
is an integer since a transvection is an involution.

We recall the conclusions of \cite[\S4]{U} for the primes
of \(R\). They apply by \cref{Pos:lem:torus}. There are signed
integral columns \(V_\alpha\) of degree zero with unit
coefficient one, no other canonical position and image
\(D_\alpha\) after forgetting. With \(N=\sum_\ell k_\ell\),
they have the form
\begin{equation}\label{Pos:eq:col}
 V_\alpha=\sum_{i\in I}c_i e_i+
    \sigma\left(e_{j_\alpha}+b\sum_\delta e_{j_\delta}\right),
 \qquad \sum_{i\in I}c_i^2=r-Nb^2-2b\le r.
\end{equation}
The nonzero constant rows are \(I\), with \(c_0=1\)
and \(d_i\equiv c_i\bmod R\). The \(j_\alpha\) are
distinct varying rows of one degree \(d_*\) prime to
\(R\), \(b\in\ZZ\), \(\sigma=\pm1\).
The scalar \(\lambda_i(X)\) is common there, denoted
\(\lambda_*(X)\). The coordinates and weights
\[
 z_i=\lambda_i(X)/R,\quad W_i=c_i d_i\ (i\in I),\qquad
 z_*=\lambda_*(X)/R,\quad W_*=\sigma(1+Nb)d_*
\]
are integers, by the local congruences. The weights
sum to zero and no proper nonempty subsum vanishes.
Only \(z_0=A+1\) attains the upper bound \(D/R\),
by canonical separation and simplicity of \(G\).

\begin{lemma}\label{Pos:lem:deriv}
For some positive integer \(N_0\) one has
\begin{equation}\label{Pos:eq:deriv}
      W_i\prod_{j\ne i}(z_i-z_j)=N_0d\qquad(i\in I\cup\{*\}).
\end{equation}
The coordinates are distinct, \(|I|=r\), all \(c_i\)
are signs and \(b=0\). Every constituent of \(X^j\)
for \(j<r\) has zero eigenvalue on a column \(V_\alpha\)
with \(\xi_\alpha\) of order \(\nu\).
\end{lemma}
\begin{proof}
Use \cite[Proposition 4.3 and Remark 4.4]{U} with that column,
bounding the Galois mean by \(r\nu/(\nu-1)\le r+1\).
The normalized moments \(\sum W_i z_i^j\) are divisible
by \(d\) for every \(j\). They vanish with the stated
constituent exclusion for \(0\le j<r\), since
\[
 \frac{(r+1)(A+1)^{r-1}}{A^r}
 \le \frac{2n+1}{2^n}\exp((2n-1)/2^n)<2/3<L.
\]
Both factors decrease from \(n=5\).
Apply \cite[Lemma 6.1]{U}, with the sign of \(N_0\)
given by the unit equation. Then \(Nb^2+2b=0\)
implies \(b=0\) since \(N\ge3\).
\end{proof}

\begin{lemma}\label{Pos:lem:permutation}
One has \(z_*\in\{0,1\}\), and
\(\sum_{i\in I} z_i\ge R\).
\end{lemma}
\begin{proof}
By \cite[Theorem 5.1]{U}, \(\chi_X(t)=0\) on \(\mathcal T\).
Conversely \(\chi_{X_t}\) vanishes off \(1,\mathcal T\)
for each \(t\in\mathcal T\), including those of mixed
order. Indeed, for \(g\) outside these classes, the order
of \(C_G(g)\) is prime to \(R\). Otherwise a nonidentity
primary element of \(T\) would commute with a conjugate of
\(g\). Choose any prime \(\ell\) of the order of \(t\).
The vector \(e_{X_g}\) is fixed by the local modular group
at \(\ell\) by \Aref{Lemma 3.1(2)}. Hence
\(S e_{X_g}=S_{\ell'}e_{X_g}\). The complementary block of
the canonical position at the \(\ell\)-part of \(t\)
contains \(X_t\) and has all its canonical entries on
\(\mathcal T\), by \cite[\S5]{U} and \Aref{Theorem 9.1}.
It misses \(X_g\), so \(S_{X_t,X_g}=0\), as claimed.
Thus the total multiplicity of canonical labels in
\(XX_t\) is
\[
            \langle\chi_X\chi_{X_t},1\rangle_G=D/R=A+1 .
\]
Each of the \(A\) polynomials in \cref{Pos:lem:ordinary} supplies
at least one canonical summand, by \Aref{Proposition 22.1}.
Consequently the multiplicity matrix on \(\mathcal T\)
is \(J+M\), where \(J\) is the matrix of ones and
\(M\) a partial permutation matrix. Indeed the entries
are at least one there and the excess in any row is at
most one. The matrix is symmetric by self-duality of \(X\).

For a \(\nu\)-index \(\alpha\) write \(x_\alpha\)
for the vector of values of \(D_\alpha\) on \(\mathcal T\).
It is nonnegative, with coordinate sum \(R\).
By \cite[Theorem 5.1]{U}, for \(\nu\)-indices \(\alpha,\delta\),
\[
 \langle (J+M)x_\alpha,x_\delta\rangle
     =\sum_i V_\alpha(i)V_\delta(i)\lambda_i(X).
\]
With distinct indices the right side is \(R\sum_{i\in I}z_i\),
and the left side is at least \(R^2\).
For \(x=x_\alpha-x_\delta\) one has
\(\|x\|^2=2R\) by ordinary Fourier orthogonality,
and \(\langle Mx,x\rangle=2R z_*\). Thus \(|z_*|\le1\).

If \(z_*=-1\), equality forces \(Mx=-x\) for every such
difference. Fix \(t\) generating the \(\nu\)-part \(P\).
The row at \(t\) either contains a one in column \(s\)
or is zero. In the first case
\(\rho_\alpha(t)+\rho_\alpha(s)\) is independent of
\(\alpha\) at \(\nu\), and in the second case
\(\rho_\alpha(t)\) is. These are the nontrivial Fourier
coefficients on \(P\) of the sum of one or two orbit
measures, obtained from \(t\) and the projection of \(s\)
when present, each counted over \(\Gamma\).
Fourier inversion makes this measure constant on
\(P\setminus\{1\}\). It is positive at \(t\) and misses
at least one orbit since \(k_\nu\ge3\). This contradiction
proves the lemma.
\end{proof}

\begin{lemma}\label{Pos:lem:N}
One has \(N_0=1\).
\end{lemma}
\begin{proof}
Put \(y_i=z_i-z_*\). The vanishing moments of orders
\(1,\ldots,r-1\) give zero power sums modulo \(R\)
on \(I\) since all \(W_i\) there are one modulo \(R\).
Newton's identities apply since all primes of \(R\) exceed
\(r\). The known root \(y_0\) gives
\[
       \prod_{i\in I}(T-y_i)\equiv T^r-y_0^r\pmod R .
\]
Here \(y_0^r\equiv1\), since \(y_0\equiv1\) or \(2\bmod R\).
Differentiating at \(y_0\), then multiplying by \(y_0\),
gives \(N_0d\equiv r\bmod R\). Hence \(N_0\equiv1\bmod R\).
By \cref{Pos:lem:permutation}, the sum of the \(z_i\) off
the unit, including the star, is at least \(-2\).
The unit product therefore gives
\[
       0<N_0\le L^{-1}(1+A^{-1})^r
                    \exp(2/(A+1))<3 ,
\]
using \((r+2)/A\le12/32\). This proves the claim.
\end{proof}
\section{Comparison with the negative cycle}

Write
\[
  T_-=\ker(\FF_{A^2}^{\times}\longrightarrow\FF_A^\times),
  \qquad R_-=(A+1)/3,\qquad d_-=|G|/(A+1),
\]
where the arrow is the norm. The norm-one group acts
on \(\FF_{A^2}\) with alternating form
\(\Tr_{\FF_{A^2}/\FF_2}(x y^A)\). The integer \(R_-\)
is prime to three by \(v_3(2^n+1)=1\). Every prime
of \(R_-\) has order of \(2\) equal to \(2n\), since
the only other possibility is two. Each such primary
subgroup is Sylow and each of its nonidentity elements
has centralizer \(T_-\), with normalizer quotient of
order \(r\). This follows by the irreducible multiplier
argument of \cref{Cycles:lem:torus}. The field powers
realize the normalizer.

Use all primes dividing \(R_-\) in \cite[Proposition 4.1]{U}.
Take a column \(V^-\)
at a prime \(\mu\mid R_-\), with character of order
\(\mu\). It has degree zero, squared norm \(r+1\),
unit coefficient one and no other canonical entry.
All its nonzero rows have degree prime to \(\mu\).
Also \(\lambda_i(X)\equiv D\bmod\mu\) at every such
position. For multiple columns this follows by
\cite[Proposition 4.3]{U}, including for the varying
positions. For one column it follows directly from the
constant-row assertion. The image of \(V^-\) under
\(S\) is supported on labels of degree divisible by
\(d_-\) by the spectral assertion of
\cite[Proposition 4.3]{U}. In the single-column case the
same spectral assertion follows directly from
\Aref{Proposition 13.1} as extended by
\cite[Theorem 3.1]{U}. The proof only uses the local
array and cyclic torus theorem. In this case \(R_-=\mu=r+1\)
and the eigenvalues are \(0,\mu\), since there is just
one nontrivial orbit sum.

\begin{lemma}\label{Pos:lem:perp}
One has \(\langle V^-,V_\alpha\rangle=0\) for all \(\alpha\).
If \(z_*=0\), then
\[
       V^-(i)=0\quad(i\in I\setminus\{0\}),\qquad
                  V^-(j_\alpha)=-\sigma\quad(\text{all }\alpha).
\]
\end{lemma}
\begin{proof}
For a positive-cycle prime \(\ell\), the canonical labels
at its nonidentity primary elements are fixed by the local
group at \(\mu\), as their centralizers have order prime
to \(\mu\). They are disjoint from \(V^-\) since their
degrees are divisible by \(\mu\). The same fixed-point
assertion in the other direction extends to \(V^-\) by
commutation and its construction from canonical labels
by the local group at \(\mu\) \Aref{\S8}. Hence \(V^-\)
is perpendicular to the span of all the translates at
\(\ell\) of the indicated positive-cycle labels. This
contains \(V_\alpha\) for every index at \(\ell\).

In \eqref{Pos:eq:deriv} at the unit the product equals \(d\)
by \cref{Pos:lem:N}. The \(\mu\)-part of \(d\) equals that
of \(A+1\). If \(z_*=0\), the factor \(z_0-z_*\)
uses this entire part. Every other gap is prime to
\(\mu\), which excludes the other constant rows
from \(V^-\) by the congruence above. Perpendicularity
and \eqref{Pos:eq:col} now give the second assertion.
\end{proof}

\begin{lemma}\label{Pos:lem:many}
If \(R\) has two or more prime divisors, then \(z_*\ne0\).
\end{lemma}
\begin{proof}
Suppose \(z_*=0\). If any \(R_\ell\ge\ell^2\), then
\(k_\ell\ge((r+1)^2-1)/r=r+2\), already impossible
by \cref{Pos:lem:perp} and the norm of \(V^-\).
Thus \(R\) is squarefree. Fix \(\ell=\nu\) as in
\cref{Pos:lem:torus}, and take an index \(\delta\) at a
different prime of \(R\). We show that \(j_\delta\)
in \(V^-\) entails at least \(\ell\) nonzero entries.

Here are the precise facts from \cite[\S\S12--15]{U}
we use. Write \(T=P_\ell\times L'\), and use the
auxiliary abelian group \(\mathcal A\) of order
\(|L'|^2\) there. It contains \(L'\) with quotient
its dual, equivariantly for \(\Gamma\). For \(x\in
\mathcal A\) there are columns \(C_{a,x}\), indexed
by nonzero residues modulo \(\ell\) up to the
stabilizer of \(x\). At \(x=0\) these are the
\(V_\alpha\) at \(\ell\). For each \(x\), all the
columns have degree zero, with Gram matrix \(I+h_x J\),
where \(h_x=|\Gamma_x|\). Their transforms by \(S\)
are supported on a set \(E\) of labels of degree \(d\).
For \(Y\notin E\), if all the columns at all \(x\)
miss \(Y\), then \(\chi_Y(t)=0\) for \(1\ne t\in P_\ell\),
by \cite[(15.5)]{U} at the canonical position \(X_t\).

The label \(Y=j_\delta\) is outside \(E\), since it is
in \(V^-\) and \(\mu\mid d\). Its degree \(d_*\) is prime
to \(\ell\), so \(\chi_Y(t)\ne0\) by reduction at \(\ell\).
Thus \(Y\) occurs in a column. This column is at \(x\ne0\)
by \eqref{Pos:eq:col} with \(b=0\). Every nonidentity
\(\gamma\in\Gamma\) acts without nontrivial fixed points
on \(L'\), hence on its dual and on \(\mathcal A\).
Thus \(h_x=1\). The \(\ell-1\) columns at \(x\) are
signed differences, each between a common label and
one of \(\ell-1\) distinct further labels. Indeed
they are integral, have squared norm two and degree
zero, and their pairwise inner products are one.
See also the column description in \cite[\S15.1]{U}
with \(h_x=1\).

Finally \(V^-\) is perpendicular to every \(C_{a,x}\)
since their \(S\)-images have disjoint supports, the
degrees \(d\) being prime to \(\ell\) whereas
\(\ell\mid d_-\). Its entries must therefore agree on
all \(\ell\) of these labels. One is nonzero, contrary
to \(\|V^-\|^2=r+1<\ell\).
\end{proof}

\begin{lemma}\label{Pos:lem:single}
If \(R\) is a prime power, then \(z_*\ne0\).
\end{lemma}
\begin{proof}
If \(z_*=0\), the norm bound in \cref{Pos:lem:perp} gives
\(N=(A-2)/r\le r\). This already fails for \(n\ge11\)
since \(2^n-2>4n^2\) there. It remains to handle
\(n=5,7\).

For either rank put \(w_i=\lambda_i(X)/R_-\) on the
nonzero positions of \(V^-\). These are integers and
the maximum \(D/R_-\) is attained only at the unit.
With weights \(V^-(i)d_i\) there is no proper nonempty
zero subsum if \(V^-\) is a single column. Indeed every
weight reduces modulo \(\mu=r+1\) to the positive
square \(V^-(i)^2\), and the squares sum to \(\mu\).
In the multiple-column case use the constant and merged
varying rows of \cite[\S4]{U}. Their weights have no proper
zero subsum. It suffices in either case that the total
weight at the unit is one.

For \(n=7\), \(R_-=43\), \(D/R_-=381\),
\(r=14\) and \(N=9\). The moments of orders zero
through seven vanish by \cite[Proposition 4.3]{U}, since
\[
       28\cdot381^7<\tfrac12\,128^{14}<d_- .
\]
Hence there must be at least nine distinct coordinates,
by Vandermonde inversion and the unit weight. But nine
rows of \(V^-\) have the same value zero by \cref{Pos:lem:perp},
so there are at most \(15-8=7\) values.

For \(n=5\), \(R_-=11\), \(D/R_-=93\), \(r=10\)
and \(N=3\). The moments through order seven again
vanish. In fact the two eigenvalues on \(V^-\) give
the estimate
\[
  11\cdot93^7<\tfrac{31}{48}\,32^{10}<d_- .
\]
To see the divisibility, the unscaled moment is divisible
by \(d_-\) by \cite[Proposition 4.1]{U}, and by \(11^j\)
since all \(\lambda_i(X)\) in it are multiples of eleven.
These factors are coprime. Thus the bound forces zero.
Here we need nine distinct values with three rows at zero,
and the squared norm is eleven. Equality follows everywhere,
so all entries on the support are signs. Reducing the
moments modulo eleven, the eight nonzero coordinates
have zero power sums for orders one through seven,
because every signed degree is one modulo eleven.
Their monic polynomial modulo eleven is \(T^8+c\)
by Newton's identities. The root \(93\) is nonzero
modulo eleven, hence \(c\ne0\). The polynomial is
separable and split, impossible since an eighth-power
equation in \(\FF_{11}^\times\) has at most two
solutions. This proves the lemma.
\end{proof}
\section{The two valuations and completion}

By \cref{Pos:lem:permutation,Pos:lem:many,Pos:lem:single} we have
\(z_*=1\). We verify the strict bound on both sides
needed to compare valuations. By the argument with seven
transvections in \cref{R3:sec:two}, their normalized trace
is at least \(-5/7\). It follows that
\[
          y_i=z_i-1,\qquad y_0=A,\quad y_*=0,\quad
                        |y_i|<A\quad(i\ne0).
\]
Indeed \(5(A+1)/7+1<A\), and the upper bound is strict
by the unique maximum. By \cite[Lemma 6.1]{U} the degree
\(d_*\) is odd. Explicitly, for \(i\ne0,*\),
\(v_2(A-y_i)=v_2(y_i)\), so the products at the unit
and the star in \eqref{Pos:eq:deriv} have equal 2-parts.

Now \cite[Corollary 4.5]{U} with \cref{Pos:lem:ordinary}
identifies the individual varying rows with the
\(\varrho_\alpha\) after forgetting, gives \(d_*=d/Q\),
and identifies the image of the constant part with \(R^0\).
The star product in \eqref{Pos:eq:deriv} therefore yields
\[
                       \prod_{i\in I}|y_i|=Q .
\]
Every absolute value is a power of two. Off the unit in
\(I\) there are \(2n-1\) distinct signed values and only
\(n\) possible absolute values. Both signs must occur.

We conclude with \cite[Proposition 8.2]{U}. It states that
for the cyclic-torus columns with the above individual
varying lifts, the constant rows lift the ordinary terms
of \(R^0\) individually if the following hold. The class
is inverse-closed, no product of length less than \(r\)
meets the support of the ordinary difference, constituents
through a length \(b'\) with \(2b'-\lceil b'/2\rceil\ge r\)
have zero eigenvalue on the column, and the scalars on
nonunit constant rows lie on both sides of the ordinary
varying scalar. The mechanism is the vanishing of the
variance of the ordinary class scalar in each forgotten
character. Here use \cref{Pos:lem:ordinary,Pos:lem:deriv} with
\(b'=r-1\) and the signs just proved, since the varying
scalar is \(R\). The Steinberg term gives a nonunit
simple of prime-power degree in the center. This
contradicts simplicity by \Aref{Lemma 2.1} and proves
\cref{Pos:goal}.
\clearpage
\part{A shorter negative cycle over the field of two elements}
\section{An obstruction in characteristic two}
We now work with \(G=\Sp_{2n}(2)\).
Our test will be \(X=X_u\) for a transvection
\(u\). It has degree \(D=2^{2n}-1\). The numbers
\(x_i=\lambda_i(X)\) are integers since \(u\) is an
involution and fusion eigenvalues are algebraic integers.

Over larger fields the argument in Part II starts
by excluding a nonunit degree prime to the field
characteristic on certain constant positions. This step
is a genuine issue here. For example the ordinary
permutation character on nonzero vectors has two nontrivial
constituents of odd degrees
\((2^n-1)(2^n+2)/2\) and \((2^n+1)(2^n-2)/2\).
These follow from the rank-three action, or by separating
the two eigenspaces of the symplectic Fourier matrix.

We study a negative cycle on a proper subspace. The
conclusions below about the signed column and its
moments need no hypothesis at two.

\subsection{Notation for the cycle}
Suppose \(s\ge4\) is a power of two, \(s<n<2s\),
\(n\ge6\). Put
\[
\begin{gathered}
 l=n-s,\quad M=2^s,\quad U=2^l,\quad A=2^n,\quad
         a=MU^2,\quad r=2s,\quad R=M+1,\\
 \beta=D-Ra=-a-1,\quad Q_0=a^s,\quad d=a^rL,\quad B=d/Q_0,\\
 L=(1-1/M)\prod_{\substack{l<j\le n\\ j\ne s}}(1-4^{-j}).
\end{gathered}
\]
Thus \(9/10<L<1\) by geometric summation, since
\(l\ge2\) if \(s=4\), and \(a\ge2^{s+2}\), with
\(a\ge256\) if \(s=4\). On a nondegenerate space of
dimension \(2s\) take the group of norm-one multipliers
of \(\FF_{M^2}\) over \(\FF_M\). Together with the
symplectic group on the orthogonal complement it gives
\[
        T=C_R\times\Sp_{2l}(2),\qquad [G:T]=d,\qquad d_2=Q_0.
\]
Write \(\pi\) for the primes of \(R\). As in
\cref{Cycles:sec:ordinary}, each primary subgroup \(P_\nu\)
of \(C_R\) is Sylow in \(G\), with centralizer \(T\)
for each nonidentity element and normalizer action
of order \(r\). Indeed the order of two modulo each
prime here is \(r\). Every \(\nu\in\pi\) satisfies
\(\nu\ge2r+1\), since at the prime \(r+1\) the integer
two would be a square by the supplementary law of
quadratic reciprocity. In fact \((\nu-1)/r\) is even
for every such \(\nu\) by the same argument. Also
\[
                d\equiv r\bmod R,\qquad (d,R)=1 .
\]
For a prime \(\nu\) write \(R_\nu=(R)_\nu\) and
\(k_\nu=(R_\nu-1)/r\). Take nontrivial linear characters
of \(P_\nu\), extended trivially on its complement in
\(T\), modulo the \(r\) field powers, at all primes in
\(\pi\). Index them by \(\alpha=(\nu,b)\), and denote
them by \(\xi_\alpha\), with \(N=\sum_\nu k_\nu\).

\begin{theorem}\label{Bin:goal}
The columns \(V_\alpha\) of \cite[Proposition 4.1]{U}
all have degree zero and take the form
\[
 V_\alpha=\sum_{i\in I}c_i e_i+\sigma e_{j_\alpha},
   \qquad |I|=r,\quad 0\in I,\quad c_0=1,\quad c_i,\sigma\in\{1,-1\}.
\]
The \(j_\alpha\) are distinct, outside \(I\), with one
degree \(d_*\) dividing \(d\). Choose \(\alpha\) of
prime order and write \(*=j_\alpha\). On \(I\cup\{*\}\)
use \(W_i=c_i d_i\) for \(i\in I\) and \(W_*=\sigma d_*\).
Then the coordinates
\[
           y_i=(x_i-\beta)/R,\qquad y_0=a ,
\]
are distinct integers, and
\[
 \sum_i W_i y_i^k=0\quad(0\le k<r),\qquad
 W_i\prod_{j\ne i}(y_i-y_j)=N_0 d\quad(i\in I\cup\{*\})
\]
for a positive integer \(N_0\). Both \(y_*\) and \(N_0\)
are independent of the prime-order character. For each
\(i\), take the variance of the ordinary transvection
class scalar on \(\chi_i\) with probabilities proportional
to constituent dimensions, counted with multiplicity.
These variances agree with a polynomial of degree at most
two in \(y_i\).
\end{theorem}

We also show that \(y_*=0\) is equivalent to oddness of
\(d_*\), and implies individual lifts of all the ordinary
terms in \(\Ind_T^G(1-\xi_\alpha)\). Thus the issue about
parity can be expressed by a single integer eigenvalue.

\section{The common part of the columns}

For an arbitrary integral test \(H\) in the fusion ring
of \(\mathcal Z\), write
\[
       \mathfrak m_Z(H)=\sum_i Z(i)d_i\lambda_i(H)
                  =\sum_j H(j)d_j\lambda_j(Z).
\]
The second expression follows by symmetry of the modular
matrix. By \cite[Proposition 4.1]{U},
\[
 \langle V_\alpha,V_{\alpha'}\rangle=r+1_{\alpha=\alpha'},
       \qquad d\mid\mathfrak m_{V_\alpha}(H).
\]
The unit occurs once in each column and no other canonical
label occurs. For any constant row \(i\), that is, a
position with common nonzero coefficient \(c_i\), one has
\[
          d_i\equiv c_i\bmod R,\qquad
            \lambda_i(H)\equiv \deg H\bmod R\mathcal O
\]
in the algebraic integers \(\mathcal O\). The corresponding
congruences at one prime use just its own columns with
\(R_\nu\) in place of \(R\). Every nonzero position of a
column pairs, after forgetting, with
\(D'_\alpha=\Ind_T^G(1-\xi_\alpha)\) to the indicated
coefficient.

\begin{lemma}\label{Bin:lem:normal}
We have
\[
   V_\alpha=C+\sigma_\alpha e_{j_\alpha},\qquad
   C=\sum_{i\in I} c_i e_i,\qquad
   \sigma_\alpha\in\{1,-1\},\quad \sum_{i\in I}c_i^2=r ,
\]
with distinct \(j_\alpha\) outside \(I\). All \(c_i\)
are signs. There are at least \(r-2\) distinct nonzero
gaps \((D-x_i)/R\) on each column. If \(s=4\), all \(r\)
of its nonunit gaps are distinct.
\end{lemma}
\begin{proof}
Differences of two columns have exactly two signed
entries. As in \Aref{Lemma 8.1}, this gives initially
\begin{equation}\label{Bin:eq:shape}
 V_\alpha=C+\sum_\delta\sigma_\delta
                (b_0+1_{\alpha=\delta})e_{j_\delta},
 \qquad \|C\|^2=r-Nb_0^2-2b_0
\end{equation}
for an integer \(b_0\), where \(C\) is supported on
the constant set. Indeed for at least five columns
the supports of the differences from one column
intersect pairwise in a single common point with matching
sign. For a single prime we have the local shape directly
by \cite[Theorem 2.1]{U}. For several primes, the even
integers \(k_\nu\) are distinct and sum to at least six.
The local diagonals permute the varying positions as they
permute the columns. Indeed they fix the columns at other
primes by commutation and the power action on the canonical
classes of prime-power order there. For at least five columns
the varying position attached to an index is the common
position of its differences with all other indices. For just
two columns the two varying rows are exchanged.
In particular, on a single prime of exponent one the
corresponding varying positions have a common \(x_i\)
since these values are rational and the local diagonals
act by Galois permutations.

All nonunit gaps are strictly positive by simplicity and
canonical separation, and are at most \(2a\) since
\(D/R<a\). If \(b_0\ne0\) then \(N\le r+1\), so
\(R\) is squarefree. Indeed a prime square would supply
at least \(((2r+1)^2-1)/r\) columns. For every prime
except its own, a varying row is constant or absent on
the corresponding local list. In the absent case here
the coefficient would be \(b_0=0\). Thus for \(b_0\ne0\)
the gap at \(j_\delta\) has denominator dividing its
own primary order, and there is at most one value per
prime. If \(b_0=0\) just one varying position occurs
on a given column, with denominator dividing \(R\).
In both cases the product of the distinct nonunit gaps
has denominator dividing \(R\). Its numerator is
divisible by \(d\), by isolating the unit with the
polynomial having those nonunit \(y_i\) as roots and
using \((d,R)=1\) in the moment divisibility.
Since \(R(2a)^{r-3}<d\), there are at least \(r-2\)
distinct nonunit gaps. This excludes \(b_0\ne0\) when
there are several primes, since then
\[
   |I|-1+|\pi|\le r+1-N+|\pi|\le r-3.
\]
For one prime and \(s\ge8\) we have \(N=2^s/(2s)\)
and the same exclusion follows from this bound on
the number of gaps.

If \(s=4\) there are two columns at \(17\). Every
position has integral gap by the principal block
congruence at this prime, using \Aref{Lemma 3.2} and
rationality. Now \((2a)^7<d\), so there are eight
distinct gaps. This forces \(|I|=r\), since the two
varying rows have equal gaps. Here \(b_0=0\) or \(-1\),
and in the latter case exchange the two varying indices
and change their signs. Finally in every case
\(|I|\ge r-2\), forcing all coefficients to be signs
by the squared norm.
\end{proof}
\subsection{A possible large degree}

Fix \(\nu\in\pi\), \(\alpha\) of order \(\nu\), and
\(t\in P_\nu\) of order \(\nu\). Write
\(*=j_\alpha,\ \sigma=\sigma_\alpha\) for now. By
\Aref{Proposition 11.3} as extended in
\cite[Proposition 4.2]{U}, there is a signed position
\(f\) with underlying simple \(f_0\), and a nonzero
integer \(b\equiv1\bmod\nu\) such that
\[
      E=V_\alpha+f-e_{X_t},\qquad
      \chi_E=0,\quad \deg f=db,\quad
               \deg V_\alpha=d(1-b).
\]
Moreover \(d_i\mid db\) for \(i\in I\cup\{*\}\) by
the divisibility at the beginning of the same proof.
To be explicit, write \(a'\) for the charge exponent
and \(\beta'=v_\nu(a')\). In the divisibility argument
use an auxiliary element of order \(\nu^{\beta'+1}\).
For the spectral estimate take \(t\) of order \(\nu\).
They give the same signed degree \(db\), since
\Aref{Proposition 11.3} gives \(d-\deg V_\alpha\)
for every auxiliary order from \(\nu\) to \(\nu^{\beta'+1}\).
No parity of the varying degree is needed. The proof uses only that the local varying row
has shift zero, or, for \(R_\nu=\nu\), the common degree
of the varying rows at the prime. When there are several
primes, the other varying rows are absent at this prime
by \cref{Bin:lem:normal}. The spectrum of \(E\) consists of
zero and sums of \(r\) terms
\[
          (\zeta^{h\gamma}-1)(\zeta^{j/\gamma}-1)
\]
as in \cref{Cycles:lem:extra}, for \(\zeta\) a primitive
\(\nu\)-th root and \(h,j,\gamma\) nonzero modulo \(\nu\).
Its nonzero values have strictly positive Galois average,
at most \(b_r=2r\nu/(\nu-1)\le 2r+1\).

\begin{lemma}\label{Bin:lem:b}
Either \(b=1\) and \(d_*\le d/(\nu-1)\), or
\[
               \sigma d_*=-db,\qquad \deg C=d,
                    \qquad |b|\ge\nu-1 .
\]
\end{lemma}
\begin{proof}
For \(i\in I\), \(db/W_i\) is an integer congruent to
\(r\bmod\nu\), so has absolute value at least \(r\).
Also \(\sigma d_*\equiv-r\bmod\nu\) by the degree equation.
Thus \(db/(\sigma d_*)\equiv-1\bmod\nu\).
Unless it is \(-1\), its absolute value is at least
\(\nu-1\). We get
\[
 |1/b-1|\le1/d+(r-1)/r+1/(\nu-1)<1-1/(\nu+1).
\]
Here \(\nu\ge2r+1\) and \(d>2r(r+1)\).
This forces \(b=1\) by its residue. In the exceptional
case \(\deg C=d\) and
\(1/|b|\le 1/d+(r-1)/r<1\), proving the other assertion.
\end{proof}

Write \(w=y_*\), \(z=y_{X_t}\), \(z'=y_{f_0}\), always
using \(y=(x-\beta)/R\). These three numbers and all the
\(y_i\) are in \(R^{-1}\ZZ\cap[-a,a]\). For \(s=4,8\)
they are integers, since \(R=17,257\) respectively is
prime and the labels involved are in its principal block.
For the primality of \(257\), any prime divisor is at
least \(33\) by the order of two. Introduce
\[
  \mathcal M(P)=
   \sum_{i\in I} W_i P(y_i)+\sigma d_* P(w)
                                +d\{bP(z')-P(z)\}.
\]
For every \(j\ge0\) we have
\begin{equation}\label{Bin:eq:bound}
       |\mathcal M(T^j)|\le b_r a^j.
\end{equation}
Use the spectral sum \(\mathfrak m_E\) and average
over Galois, since all the \(x\)-values and the
coefficients of \(((X-\beta\mathbf1)/R)^j\) are rational.
This is a positive combination of simples of total degree
\(a^j\). For \(s=4,8\) we therefore have
\(\mathcal M(T^j)=0\) for \(j<r\). Indeed the original
sum is an integer divisible by \(d\) by coprimality
with \(R\), and the additional part is visibly divisible
by \(d\).

\section{A distance estimate}

For a finite set \(S'\) of \(m\) distinct nonunit constant
coordinates, put
\[
               H(S')=\prod_{y\in S'}(a-y)_2.
\]
Here \((v)_2=2^{v_2(v)}\) for a nonzero rational \(v\).
For a real number \(u\), arrange its distances to the
points in increasing order \(D_1,\ldots,D_m\). Then
\begin{equation}\label{Bin:eq:dist}
       H(S')\le a\,2^{m-1}\prod_{j=2}^m D_j .
\end{equation}
Indeed each \(a-y\) in question is an integer in
\((0,2a)\), with two-part at most \(a\). Of the \(j\)
nearest points, at most one can have two-part exceeding
\(2D_j\), since that would make a nonzero difference
divisible by a larger power of two than its absolute
value. As in \cref{Cycles:lem:distance} this bounds each
of the \(m-1\) smallest two-parts in succession. The same
inequality holds for any set of these integer coordinates
including an integral star with \(0<a-w<2a\).

We give useful uniform bounds for a monic product \(P\)
of at most \(r+1\) factors \(T-v\), with the roots taken
from the coordinates just considered, allowing also
\(w,z,z'\), but not the original unit as a separate factor.
If \(s\ge16\), \eqref{Bin:eq:bound} gives
\begin{equation}\label{Bin:eq:upper}
    \frac{|\mathcal M(P)|+|P(a)|}{d}
        \le \frac{(2r+2)2^{r+1}a}{L}.
\end{equation}
For \(s=4,8\) we have
\begin{equation}\label{Bin:eq:upper2}
    \frac{|\mathcal M(P)|+|P(a)|}{d}
        \le \frac{a}{L}
         \left((r+2)(2r+1)+(12/7)^{r+1}\right).
\end{equation}
Indeed only powers \(r,r+1\) can contribute to
\(\mathcal M\), with coefficient of \(T^r\) at most
\((r+1)a\) in absolute value. The gap from \(a\) at
every point is at most \(12a/7\), by the lower bound
\(-5/7\) on the normalized transvection trace from
\cref{R3:sec:two} and \(D/R<a\).

\begin{lemma}\label{Bin:lem:separate}
Suppose \(u\in\{w,z,z'\}\), and after counting the
original unit separately its combined weight in
\(\mathcal M\) has absolute value at least \(3d/4\).
Let \(P\) be the product of \(T-v\) for the distinct
coordinates \(v\ne u\) of the other terms, omitting
the unit as a separate term, with \(\deg P\le r+1\).
The following are impossible.
\begin{enumerate}
\item The nonunit constants are distinct and the product
of the two-parts of their gaps is at least \(Q_0\).
\item The nonunit original coordinates, counting distinct
values only and including the star, have product of
two-parts of gaps at least \(Q_0\).
\end{enumerate}
\end{lemma}
\begin{proof}
The upper bounds \eqref{Bin:eq:upper} and \eqref{Bin:eq:upper2}
apply to \(3|P(u)|/4\) by evaluation. Here we include
in the polynomial all distinct other points even if
some weights cancel there. For \(s=4,8\), use
\eqref{Bin:eq:dist} on the specified integral points,
at most \(r\) in number. The shortest distance, if
nonzero, is at least one. Each additional nonzero factor
is at least one as well. Thus
\[
         |P(u)|\ge\frac{a^{s-1}}{2^{r-1}}.
\]
But
\[
 \frac{3L a^{s-2}}{4\cdot2^{r-1}}>
        (r+2)(2r+1)+(12/7)^{r+1}.
\]
For \(s=4\) the left side exceeds \(345\), the right
side is less than \(300\), and for \(s=8\) use \(a\ge1024\).

For \(s\ge16\) we use just the distinct nonunit constant
points. Deleting the star costs at most \(2aR\) in the
product of two-parts even when it is not integral.
The shortest nonzero distance is at least \(1/R\),
and there are at most two further roots from the three
additional coordinates. By \eqref{Bin:eq:dist},
\[
          |P(u)|\ge \frac{a^{s-2}}{2^r R^4}.
\]
This contradicts \eqref{Bin:eq:upper}, since
\[
             a^{s-3} > (4r+4)2^{2r+1}R^4 .
\]
Indeed \(a\ge2^{s+2}\), \(R<2^{s+1}\), \(4r+4<2^s\),
and \((s+2)(s-3)>9s+5\) when \(s\ge16\).
\end{proof}

\begin{theorem}\label{Bin:thm:degree}
The exceptional case of \cref{Bin:lem:b} is impossible,
and \(z=z'\).
\end{theorem}
\begin{proof}
Assume the exceptional case first. Then \(d\mid d_*\).
In the moment divisibility for \(V_\alpha\) we may
delete the star, using denominators prime to \(d\).
The product of the distinct nonunit constant gaps is
thus divisible by \(d\), and all these gaps are distinct
because \((2a)^{r-2}<d\). If \(z'\ne w\), the absolute
combined weight at \(z'\), after removing the unit,
is at least \(d((1-1/r)|b|-1)>3d/4\) by the proof
of \cref{Bin:lem:b}. This violates \cref{Bin:lem:separate}(1).
Thus \(z'=w\). Now \(\mathcal M(T)=0\) since \(\chi_E=0\), and this equality
gives \(z\in\ZZ\) by the moment divisibility on \(C\).
For all \(j<r\) the moments \(\mathcal M(T^j)\) are
then divisible by \(d\) and vanish by \eqref{Bin:eq:bound}.
If \(z\) coincides with any constant coordinate, the
at most \(r\) points with these vanishing moments have
all combined weights zero by Vandermonde, which is
impossible since the \(r\) constant points are distinct.
Consequently the weight at \(z\) after cancellation is
exactly \(-d\), and \cref{Bin:lem:separate}(1) again gives a
contradiction.

We have \(b=1\) and \(d_*\le d/(\nu-1)\).
The product of the two-parts of the distinct nonunit
gaps, now including the star, is at least \(Q_0\) by
the original moment divisibility. If \(z\ne z'\), the
absolute combined weight at \(z\) after omitting the
original unit is at least \(3d/4\). For \(s=4\) the
original nonunit values are distinct and their weights
have absolute value at most \(d/r\). Otherwise at most
three coincide by \cref{Bin:lem:normal}, each of absolute
weight at most \(d/r\) and \(r\ge16\). This contradicts
\cref{Bin:lem:separate}(2).
\end{proof}
\section{Consequences for the original column}

\begin{proof}[Proof of \cref{Bin:goal}]
The choice of prime and charge in \cref{Bin:thm:degree}
was arbitrary among prime-order charges. In particular
\(\deg C=-\sigma d_*\ne0\), with
\(|\deg C|/d\le1/(\nu-1)\). For any further charge at
any prime \(\nu'\) use \Aref{Proposition 11.3} again,
with signed degree \(db'\), \(b'\equiv1\bmod\nu'\).
We have \(d_{j_{\alpha'}}\mid db'\) and
\(\deg C+\sigma_{\alpha'} d_{j_{\alpha'}}=d(1-b')\).
The quotient \(db'/d_{j_{\alpha'}}\) cannot be
\(1\) or \(-1\), since \(\deg C/d\) is not an integer.
Hence \(|1-b'|\le1/(\nu-1)+|b'|/2\), forcing \(b'=1\).
This proves all degree and sign claims, including
\(d_*\mid d\).

Return to a prime-order charge. Since \(z=z'\) and
\(\mathcal M(T)=0\), we obtain \(w\in\ZZ\) independently
of the charge. Indeed all \(y_i\) on \(I\) are integers,
\(\sigma d_*\equiv-r\bmod R\) by the degree equation,
and the only possible denominator divides \(R\).
Now all moments are integral multiples of \(d\),
by the divisibility for \(V_\alpha\) and coprimality.
They vanish below degree \(r\) by \eqref{Bin:eq:bound}.
No proper nonempty subsum of the original weights is
zero. A subsum avoiding the star reduces to the number
of its terms modulo \(R\), and otherwise pass to the
complement. Vandermonde gives \(r+1\) distinct coordinates.
The degree \(r\) monic polynomials isolating the separate
positions give the asserted formula with common \(N_0\),
positive by the unit equation.

Let \(K\) be the transvection class sum and write
\(K^2=\sum m_g K_g\) in ordinary class sums. Then the
test \(J=\sum m_g X_g-X^2\) has eigenvalues the required
variances by the canonical formula.
For every \(j<r\),
\[
                   0=\mathfrak m_E(X^j)
                        =\sum_k [X^j:k]\,d_k\lambda_k(E).
\]
Taking Galois means gives \(\lambda_k(E)=0\) on all
these constituents. As every canonical term in \(J\)
is a constituent of \(X^2\) by \Aref{Proposition 22.1},
the mixed tests \(((X-\beta\mathbf1)/R)^jJ^k\) vanish
under the same functional for \(j+2k<r\). The two extra
evaluations occur at a common \(z\), with weights
\(d,-d\). The other weights have absolute value less
than \(d\) by \cref{Bin:lem:b} and its proof. Thus
\cref{Cycles:lem:twoextra} gives the last conclusion.
\end{proof}

\begin{proposition}\label{Bin:prop:odd}
The following conditions are equivalent for a charge of
order \(\nu\).
\begin{enumerate}
\item \(y_*=0\).
\item \(d_*\) is odd.
\item All columns have individual lifts of the ordinary
irreducibles in \(D'_\alpha\), with matching coefficients.
\end{enumerate}
\end{proposition}
\begin{proof}
If \(y_*=0\), compare the derivative products at the
unit and the star. For all intervening coordinates,
\(0<|y_i|<a\), so \(v_2(a-y_i)=v_2(y_i)\).
It follows that \(d_*\) is odd.

For the converse, by \cref{Cycles:lem:ordinary},
\[
             D'_\alpha=R^0_s-\varrho_\alpha,
       \quad \varrho_\alpha(1)=B,\quad
                  \omega_{\varrho_\alpha}(K)=\beta ,
\]
where \(R^0_s\) is the torus average of
\cref{Cycles:sec:ordinary} and the \(\varrho_\alpha\)
are distinct irreducibles orthogonal to \(R^0_s\).
Each omitted varying position at the same prime is
still in the union of supports, so the pairings of
\cite[Proposition 4.1]{U} hold on the whole local list.
Subtract the pairings for two charges at the prime.
A varying position contains at least one of the two
irreducibles of degree \(B\). When \(d_*\) is odd it
divides \(B\), hence this is its whole image. The single
pairing now identifies it with \(\varrho_\alpha\)
and gives \(\sigma=-1\), so \(y_*=0\).
For a further prime use the same argument there.

In this case Newton's identities on the constant coordinates
give \(\prod_{i\in I}(T-y_i)\equiv T^r-1\bmod R\).
Indeed \(a^r\equiv1\bmod R\), all the weights on
\(I\) reduce to one, and the first \(r-1\) power sums
vanish. Differentiate at \(a\) and include the factor
\(a-y_*\). Since \(d\equiv r\bmod R\), this gives
\(N_0\equiv1\bmod R\).
Independently of the parity of \(d_*\) we have
\begin{equation}\label{Bin:eq:N}
             N_0\le (r+2)\nu/((\nu-1)L)<R .
\end{equation}
Indeed \(\mathcal M(T^r)=N_0d\). In the spectral
formula of \cref{Cycles:lem:extra}, at most two
values of \(\gamma\) satisfy \(h\gamma+j/\gamma=0\).
Only these give twice the Galois average
\(\nu/(\nu-1)\). Thus one can use \((r+2)\nu/(\nu-1)\)
in place of \(b_r\) in \eqref{Bin:eq:bound}. The strict
inequality follows from \(R\ge2r+1\), \(r\ge8\)
and \(L>9/10\).

Consequently \(N_0=1\) under the parity hypothesis,
and at the star we get \(\prod_{i\in I}|y_i|=Q_0\).
These integers are all signed powers of two. Write
\(y_i=\pm a/2^j\) for a nonunit constant, so
\(1\le j\le 2n-s<2n\).
A primitive prime of order \(2n\) divides \(d\) and
must occur in a gap \(a-y_i\). It can only come from
the negative sign with \(j=n\).
In general for a negative coordinate \(y_i=-a/2^j\)
we have \(1\le j\le n\), since otherwise a primitive prime
divisor of \(2^{2j}-1\) would divide \(d\). All these
primitive primes exist by \cite{Zsig}. As \(n<2s\),
reduction modulo any prime of \(R\) precludes \(-a\)
as a negative coordinate modulo that prime, since
this would require \(2s\mid j\). The residue \(-a\)
must occur, so it comes from a positive nonunit, with
\(j=s\). Hence \(U^2,-U\) both occur.

The variance polynomial is now zero at \(a,0\),
and is nonnegative on the two sides of zero below
\(a\). It vanishes identically. The pairing with
\(D'_\alpha\) matches the \(r+1\) original positions
to the \(r+1\) terms with distinct ordinary scalars
by \cref{Cycles:lem:ordinary}. The ordinary signed degrees
satisfy the same moment equations by the class product
argument there. Vandermonde and the unit weight therefore
show that each term exhausts its position, including
the common constant part. Conversely individual lifting
forces the star to match \(\varrho_\alpha\), since this
is the only term which varies with the charge, and
therefore implies odd degree.
\end{proof}
\clearpage
\part{The square of the transvection label and the conclusion}
\section{A gap in the possible degrees}
\begin{theorem}\label{End:goal}
Suppose \(n=6\), or \(n\ge9\) and \(n\) is not a power of two.
If \(G=\Sp_{2n}(2)\), then every complex fusion category with
based ring \(R(G)\) is tensor equivalent to \(\Rep_{\CC}G\).
\end{theorem}

In this part set
\[
        A=2^n,\qquad D=A^2-1.
\]
Let \(X\) be the canonical simple of the Drinfeld center
\(\mathcal Z=Z(\mathcal C)\) corresponding to the class
of transvections. In the natural space \(V=\FF_2^{2n}\)
these are \(u_v\colon x\mapsto x+(x,v)v\) for \(v\ne0\).
They form one class of size \(D\).

Use the canonical labels and characters of the introduction.
By \cref{BC:lem:table} and \cite[Proposition 1.1]{U}, we
may assume that the center is simple. Thus
\[
         |\lambda_i(Y)|<d_Y\qquad(i,Y\ne\mathbf1).
\]

The main point is to apply a result about signed columns
to a constituent of a square, before determining the
ordinary images in those columns.

\begin{proposition}\label{End:prop:gap}
If the center is simple, no nonunit simple \(Y\subset X^2\)
has degree at most \((A-1)(A+2)/2\).
\end{proposition}
\begin{proof}
Take the power of two \(s\) strictly between \(n/2\)
and \(n\), so \(s\ge4\). Use \cref{Bin:goal} and its proof, with
\[
         M=2^s,\quad R=M+1,\quad a=A^2/M,\quad
         r=2s,\quad d=a^r L,\quad L>9/10 .
\]
Here \(d\) is the index of the centralizer of a
negative cycle, and \((R,d)=1\).
We specify all the conclusions used. A column for
a charge of prime order has \(r+1\) positions indexed
by \(i\), the unit \(0\), \(r-1\) further constant
positions, and a star. With signed degrees \(W_i=\pm d_i\),
\[
 \begin{gathered}
  W_0=1,\quad 0<|W_i|<d,\quad
     W_i\equiv1\bmod R\ (i\ne *),\qquad W_*\equiv-r\bmod R,\\
  \sum_i W_i=0,\qquad
   d\mid\sum_i W_i\lambda_i(H),\qquad
   \lambda_i(H)\equiv\deg H\bmod R\OO\quad(i\ne *)
 \end{gathered}
\]
for any integral fusion test \(H\).
The \(x_i=\lambda_i(X)\) are distinct, their weighted
moments vanish through degree \(r-1\), and there is
no proper nonempty zero subsum of the weights.

There are also two labels \(B_+,B_-\) of degree \(d\)
with \(\lambda_{B_+}(X)=\lambda_{B_-}(X)=z\). The functional
\[
 {\cal M}(H)=\sum_i W_i\lambda_i(H)
       +d\big(\lambda_{B_+}(H)-\lambda_{B_-}(H)\big)
\]
has absolute value at most \(4r\deg H\) in every
embedding for actual objects. It vanishes on every
constituent of \(X^j\) for \(j<r\), as shown in the
proof of \cref{Bin:goal} by positive
Galois averages. No parity assumption is made.

Now \(Y\subset X^2\) implies
\({\cal M}(X^jY^k)=0\) for \(j+2k<r\).
Apply \cref{Cycles:lem:twoextra} with coordinates \(x_i\),
extra coordinate \(z\), and the values of \(Y\) as
second coordinates. This interpolation lemma requires
only \(r\ge7\), the stated strict weight bound and
the mixed moments. It gives
\(\lambda_{B_+}(Y)=\lambda_{B_-}(Y)\).
Thus the two extra terms cancel on every power of \(Y\).

The first moment and the congruences show
\(\lambda_*(Y)\equiv d_Y\bmod R\OO\), since
\((r,R)=1\). Suppose \(d_Y\le(A-1)(A+2)/2\).
Inductively, given the vanishing of lower moments,
\[
 \sum_i W_i\lambda_i(Y)^j
     =\sum_i W_i\big(\lambda_i(Y)-d_Y\big)^j
                                  \in dR^j\OO .
\]
For \(1\le j\le r\) every conjugate on the left is
bounded by \(4r d_Y^j<d R^j\). Indeed \(d_Y/R<0.51a\),
\(4r(0.51)^r<9/10\) for \(r\ge8\), and \(0.51a>1\).
The norm gives zero. The resulting moments at
\(0,\ldots,r\) force zero total weight at each value
of \(\lambda_i(Y)\). The value \(d_Y\) occurs just
at the unit by strictness, a contradiction.
\end{proof}
\section{Ordinary characters of small degree}
We supply the ordinary arguments in the required range.
In particular the small endpoint will use the same
representation theory as all the other ranks.

\subsection{The models}
The construction in this subsection works for any prime power
\(q\). Write \(G_j=\Sp_{2j}(q)\).
For a nonsingular quadratic space \(B\) of even dimension
\(m\) over \(\mathbb F_q\), write \(\epsilon_B=1,-1\)
for split and nonsplit type. Use a fixed nontrivial
additive character \(\psi\). On functions on \(B^n\)
consider the following operators.
\begin{itemize}
\item Linear changes of the tuple by \(\mathrm{GL}_n(q)\).
\item Multiplication, for a symmetric matrix \(S\), by
\[
   \psi\left(\sum_i S_{ii}Q_B(b_i)+
        \sum_{i<j}S_{ij}(b_i,b_j)_B\right),
\]
where \((\, ,\, )_B\) is the polar form.
\item The Fourier operator on one coordinate with kernel
\(\epsilon_B q^{-m/2}\psi((b_i,b'_i)_B)\).
\end{itemize}
These specify the actions of the Levi group of a maximal
isotropic space, the symmetric shears, and the exchanges
of a vector and its partner in a symplectic basis.
Together they generate \(G_n\), for example by symplectic
elimination. We fix the substitution convention by the permutation
representation in the following proof.

\begin{lemma}\label{End:lem:evenmodel}
These operators afford a representation \(\Omega_{B,n}\)
commuting with the natural action of \(K_B=\mathrm O(B)\)
by permutation of arguments. They multiply by orthogonal
sum. For the split and nonsplit planes the characters
on \(G_n\) respectively are
\[
       \tau(g)=q^{\dim\ker(g-1)},\qquad
       \zeta(g)=(-q)^{\dim\ker(g-1)}.
\]
\end{lemma}

\begin{proof}
For the plane \(Q(x,y)=xy\), take the permutation action
on functions of \((x,z)\in\mathbb F_q^n\times\mathbb F_q^n\)
on the natural module of \(G_n\). Use \((g f)(v)=f(g^{-1}v)\) and transform
in \(z\) with kernel \(q^{-n/2}\psi(y^{\mathsf t}z)\).
This gives the three actions. The shear \(z\mapsto z+Sx\) gives the
phase \(\psi(y^{\mathsf t}Sx)\), the exchange \((x_i,z_i)\mapsto(-z_i,x_i)\)
gives the indicated positive Fourier kernel, and the Levi
action changes the two lists simultaneously.

For the nonsplit plane use \(Q(z)=z\bar z\) on
\(\mathbb F_{q^2}\). Evaluate the trace of an arbitrary
word in the generators, with \(f\) individual Fourier
operators. In either model summing over successive
tuples and closing the word leaves only linear equations
over \(\FF_q\) between the plane coordinates,
together with the phases. Parametrize the solutions by
\(k\) free plane coordinates. In the split case the phase
is \(\psi(x^{\mathsf t} M y)\) for a symmetric \(k\)-by-\(k\)
matrix \(M\). In the nonsplit case it is
\(\psi(z^{\mathsf t} M\bar z)\) for the same matrix.
This follows term by term for the diagonal quadratic
forms and the polar pairings, also after any linear
substitution. For \(b=\operatorname{rank} M\) the split
trace is \(q^{2k-b-f}\), by summing first over \(x\).
The other trace is \((-1)^{b+f}q^{2k-b-f}\), by
diagonalization as a Hermitian form and
\(\sum_z\psi(z\bar z)=-q\) on the extension field.
Thus the second trace is \((-q)^{\dim\ker(g-1)}\)
for the group element of the word. In particular every
relation gives the full dimension as trace, so gives
the identity since all the operators are unitary.
The formulas multiply under orthogonal sum, and the
assertion follows by decomposing into planes.
\end{proof}

\subsection{Old and new constituents}
Return to \(q=2\), so \(G_j=\Sp_{2j}(2)\).
For \(0\le m\le 6\) even, let \(D_{B,\rho}\) denote
the multiplicity space of \(\rho\in\Irr(K_B)\)
in the model. Its dimension is
\[
        \frac1{|K_B|}\sum_{h\in K_B}
            \overline{\rho(h)} A^{\dim\ker(h-1)}.
\]
For \(B=0\) use just the trivial character.
There are pairwise distinct ordinary irreducibles
\(\pi_{B,\rho}\) with
\begin{equation}\label{End:eq:stable}
              D_{B,\rho}=\sum_{i,\sigma}
                  m^i_{\rho,\sigma}\pi_{B_i,\sigma}.
\end{equation}
Here \(B_i=L^\perp/L\) for a totally singular
\(i\)-space \(L\) in \(B\), and \(m^i_{\rho,\sigma}\)
is the multiplicity of \(\rho\) in the induction from
the stabilizer of \(L\) of the inflated character
\(\sigma\in\Irr(K_{B_i})\). We take \(B\) up to isometry.
The index zero gives the identity. We call this term
new and the terms of positive index old.

Here is the kernel proof. Intertwiners of the full models
for \(B,C\) are the invariants for \(E=B\perp(-C)\).
The quadratic phases force the support on tuples
spanning totally singular subspaces, by their Gram matrices.
By linear changes on the tuple indices the values depend only on
the row span. Indicators that all rows belong to a fixed
\(L=L^\perp\) in \(E\) are invariant since on the split space
the scalar for the Fourier transform is one, as seen by
grouping hyperbolic pairs. Independence follows on tuples
spanning \(L\). Subtract each such indicator multiplied by the common value
on tuples spanning its subspace. If a nonzero function remains, choose
a row span \(U\) of maximum dimension with nonzero
remaining value. Its dimension is less than \(n\), since \(\dim E\le2n\)
and we have subtracted all values in dimension \(n\).
With the first \(n-1\) rows spanning
\(U\), the function of the last row is a nonzero multiple
of the indicator of \(U\). Its Fourier transform is
supported on \(U^\perp\), forcing \(U=U^\perp\).
This proves spanning.

A maximal space \(L=L^\perp\) intersects the two factors
in totally singular spaces. On passing to their
orthogonal quotients the remaining graph is an isometry
of the two quotients, and all such data occur.
The isometries for fixed intersections give the two-sided
regular representation of their common orthogonal group.
Thus the Gram matrix of the \(D_{B,\rho}\) is the product
of the matrix on the right of \eqref{End:eq:stable} with
its transpose, by Frobenius reciprocity.
Removing the orthogonal projections to smaller dimensions
in order gives actual characters of norm one, pairwise
orthogonal. In this argument the permutation action on the indicators gives the Gram
matrix including both commuting orthogonal group actions.
More explicitly, cancelling the contributions with smaller common
quotient first, the regular representation for the unchanged
space gives the identity matrix on the remaining parameters.
This proves \eqref{End:eq:stable} by induction.

For later use, the indicator for a singular space \(L\) in the
old construction gives the map which pulls back functions
from \((L^\perp/L)^n\) and extends them by zero off
\((L^\perp)^n\). Its kernel is the indicator of the graph
of the quotient. In particular such images consist of old
constituents. On tuples spanning \(B\) they vanish.
The kernels just described span the intertwiners from smaller
models, by the same argument. Since \(K_B\) acts freely on
spanning tuples, each new degree is at least
\[
       \frac1{|K_B|}\prod_{i=0}^{m-1}(A-2^i).
\]
For \(m=4,6\), the orders are at most \(120,51840\),
respectively, by the orthogonal group order formula.
These bounds give degrees greater than \(A^2\) for \(A\ge64\).

\begin{lemma}\label{End:lem:small}
Every ordinary irreducible of degree at most \(D\)
is the unit or a new character of one of the two planes.
\end{lemma}
\begin{proof}
We adapt the parabolic argument of
\cite[proof of Theorem 3.6, step (ii)]{GLT2} and give a proof for
this degree bound independent of the small-rank inputs there. Fix an ordered independent
perpendicular pair \(e_1,e_2\) in a symplectic basis
and let \(P^0\) be its pointwise stabilizer. It has
the form \(N\rtimes H\), with \(H=G_{n-2}\) on the
remaining hyperbolic pairs. The subgroup \(N\) acts
trivially on the three factors of the flag of their
span \(U\) and \(U^\perp\). Its central subgroup
\(Z\) of symmetric shears on the first two coordinates
has quotient \(N/Z\) the two copies of the remaining
natural space. In fact in the order \(U,W,U^*\) for
the three pieces, the elements are
\[
 \begin{pmatrix}1&A^{\mathsf t}J&C\\0&1&A\\0&0&1\end{pmatrix},
        \qquad C+C^{\mathsf t}=A^{\mathsf t}JA ,
\]
where \(J\) is the alternating form on \(W\).
The commutator is the off-diagonal shear with entry
\((a_1,b_2)+(a_2,b_1)\) for the columns of \(A,B\).

Any nontrivial irreducible of the simple group has
a \(Z\)-weight \(\lambda\) nontrivial on those
off-diagonal shears. With \(\psi\) fixed, its three
coefficients specify a nonsingular quadratic plane
\(B\), in a chosen basis. The commutator pairing with
\(\lambda\) on \(N/Z\) is nondegenerate over the prime
field. Consequently the only irreducible of \(N\)
above \(\lambda\) has dimension \(q^{2n-4}\). Indeed
in the complex group algebra summand for \(\lambda\)
the cosets give a basis of size \(|N/Z|\). Only the
identity coset can contribute to the center, by
conjugating each coset by \(N\). The algebra is therefore
a single matrix algebra.

The \(\lambda\)-space in \(\Omega_{B,n}\) consists of
functions on tuples whose first two rows are a basis
with the specified quadratic data. Each choice of that
basis gives a \(P^0\)-invariant copy of this irreducible
on restriction to \(N\). Indeed the remaining \(n-2\)
rows are free, giving dimension \(q^{2n-4}\).
In the model take the two \(e_i\) in the shear-fixed
half of the symplectic basis. The shears, linear changes
adding the first two rows to other rows with arbitrary
coefficients, and \(H\) preserve the two rows. These
generate \(P^0\), since the shears and changes supply the
two halves of \(N/Z\) and the central shears give \(Z\).
Thus the copy gives an extension \(M\) to \(P^0\).

Now let \(U_0\) be the irreducible being bounded. Its
\(\lambda\)-space contains \(M\otimes D_0\) for an
irreducible \(D_0\) of \(H\) inflated to \(P^0\), with
\[
                     \dim D_0\le q^{-2n+4}\dim U_0 .
\]
This follows by taking \(\Hom_N(M,U_0)\) with its \(H\)-action.
Consequently \(\dim D_0<16\). In rank \(n-2\ge4\) the same commutator argument
gives the lower bound \(2^{2n-8}\ge16\) on every
nontrivial irreducible degree.
Hence \(D_0\) is trivial. By Frobenius reciprocity
\(U_0\) occurs in the product of \(\Omega_{B,n}\) and
the permutation representation on ordered independent
perpendicular pairs. This last character is contained
in \(\tau^2\). Thus \(U_0\) occurs in a model of
dimension six on the orthogonal side, and we can use
\eqref{End:eq:stable} and the preceding bounds.
\end{proof}

\subsection{The transvection label}
For the split plane the orthogonal group has order two.
Its nonidentity element interchanges the two singular lines.
The two new degrees, after removing a copy of the unit
from each raw space, are
\[
           d_\pm=(A^2\pm A-2)/2 .
\]
Write \(\pi_\pm\) for the characters.
Products of plane constituents with a split plane
constituent occur only on the same side of the split
versus nonsplit distinction, allowing the unit on the
split side. Indeed the models multiply by orthogonal sum
and the smaller quotients remove only hyperbolic planes.
All the resulting models have dimension at most four.

\begin{proposition}\label{End:prop:image}
One has \(\chi_X=\pi=\tau-1=1+\pi_++\pi_-\).
\end{proposition}
\begin{proof}
Use the simple of the underlying category corresponding
to \(\pi_+\) as tensor generator \(U\). Its positive
powers suffice since on the group side it is a faithful
ordinary character of a simple group. For example, equality
of its value with its degree occurs only at the identity,
so interpolation in these powers proves the assertion.
By \cref{End:lem:small} all constituents of \(\chi_X\) are on
the plane list or the unit. Project \(F(X)\) onto the
constituents on the split side, with all multiplicities.
The half-braiding at \(U\) intertwines this projection
tensored with the identity in the two orders. Indeed
the products from opposite sides have disjoint support.
The half-braiding identity gives the same for all powers,
and naturality then gives it for every object.
The projection is a central endomorphism of \(X\). It
is nonzero since the unit occurs. By simplicity all
constituents are on the split side.
Finally \(d_++d_-=D-1\) with \(d_+>d_-\) and
\(3d_->D-1\). The unique unit and the degree now force
one copy of each.
\end{proof}
\section{The split four-space}

Normalize a transvection class scalar \(\lambda\) by
\begin{equation}\label{End:eq:lin}
                  L=A-\frac{4(\lambda+1)}{A}.
\end{equation}
For an ordinary irreducible \(\theta\),
\(\lambda=D\theta(u_v)/\theta(1)\).
On the unit \(L=-3A\). For a central simple \(Y\)
we take \(\lambda=\lambda_Y(X)\) and use the mean
of the ordinary \(L\)'s weighted by degrees and
multiplicities in \(\chi_Y\). Both kinds of \(\lambda\)
are integers since the class consists of involutions
and the scalars are algebraic integers.

\subsection{Reflection sum}
We explain the scalar calculation simultaneously for
a split plane and a split four-space. In the permutation
model on \(V^i\), \(i=1,2\), add the identity to the
transvection sum, using \(u_0=1\). The resulting operator
on a function \(f\) is
\[
  2^{-i}\!\!\sum_{a,b\in\FF_2^i}(-1)^{a\cdot b}
       \sum_{w\in V}(-1)^{(\sum b_j x_j,w)}
                                 f(x+a w).
\]
Indeed summing over \(b\) imposes \(a_j=(x_j,w)\).
The term at \((0,0)\) inside the outer sum is \(A^2 f\).
When \(a\cdot b=0\) and the pair is nonzero, the inner
operator has image in old constituents. For \(a\ne0\)
it is invariant under translations of \(x\) by \(aV\),
and for \(a=0\) it is supported on \(\sum b_jx_j=0\).
A linear change of the tuple realizes either image inside
a copy of the permutation model with one fewer variable.

For \(a\cdot b=1\) a linear change carrying the vector and
covector to the first coordinate gives \(A\) times the
normalized symplectic Fourier transform on \(V\) in that
coordinate. In the partial Fourier realization of
\cref{End:lem:evenmodel} this is \(A\) times the interchange
of the two coordinates of one hyperbolic plane. Indeed,
conjugating the interchange by the partial transform gives
the kernel \(A^{-1}(-1)^{(x_1,y_1)}\) on \(V\).
Undoing the linear change gives the orthogonal symmetry
in the anisotropic vector \((a,b)\), using the mutually
dual halves of the split space. Write \(S_\rho\) for
the scalar of the sum of these symmetries on \(\rho\).
On a new constituent this proves
\[
            \lambda+1=2^{-i}(A^2-A S_\rho).
\]
Thus \(L=\pm2-A\) on \(\pi_\pm\). For \(i=2\)
we get \(L=S_\rho\).

\subsection{Parameters and polynomials}
Realize the split four-space as \(2\)-by-\(2\) matrices
with the determinant form. Its orthogonal group \(K\)
is \((S_3\times S_3)\rtimes\langle J\rangle\),
acting by \(x\mapsto g x h^{-1}\) and adjugation \(J\).
Indeed the action is faithful and gives the full order
\(72\). The adjugation is the symmetry in the identity
matrix. It interchanges the two factors, identified with
\(\mathrm{GL}_2(2)\). Use \(a,b,c\) for the trivial, sign
and standard characters of \(S_3\). Write \(\alpha^\pm\)
for the two extensions of \(\alpha\otimes\alpha\)
in which \(J\) acts by plus or minus the interchange.
Write \(\alpha\beta\) for the induction of
\(\alpha\otimes\beta\) with \(\alpha\ne\beta\).
These are all the irreducibles by restriction and the
sum of the squares of degrees.

\begin{lemma}\label{End:lem:table}
In \(\pi^2\) the unit occurs three times and
\(\pi_+,\pi_-\) each occur seven times. The remaining
ordinary constituents are the new ones below. We write
their degrees as \(P_\rho(A)\).
\[
\begin{array}{c|l|r|c}
 \rho & 72P_\rho(T) &L&\text{multiplicity}\\ \hline
 a^\pm &(T^2-1)(T\pm8)(T\mp2)&\pm6&1\\
 b^\pm &(T^2-1)(T\pm2)(T\pm4)&\pm6&1\\
 c^\pm &4(T^2-4)(T\mp1)(T\pm4)&\pm3&4\\
 ab&2(T^2-1)(T^2-4)&0&2\\
 bc&4(T^2-1)(T^2-4)&0&4\\
 ac&4(T^2-1)(T^2-16)&0&4
\end{array}
\]
\end{lemma}
\begin{proof}
The six symmetries form the class of \(J\), acting
with trace \(\pm\alpha(1)\) on \(\alpha^\pm\)
and trace zero on the mixed parameters.
For the degree formula of \eqref{End:eq:stable}, the fixed
dimension of \((g,h)\) is the dimension of the solutions
of \(gx=xh\). Apart from the identity it is two for
types \((1,t),(t,1),(t,t),(d,d)\) and zero otherwise,
where \(t,d\) denote elements of orders two and three.
In the other coset reduce by conjugation to \(J(1,k)\).
The dimension is three if \(k=1\), one otherwise,
by the adjugate formula. Thus the raw polynomial times
\(72\) is obtained by weighting these powers by the
parameter character. On \((g,h)\) use the product of
the two characters, adding the reverse product in the
mixed case. On \(J(1,k)\) use \(\pm\alpha(k)\) or zero.
The values of \(a,b,c\) on \(1,t,d\) are respectively
\((1,1,1),(1,-1,1),(2,0,-1)\), with class sizes \(1,3,2\).

For the old terms the two rulings of maximal singular
planes give \(a^++a^-+ac\) as multiplicity space of the
unit. Indeed the planes specify one of the three images
or one of the three kernels of rank-one matrices.
The singular lines specify both, and their permutation
character is \(a^++ac+c^+\). This is the space for
\(\pi_+\). For \(\pi_-\) the action is twisted by the
sign of the interchange of the rulings, giving
\(a^-+ac+c^-\). To see the twist, the two singular
directions in the quotient by a line are precisely
the two planes through it. Subtracting the indicated
old degrees gives the displayed factors. For example,
the raw \(a^+\) polynomial has leading four coefficients
\(1,6,19,30\) after multiplication by \(72\).
Subtract \(72(1+d_+)\) to get the first row.
Finally \(\pi^2=\tau^2-2\tau+1\), and \(\tau^2\)
is the full four-space model. This gives the multiplicities.
\end{proof}
\section{Two forced canonical summands}

By \Aref{Proposition 22.1} the object \(X^2\) contains
the unit and two further canonical labels \(Y_2,Y_3\).
They are attached to products \(u_vu_w\) with
\(v,w\) distinct nonzero vectors, perpendicular or
nonperpendicular respectively. In the first case the
image of \(u_vu_w-1\) is the plane they span, and
the unordered pair is determined by the product. Indeed
the matrix on the dual of the plane to the plane is the
identity in this basis, with isometry group of order two
over \(\FF_2\). In the second case the image is a hyperbolic
plane and the product has order three there. Each such
element occurs from three ordered pairs, as in \(S_3\).
By extension of isometries there is one class of each kind.
This gives
\[
       d_{Y_2}=D(A^2-4)/4,\qquad
       d_{Y_3}=DA^2/6.
\]
Both classes have \(\pi\)-value \(A^2/4-1\), so
\(\lambda_{Y_i}(X)=\chi_X(u_vu_w)=A^2/4-1\)
and \(L=0\) on both labels. Since the multiplicity of
the ordinary unit in \(\pi^2\) is three, these are all
the canonical labels besides the unit and each occurs
once. Any other simple \(Y\subset X^2\) has
\(\langle\chi_Y,\pi\rangle>0\). Indeed \(X\) is self-dual,
so \(YX\) contains \(X\), and \(\chi_Y\pi\) contains
the trivial character. Thus \(\chi_Y\) uses at least
one plane constituent.

\subsection{Variables for a summand}
For any \(Y\) in the square, use \(a_\pm,b_\pm,c_\pm\)
for the multiplicities from the first three rows of
\cref{End:lem:table}, \(w,j,h\) for those of \(ab,bc,ac\),
and \(p_\pm,t\) for the multiplicities of \(\pi_\pm\)
and the unit. Use \(a,b,c,p\) for the sums of the two signs
and \(\alpha,\beta,u,v\) for their differences
(e.g. \(u=c_+-c_-\)). Put
\[
   l=w+2j,\quad K=a+b,\qquad m=K+4c+2l+4h .
\]
In particular \(p\) denotes a multiplicity in this proof.
The degree polynomial \(P\) and the polynomial \(N\)
obtained by weighting every term with its normalized scalar
satisfy \(P(A)=d_Y\), \(N(A)=P(A)L\). The table gives
\begin{align*}
 72P(T)&=mT^4+eT^3+fT^2+gT+8s,\\
 e&=6(\alpha+\beta)+12u,\\
 f&=-17a+7b-32c-10l-68h+36p,\\
 g&=-6(\alpha+\beta)-48u+36v,\\
 s&=2a-b+8c+l+8h-9p+9t,\\[2pt]
 72N(T)&=eT^4+36(K+c-p)T^3\\
       &\quad+(-102\alpha+42\beta-96u+36v)T^2\\
       &\quad+(-36K-144c+144p-216t)T\\
       &\quad+96\alpha-48\beta+192u-144v .
\end{align*}

\begin{lemma}\label{End:lem:forced}
Together \(Y_2,Y_3\) use all four characters
\(a^\pm,b^\pm\). The totals over the noncanonical
labels in \(X^2\), counted with their multiplicities,
satisfy
\begin{equation}\label{End:eq:totals}
\begin{gathered}
 \sum h=H\in\{1,2\},\quad
 \sum c_\pm=2+H,\quad \sum p_\pm=3+H,\\
 \sum l=13-6H,\qquad \sum m=42,\qquad \sum s=-9 .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
For either of the two labels \(t=1\) and \(N(A)=0\).
The coefficients below \(e\) in \(72N\) have absolute
values bounded successively by
\(504,780,1800,1920\), directly from the multiplicities.
Thus \(e=0\) for \(A\ge128\) since \(6\mid e\).
At \(A=64\) the only other possibility is \(|e|=6\).
This would give \(|u|\le1\), reducing \(780\) to \(492\).
Then
\[
            |64 e+36(K+c-p)|<9 ,
\]
although the distance from \(384\) to \(36\ZZ\) is \(12\).
This also forces \(e=0\).

Now the cubic coefficient vanishes by its factor \(36\)
and the bounds. The quadratic coefficient is divisible by
\(36\) since \(\alpha+\beta=-2u\). It too vanishes
as \(1800/64+1920/64^2<36\). The linear coefficient
becomes \(108K-216\), forcing \(K=2\) and a zero
constant coefficient. Solving gives
\[
       \alpha=\beta=-u,\qquad v=u,\qquad
              p_\pm=c_\pm+1 .
\]
Consequently \(72P(T)=(T^2-1)(mT^2-8s)\).
Comparing degrees, since \(|8s|+72<A^2\), gives
\((m,s)=(18,9),(12,0)\) respectively. Equivalently
\[
    (2c+l+2h,\,a-c+2h)=(8,4),\ (5,2)
\]
in that order. All the characters counted by \(K\) have
been used since the two \(K\)'s sum to four. In particular
\(\alpha\) sums to zero over the two labels and so does
\(u\). Subtracting the two sets of multiplicities and
the unit from \cref{End:lem:table} gives \eqref{End:eq:totals}.
Here \(H\le2\) by the total of \(c\), and \(H\ge1\)
by the total of \(l\).
\end{proof}
\section{Scalar identities on the rest of the square}

In what follows \(Y\) is noncanonical, so
\(t=a=b=0,\ p>0\). We call \(Y\) quartic if \(m>0\).
For convenience write
\[
    k_\pm=c_\pm-p_\pm,\qquad k=c-p,\qquad b'=u-v.
\]
In particular \(s=8(k+h)+l-p\). By \eqref{End:eq:totals}
\[
  c_\pm\le 2+H,\qquad p_\pm\le3+H,\qquad
  0\le h\le H,\quad 0\le l\le13-6H,\quad
  m=4c+2l+4h\le42 .
\]
The polynomials give, at \(A\),
\begin{align*}
 P(A)&=\frac D{72}(mA^2+12u A-8s)
                         +\frac{kA^2-b'A}2 ,\\
 N(A)&=\frac D{72}\big(12u(A^2-4)+36k A-36b'\big)
                         +\frac32(b'-kA).
\end{align*}
Using \(4\lambda=A^2-4-AL\) to expand
\(P(A)L=N(A)\) gives
\begin{equation}\label{End:eq:key}
 L(mA^2-8s)=4\lambda
        \left(12u+\frac{36k_+}{A+1}+\frac{36k_-}{A-1}\right).
\end{equation}
We also have
\begin{equation}\label{End:eq:res}
    D\mid P(A)\lambda,\qquad
                         A\pm1\mid 3\big(P(A)-k_\pm\big).
\end{equation}
Indeed \(\chi_Y(u_v)\) is an integer. In \(3P(A)\)
the first term is divisible by \(D\) since \(3\mid m-8s\)
and \(8\mid A\). Evaluate the second at \(A=\mp1\).

Finally \(L\) is dyadic by \eqref{End:eq:lin}.
For a nonzero integer \(z\) let \((z)_2\) denote the
largest power of two dividing it. In the localization
at two we have
\begin{equation}\label{End:eq:two}
\begin{split}
 P(A)&\equiv s/9+(A/6)(3v-4u)\pmod {A^2/8},\\
 N(A)&\equiv 8u/3-2v\pmod {2A}.
\end{split}
\end{equation}
Here \(v\equiv p\bmod2\). In particular \(N(A)\)
is even and is divisible by four exactly when \(p\)
is even.
\section{The two evaluations}

We now show that a quartic under consideration satisfies
\begin{equation}\label{End:eq:target}
 \begin{gathered}
    k_+\le0,\qquad k_-\le0,\\
    s\ne0\quad\Longrightarrow\quad k_+=k_-=0.
 \end{gathered}
\end{equation}
Here \(A=2^n\), with \(n\ge9\) or \(n=6\). We reserve
the endpoint \(A=64\) for the next section.

\begin{lemma}\label{End:lem:control}
For \(A\ge512\), \eqref{End:eq:target} holds.
\end{lemma}
\begin{proof}
The number \(L\) in \eqref{End:eq:lin} is a weighted mean,
with weights proportional to ordinary degree, of
\(3,-3,0,2-A,-2-A\). Write \(f_2\) for the degree
fraction from the two plane terms. Every new quartic
of leading coefficient \(b/72\) here has degree
at least \(bA^4(1-5/A)/72\), by \cref{End:lem:table}.
Thus
\[
  f_2\le\frac{36p(1+1/A)}{mA^2(1-5/A)},\qquad
                      -3.5<L<3 ,
\]
since \(p\le10,\ m\ge2,\ p>0\).
Also \(L=-3\) is impossible. If only quartic terms
of value \(-3\) occur then \(L<-3\). Otherwise
at least two units of leading coefficient in units of
\(1/72\) have value at least zero, and
\(6A^4(1-5/A)/72>p(A+2)^2(A+1)/2\).
This gives \(L>-3\).

First \(k_+,k_-\) cannot both be nonzero.
Indeed \eqref{End:eq:res} bounds \((D,P(A))\) by
\(3|k_+ k_-|\le75\). At most one of \(A-1,A+1\)
is divisible by three. Since \(\lambda/D\) is a rational
number of odd denominator dividing this gcd, we would have
\[
      1/75\le|4\lambda/D-1|
                 \le(3.5 A+3)/D<1/75 .
\]
Suppose just one is nonzero, put \(k=k_++k_-\), and
write \(\varepsilon=1\) in the plus case and \(-1\)
in the minus case. When \(s=0\),
\[
         8(k+h)=p-l .
\]
If \(k>0\), the bounds on \(p,l\) force \(k=1\),
\(h=0,\ p\ge8\), and \(c=p+1>8\), impossible.

Suppose now \(s\ne0\). We have \(s=8(k+h)+l-p\),
so \(|s|<64\). Put \(r_0=(|s|)_2\le32\).
By \eqref{End:eq:two} \(r_0L\) is an even integer.
The congruences \eqref{End:eq:res} and \(D\mid P(A)\lambda\)
give
\begin{equation}\label{End:eq:modsign}
   (A+\varepsilon)/(A+\varepsilon,3k)
                   \ \bigm|\ r_0(L-3\varepsilon) .
\end{equation}
Indeed \(4\lambda=A^2-4-AL\), and \(A\equiv-\varepsilon\)
on this modulus. For \(n\ge12\) the modulus exceeds
\(32\cdot6.5\). For \(n=10,11\) the gcd in the
denominator is at most five, since at \(n=10\)
the two numbers are \(1023,1025\), and at \(n=11\)
neither number is divisible by nine or five.
In these two ranks an even \(r_0\) requires a multiple
of twice the odd modulus, and \(r_0=1\) is immediate.
This excludes all these ranks.

At \(n=9\), the numbers are \(511\) and \(513\).
Only the plus case with \(|k|=3,\ r_0=32\) remains,
where the modulus is \(57\). The only possible value
of \(32(3-L)\) is \(114\), so \(L=-9/16\). In particular
\(p\) must be odd by \eqref{End:eq:two}, since \(32L\)
is not a multiple of four. If \(k=3\), we have
\(s=32,\ p=l,\ h=1\), as \(p\le5\). Then
\(u=c_+-c_-\ge0\). Indeed \(c_+\ge3\), and
if the total of the \(h\)'s is two then \(p=l\le1\),
while otherwise \(c_-\le3\). Thus \(L>0\) by
\eqref{End:eq:key}. If \(k=-3\), then \(s=-32\) forces
\(p=l+8,\ h=0\). Hence \(p=9,\ l=1,\ c=6\) and
\(u=-2\), since \(c_+\le2,\ c_-\le4\). Here
\(m=26\) and \eqref{End:eq:key} gives \(L<-9/10\),
using \(4\lambda>A^2-4\). Neither value is possible.
\end{proof}
\section{The endpoint of the estimates}

We give the elementary congruence details at \(n=6\).
Only the two scalar tests of the preceding section
are used. In particular the argument does not require
a list of the characters of the group at this rank.

\begin{lemma}\label{End:lem:six}
For \(A=64\), \eqref{End:eq:target} holds.
\end{lemma}
\begin{proof}
The plane fraction estimate of \cref{End:lem:control} gives
\(-5<L<3\). Indeed for \(m\ge4\) the possible decrease
from \(-3\) is at most \(63 f_2<2\), and for
\(m=2\) the quartic contribution is zero.
Consequently \(975<\lambda=1023-16L<1103\).
At this rank \eqref{End:eq:res} gives
\[
              65\mid k_+\lambda,\qquad 21\mid k_-\lambda .
\]
If both coefficients are nonzero, then \(7\mid\lambda\).
The possibility \(65\mid\lambda\) is excluded by
the interval, so \(k_+=-5\) and \(13\mid\lambda\).
Here \(p_+=5,\ c_+=0,\ l\le1,\ c_-\le4\).
Thus \(s=8c+l+8h-9p\) is nonzero since equality would
require \(p\ge8\) by reduction modulo eight, whereas
\(8c+l+8h\le49\). Also \(L<0\) since \(u\le0\)
and only the new terms with values zero or \(-3\)
can occur.

We record a parity observation. Whenever
\(0<|s|<64\), \(\lambda\) is odd. For \(32\nmid s\)
this follows from \eqref{End:eq:two} since the two-part of
\(P(A)\) is at most \(16\), while \(P(A)L\) is even.
For \(s=\pm32\) and odd \(p\), \(64\mid P(A)\)
and \(v_2(P(A)L)=1\) by that same formula.
This is impossible since \(16L\) is integral. For even
\(p\) the two-part of \(P(A)\) is \(32\) and
\(4\mid P(A)L\), proving the observation.

Indeed with both coefficients nonzero, \(91\mid\lambda\)
and \(\lambda>1023\) give \(\lambda=1092\),
\(L=-69/16\). Necessarily \(c_-=1\) and \(m=4\).
To see this use \eqref{End:eq:key}. When \(c_-=0\),
the absolute value of the parenthesis there is at most
\(36(5/65+5/63)<6\) and \(m\ge2\). When \(c_-\ge1\)
it is at most
\(12c_-+36(5/65+4/63)\), which with \(m\ge4c_-\)
excludes \(c_-\ge2\), and with \(m\ge6\) also excludes
\(c_-=1\). In these estimates one may use
\(mA^2-8s\ge mA^2-8\cdot49\).
In the remaining situation \(c_-=1,\ m=4\) the numerator
\(P(A)L\) has valuation one if \(p\) is odd
and at least two otherwise. Since \(s=8-9p\)
and \(5\le p\le10\), the required denominator sixteen
cannot occur. Indeed \(s\) is odd for odd \(p\), and for
even \(p\) only \(p=8\) can give valuation at least six.
For \(p=8\) we have \(k_-=-2\), and substitution into
\eqref{End:eq:key} gives \(|L|<4.2\).
This excludes two nonzero coefficients.

Suppose just one coefficient \(k\) is nonzero.
As in \cref{End:lem:control}, \(s=0\) implies \(k<0\).
We therefore assume \(s\ne0\), so that
\(s=8(k+h)+l-p,\ |s|<64\). Put \(t=8L\), which
is integral by the parity observation.
We keep the letters \(m,u\) from \eqref{End:eq:key},
so \(m\) is even and \(2\le m\le42\).

\medskip\noindent\emph{The plus sign.}
If \(65\mid\lambda\), the only possibility is \(1040\),
which is even. Thus \(k=-5,\ p_+=5,\ c_+=0\)
and \(u\in[-4,0]\). Write \(\lambda=13 b\).
Then \(L<0\), and \(b=79,81,83\), giving
\(t=-2,-15,-28\), respectively. Equation \eqref{End:eq:key}
becomes
\[
                (512m-s)t=16 b(39u-9).
\]
For \(t=-2\) it gives
\(s/8\equiv79(39u-9)\equiv9u+57\bmod128\),
outside \([-7,7]\). For \(t=-15\), reduction modulo
five gives \(u=-4\), so \(32m-s/16=891\),
impossible modulo \(32\). For \(t=-28\), reduction
modulo seven gives \(u=-3\), whence
\(128m-s/4=1494\), impossible modulo \(128\).

\medskip\noindent\emph{The minus sign.}
We have \(k=k_-\), with \(k_+=0\).
Here \(L=-3\) is impossible. If some quartic contribution
has value at least zero, it contributes at least
\[
          6(A^2-1)(A^2-16)/72
\]
to the numerator of \(L+3\), since it has at least
two units of leading coefficient. This exceeds
\(p(A-1)(A+2)(A-1)/2\), since \(p\le9\).
The displayed lower bound follows by the paired
zero-value factors or the larger positive contribution
from \(c_+\). If only negative quartic contributions
occur, the inequality \(L<-3\) is strict.

Now \(7\mid\lambda\). Write \(b=\lambda/7\).
Since \(21\mid k\lambda\), we have \(|k|=3\)
unless \(21\mid\lambda\). Equation \eqref{End:eq:key} is
\begin{equation}\label{End:eq:end}
           (512m-s)t=16 b(21u+k).
\end{equation}
If \(|k|=3\) then \(|L|<31/8\).
Indeed \(m\ge4|u|\) if \(u\ne0\), \(m\ge2\)
otherwise, and \eqref{End:eq:key} gives
\[
       |L|\le
       \frac{4\cdot1103(12|u|+12/7)}{4096m-8\cdot46}
                         <31/8 .
\]
Here \(|s|\le46\) for this estimate, and the largest
bound occurs for \(|u|=1\). Thus the odd multiples of
seven in the interval give only
\[
                t=18,\ 11,\ 4,\ -3,\ -10,\ -17 .
\]
Indeed \(21\mid\lambda\) already gives just \(18,-3\)
after excluding \(L=-3\).

For \(t=-3\), \eqref{End:eq:end} implies
\(e=s/16\equiv49(21u+k)\bmod64\) and
\(-28<21u+k<0\), since \(m\le42\).
Thus \(u=0,-1\). In the former case \(49k\)
has distance at least four from a multiple of \(64\)
for \(-5\le k\le-1\). In the latter
\(49(21u+k)\equiv-5-15k\bmod64\), so \(|e|\le3\)
requires \(k=4,\ e=-1\), contrary to \(s>0\)
for that \(k\).

For \(t=18\) the equation reduces to
\(3(64m-e)=47(21u+k)\), \(e=s/8\).
Thus \(|k|=3\), which now holds in every remaining
case. Whenever \(8\mid s\), put
\[
     \delta=(p-l)/8\in\{0,1\},\qquad e=s/8=k+h-\delta .
\]
In particular for \(k=3\) we have \(e=3,4,5\)
since \(p\le5\), and for \(k=-3\) we have
\(-4\le e\le-1\). Also \(u\le1\) for \(k=3\)
and \(u\ge-2\) for \(k=-3\), by \(c_+=p_+\)
and \(c_-=p_-+k\). For \(t>0\), the possible \(u\)
are \(0,1\) for \(k=3\) and \(1,2,3,4\) for \(k=-3\),
by the sign of \(21u+k\).

At \(t=18\) reduction modulo \(64\) gives
\(3e\equiv17(21u+k)\). The residues are \(51,24\)
for \(k=3\) and \(50,23,-4,-31\) for \(k=-3\).
None equals \(3e\) modulo \(64\), since in the first case
\(3e=9,12,15\), and in the second it is
\(-12,-9,-6,-3\). At \(t=11\) the equation is
\(32m-s/16=13(21u+k)\).
Thus \(s/16\equiv-17u-13k\bmod64\), giving
\(25,8\) or \(22,5,-12,-29\), again impossible.
At \(t=4\) one obtains
\(s/4\equiv111(21u+k)\bmod256\).
This gives \(77,104\) or \(-50,-23,4,31\).
The only small residue \(4\) would give positive \(s\)
for \(k=-3\), impossible since \(h\le2,\ l\le7,\ p\ge1\).

At \(t=-17\), \(17\mid7u\pm1\) by \eqref{End:eq:end},
impossible since \(7^{-1}=5\bmod17\) and \(|u|\le4\).
Finally \(t=-10\) gives \(5(64m-e)=-149(21u+k)\).
Modulo five and by the negative sign of \(21u+k\)
we obtain \(u=-3\) for \(k=3\), \(u=-2\) for \(k=-3\).
In the second case \(5e\equiv-49\bmod128\) is impossible.
In the first case \(5e\equiv20\bmod128\), giving
\(e=4,\ h=1,\ m=28\). Since \(p=l\) we have
\(m=6p+16\), so \(p=l=2,\ c=5,\ c_-=4\).
But \(l=2\) precludes a total of two for the \(h\)'s,
and with a total of one we have \(c_-\le3\).
This final contradiction proves the lemma.
\end{proof}
\section{An alternating shear and the contradiction}

\begin{proposition}\label{End:prop:negative}
For each quartic with \(s<0\) one has \(s=-2w\).
\end{proposition}
\begin{proof}
By \cref{End:lem:control,End:lem:six} we have \(k_\pm=0\).
Thus \(p=c\le8,\ v=u,\ s=l+8h-p\), so \(h=0\)
and \(1\le |s|\le p\). Put \(r_0=(s)_2\).
By \eqref{End:eq:two} the two-part of \(P(A)\) is \(r_0\)
and \(r_0L\) is even. Moreover
\[
 L=\frac{12u(A^2-4)}{mA^2+12u A-8s}.
\]
We first justify that \(u=0\).
Suppose \(u\ne0\), put \(d_0=-s\), and set
\[
     \phi=(mA^2+12u A+8d_0)/8,\qquad J=r_0L/2.
\]
Then
\[
       J\phi=3r_0 u (A^2/4-1),\qquad
              (\phi)_2=r_0,\qquad (J)_2=(u)_2 .
\]
Moreover \(m\ge4p,\ r_0\le p,\ |u|\le p\), giving
\[
              |J|\le \frac{3|u|}{2(1-3/A)}<1.6|u|.
\]
Since \(1\le|u|\le4\), the valuation and bound imply
\(u/J=1\) or \(3\). Indeed for \(|u|=1,2,4\)
the only possible absolute value of \(J\) is \(|u|\),
and for three it is one or three. As \(m\) is even,
reduction of \(\phi=3r_0(u/J)(A^2/4-1)\) gives
\[
                 3u A/2+d_0+3r_0(u/J)\equiv0\bmod A^2/4.
\]
The last two terms total at most \(80\), whereas the
first has absolute value at least \(96\).
Their sum has absolute value at most \(6A+80<A^2/4\).
This contradiction gives \(u=0\), and in particular
\(p=c\) is even.

Now \(P(A)=DF/72\), where \(F=mA^2-8s\).
We use another involution \(z\), the shear with
matrix \(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
on the first two indices and zero elsewhere. The image
of \(z-1\) is a totally isotropic plane. For each such
plane there is a unique nonzero alternating matrix on
its dual, giving the class size \(D(A^2-4)/12\).
We claim
\begin{equation}\label{End:eq:alternating}
 72\chi_Y(z)=\frac{mA^4}{16}
       +\frac{-8s-m+3\gamma}{4}A^2+8s,\qquad
                 \gamma=-18w-12j+12h .
\end{equation}
Indeed in the trace for a raw space in \eqref{End:eq:stable},
if the fixed space of an orthogonal element has dimension
\(b_0\) and polar radical of dimension \(a_0\), the
contribution \(A^{b_0}\) changes to
\(A^{b_0}2^{a_0-b_0}\). This follows by summing the
phase \((-1)^{(x_1,x_2)_B}\) over the fixed space.
In dimension four the fixed spaces of dimension two
for the types \((1,t),(t,1),(t,t)\) have zero polar
form. They consist of matrices with prescribed kernel
or image, or of the span of the identity and a nilpotent
matrix after conjugacy. The \((d,d)\) type gives the
nonsingular norm plane of \(\FF_4\). The fixed hyperplane
of \(J\) has polar radical of dimension one.
Thus all quadratic terms have factor \(1/4\) except
those three types with zero polar form. In the lower
plane characters the quadratic term has factor \(1/4\)
as well. The cubic terms all have factor \(1/4\), the
linear and constant terms are unchanged, and the odd
powers cancel since \(u=v=0\). The exceptional three
types contribute, before the factor correction,
\(0,-18,-12,12\) to the quadratic coefficient for
\(c^\pm,ab,bc,ac\), respectively. These follow by
summing their character values with multiplicities
\(3,3,9\) as in \cref{End:lem:table}. This proves
\eqref{End:eq:alternating}.

The rational algebraic integer
\(\lambda_Y(X_z)=D(A^2-4)\chi_Y(z)/(12P(A))\)
gives, with \(\phi=F/8\),
\[
        \phi_{\rm odd}\mid m^2(A^2-4)\,72\chi_Y(z),
\]
where the subscript denotes the odd part. Modulo this odd
part one has \(m A^2\equiv8s\), so
\[
 \begin{aligned}
      m(A^2-4)&\equiv-24p,\\
     m\,72\chi_Y(z)&\equiv6s(m-2s+\gamma)
                              =36s(p-l-2w).
 \end{aligned}
\]
Here \(h=0,\ s=l-p,\ m=4p+2l\). Consequently
\[
                     \phi_{\rm odd}\mid 27s p(p-l-2w).
\]
But \(\phi_{\rm odd}\ge A^2/2\ge2048\), since
\((\phi)_2=r_0\le p\). Both \(|s|\) and
\(|p-l-2w|\) are at most \(p\), using \(w\le l,\ w\le2\)
and \(p\ge2\). For \(p=2,4,8\) the odd part of the
right side, if nonzero, is at most \(27\cdot 8^2=1728\).
For \(p=6\) it is at most \(27\cdot3\cdot5^2=2025\).
Thus \(p-l=2w\), as claimed.
\end{proof}

\begin{proof}[Proof of \cref{End:goal}]
If all the noncanonical labels were quartic, then
\cref{End:prop:negative} would imply \(\sum s\ge-2\sum w\ge-4\),
contradicting \eqref{End:eq:totals}. There is therefore a
label \(Y\) with \(m=0\). It uses just the two plane
characters. We show that only one sign occurs.

Their degrees \(d_\pm\) are odd and coprime since
they differ by \(A\). The corresponding \(\lambda\)'s
also differ by \(A\) by \eqref{End:eq:lin}. If both signs
occur, integrality of their weighted mean gives
\(P(A)\mid A p_\pm d_\pm\) for both signs.
Hence \(P(A)_{\rm odd}\le p_+p_-\le25\).
Yet \(P(A)\equiv-p\bmod A/2\), so its two-part is
at most eight. This contradicts \(P(A)\ge d_-\).

Thus \(Y\) contributes \(-p\) to one of the \(k_\pm\).
Every noncanonical label contributes nonpositively
to both by \eqref{End:eq:target} and the definition for
\(m=0\). As their totals are each \(-1\), we have
\(p=1\). The resulting degree is at most \(d_+\),
contradicting \cref{End:prop:gap}.
\end{proof}

\section{Proof of the main theorem}\label{End:sec:completion}
\begin{proof}
For rank at least five and \(q>2\) apply \cref{BC:goal}. In rank three use \cref{R3:goal}.
For ranks a power of two use \cref{Pow:goal} when
\(q^n\ge16\). This includes rank four, and rank two
for \(q\ge4\). In rank two at \(q=3\) the isomorphism
\(\PSp_4(3)\simeq\PSU_4(2)\) reduces the assertion to
\cite[Lemma 26.1]{U}. The simple derived group at two is
\(A_6\simeq\PSL_2(9)\), covered by \cite{A}.
In rank one use \cite{A}. For the field of two elements
the remaining ranks five and seven follow from
\cref{Pos:goal}, and \(n=6\) and the non-power-of-two ranks
\(n\ge9\) follow from \cref{End:goal}.
\end{proof}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work
(Grant~12471031).
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\normalsize
\raggedright

\endgroup
\par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and
Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:}
\href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}